\documentclass[11pt]{article}
\usepackage{qrs-paper}
\newtheorem{theorem}{Theorem}
\usepackage{booktabs,array,calc,xurl,mathrsfs,tikz}
\allowdisplaybreaks[2]
\definecolor{accent}{RGB}{8,100,100}
\definecolor{light}{RGB}{230,244,243}
\definecolor{warm}{RGB}{165,75,25}
\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries #1}\enspace}
\newcommand{\kicker}[1]{\par\noindent{\sffamily\small\bfseries\color{accent}#1}\par}
\newcommand{\TV}{d_{\rm TV}}
\newcommand{\tf}{\mathsf{TF}}
\newcommand{\probto}{\xrightarrow{\mathbb P}}
\newcommand{\go}[2]{\hyperlink{part#1}{#2}}
\newcommand{\subgo}[3]{\hyperlink{sec#1-#2}{#3}}

\hypersetup{pdftitle={What survives random triangle removal?},pdfauthor={CHAN TIN PING},bookmarksopen=true,bookmarksdepth=2,bookmarksnumbered=true,bookmarksopenlevel=1}
\title{What survives random triangle removal?}
\author{CHAN TIN PING\thanks{CHAN TIN PING initiated the research programme and proposed comparing the leave with a single conditioned random graph model across observation scales. ChatGPT and Codex (OpenAI) developed the mathematical arguments and proofs, formalized the main results in Lean~4, and drafted and revised the manuscript.}}
\date{}
\begin{document}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
  {\LARGE\@title\par}\vskip .55em
  {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}\par}
\makeatother
\maketitle
\pdfbookmark[1]{The terminal graph and two ways to observe it}{main}
\begin{abstract}
Start from \(K_n\) and repeatedly delete the edges of a uniformly chosen remaining triangle. We show that the terminal graph is asymptotically at total variation distance one from every mixture of uniform triangle-free graphs with the inherited degree parities and feasible edge counts. A centred four-cycle calculation and a colour switching argument detect the effect of deletion even when the edge counts match exactly. A uniform sample of \(\lfloor\sqrt{2n}+t n^{1/3}\rfloor\) vertices, labelled by draw order, has the law of independent edges at the observed host density conditioned on triangle-freeness up to vanishing total variation error. This holds in probability conditional on the host, for every fixed real \(t\). The largest number of common neighbours of a pair is \((2+o_{\mathbb P}(1))\log n/\log\log n\). The whole-graph separation, four-cycle limit, critical sample law and maximum codegree are formalized in Lean~4.
\end{abstract}
\kicker{CAN WE DETECT THE DELETIONS?}
The deleted triangles form a maximal packing. The graph of uncovered pairs, the \emph{leave} \(G_*\), contains no triangle. Bollobás and Erdős asked what this random graph typically looks like \cite[Problem 3.61]{BE}. Suppose we know its edge count. Can we distinguish it from a uniformly chosen triangle-free graph with that many edges?

There is an immediate clue. Each deletion reduces three degrees by two. All degrees of \(G_*\) therefore have parity \(n-1\bmod 2\). We give the uniform model this information too. Write \(M=e(G_*)\), \(q=M/\binom n2\), and \(P_n=\mathcal L(G_*)\). Let \(U_{n,m}\) be uniform on labelled triangle-free graphs on \([n]\) with \(m\) edges and these degree parities. Use only nonempty classes with \(m\equiv\binom n2\bmod 3\).

\begin{theorem}[Distinguishing the whole graph]\label{th:global}
For any probability weights \(w_{n,m}\) on the feasible sizes,
\[
 \TV\left(P_n,\ \sum_m w_{n,m}U_{n,m}\right)\longrightarrow 1.
\]
In particular, \(\TV\big(P_n(\,\cdot\mid M),U_{n,M}\big)\probto 1\).
\end{theorem}
\noindent Here \(\TV(P,Q)=\sup_E|P(E)-Q(E)|\). Thus even a model that draws the true number of edges before choosing a graph gives an asymptotically distinguishable law.

\clearpage
\section{A different answer on a sample}\label{samples}
Fix the graph \(G_*\), called the \emph{host}. Draw \(r\) distinct vertices uniformly in order. Record their entire induced adjacency matrix, labelling the vertices \(1,\ldots,r\) in the order drawn. The original vertex names stay hidden. Write \(H_r\) for this sample and set
\[
 \tf(r,q)=\mathcal L\big(G(r,q)\mid G(r,q)\text{ contains no triangle}\big),
 \quad d_r(G_*)=\TV\big(\mathcal L(H_r\mid G_*),\tf(r,q)\big).
\]
In the reference graph every pair is present independently with probability \(q\) before conditioning. The graph has \(r\) vertices from the outset. To see why this matters, deleting a triangle from \(K_4\) leaves a star. Three sampled vertices span zero or two edges. A graph drawn from \(\tf(3,1/2)\) can have just one.

\begin{theorem}[The complete labelled sample]\label{th:sample}
For every fixed \(t\in\mathbb R\), \(d_r(G_*)\probto 0\) for either size
\[
 r=\left\lfloor\sqrt{2n}+t n^{1/3}\right\rfloor
 \qquad\text{or}\qquad
 r=\left\lfloor q^{-1}+t n^{1/3}\right\rfloor .
\]
Both comparisons use the realized \(q\). For each fixed \(\lambda\ge3.7\), at size \(r=\lfloor\lambda/q\rfloor\) we have \(d_r(G_*)\probto 1\).
\end{theorem}
\noindent Truncate sizes to \([0,n]\), setting only the density-dependent sizes to zero when \(q=0\). These conventions affect a set of vanishing probability. The observer may know the entire host in both experiments. Indeed, by disintegration, the distance of the joint laws with the host retained equals \(\mathbb E d_r(G_*)\). Boundedness makes convergence of this mean to either endpoint equivalent to convergence in probability to that endpoint.

The \(3\)-core argument on p.~\pageref{core} gives separation for every fixed \(\lambda>c_2\simeq3.588047\). The exact threshold for separation remains open.

\lead{Why this size?}
The sharp edge-count theorem \cite{OAI,Keevash} gives \(q\sim(2n)^{-1/2}\) in probability. At \(r\sim\sqrt{2n}\), the independent reference has mean degree near one. The critical window for component formation has width of order \(r^{-1/3}\) in mean degree, hence order \(n^{1/3}\) in the number of vertices. For the two critical sizes in Theorem~\ref{th:sample}, the distance to plain \(G(r,q)\) tends to \(1-e^{-1/6}\) in probability (\S\ref{masked}).

\lead{How many vertices can two vertices see together?}
Write \(C(u,v)=|N_{G_*}(u)\cap N_{G_*}(v)|\). A fixed pair typically has very few common neighbours. Searching over all pairs asks for probabilities far below the absolute precision of Theorem~\ref{th:sample}.

\begin{theorem}[Maximum codegree]\label{th:max}
\[
 \frac{\displaystyle\max_{u<v} C(u,v)}{\log n/\log\log n}\probto 2 .
\]
\end{theorem}

\clearpage
\section{The four-cycle that records the history}\label{mechanism}
Let \(A\) be the adjacency matrix. For a real centre \(c\) define
\[
 T_c(A)=\sum_{F\cong C_4}\prod_{e\in F}(A_e-c),\qquad
 N_4=3\binom n4,\qquad X=\frac{T_q(A)}{N_4q^5}.
\]
The sum runs over the \(N_4\) unoriented simple four-cycles of \(K_n\). Set \(X=0\) when its denominator is zero. The centre uses the edge count of the very graph being tested.
\begin{theorem}[Centred four-cycles]\label{th:cycle}
Under \(P_n\), \(X\probto 8/3\).
\end{theorem}

\lead{Why four edges?}
An unobserved diagonal can participate in either of two deletions. Each deletion uses a different pair of the four observed edges. The two chances to delete a pair therefore depend on the lifetime of the \emph{same} diagonal. This dependence persists after centring.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line cap=round]
\foreach \off/\what in {0/1,4.45/2,8.9/3}{
\begin{scope}[xshift=\off cm]
\coordinate (a) at (0,0);\coordinate (b) at (1.2,.94);\coordinate (c) at (2.4,0);\coordinate (d) at (1.2,-.94);
\ifnum\what=2 \fill[light] (a)--(b)--(c)--cycle;\fi
\ifnum\what=3 \fill[light] (a)--(d)--(c)--cycle;\fi
\draw[black!50,thick] (a)--(b)--(c)--(d)--cycle;
\ifnum\what=1 \draw[linkink,very thick] (a)--(b)--(c)--(d)--cycle;\fi
\ifnum\what=2 \draw[accent,very thick] (a)--(b)--(c);\fi
\ifnum\what=3 \draw[accent,very thick] (a)--(d)--(c);\fi
\draw[warm,very thick,dashed] (a)--(c);
\foreach \i/\pos in {a/left,b/above,c/right,d/below}{\fill[linkink] (\i) circle (1.9pt) node[\pos] {\(\i\)};}
\end{scope}}
\end{tikzpicture}
\end{center}
{\small\noindent\textbf{Figure 1.} The two paths from \(a\) to \(c\) close into triangles with the same dashed edge. Starting at the polynomial cut described below, the single-triangle terms cancel to leading order in the centred product. Restoring both contributes a second moment.\par}

\lead{Where \(8/3\) comes from.}
Stop the process when its density is \(p\sim n^{-1/2+\epsilon}\) for a sufficiently small fixed \(\epsilon>0\). Give each remaining triangle an independent uniform priority on \([0,1]\) and process them in increasing order, skipping any with a missing edge. This gives exactly the deletion law, since at each step the relative order of the live triangles is uniform.

Suppress the four triangles on \(a,b,c,d\) in this continuation. If all four boundary edges survive and \(ac\) lives until \(L\in[0,1]\), restoring one of its triangles preserves the boundary with probability \(1-L\). Restoring both does so with probability \((1-L)^2\). Their second difference is \(L^2\). For \(h=np^2\), the leading survival profile at priority \(w\) is \(Q(w)=(1+2hw)^{-1/2}\). Each diagonal contributes
\[
 \frac{2\int_0^1 wQ(w)\,dw}{Q(1)}
 \longrightarrow 2\int_0^1\sqrt w\,dw=\frac43 .
\]
The factor \(Q(1)\) in the denominator converts a fifth present edge to terminal density. Part~\go{4}{C} justifies this calculation. Controlling everything still present with the triangles suppressed takes substantially more work.

\clearpage
\section{What earlier estimates see}\label{earlier}
\lead{The number of edges.}
The packing problem goes back to Bollobás and Erdős \cite{BE}. Bohman, Frieze and Lubetzky \cite[Theorem~1]{BFL} proved \(M=n^{3/2+o(1)}\) with high probability. Joos and Kühn \cite[Theorems 1.2--1.3 and Conjecture 16.2]{JK} treated general hypergraph removal and predicted the constant. OpenAI \cite[Theorem~1.1]{OAI} proved
\[
               M/n^{3/2}\longrightarrow 1/(2\sqrt2)\quad\text{in }L^2 .
\]
Keevash \cite[Theorem~6.1]{Keevash} proved the corresponding limit for removal of a fixed strictly \(k\)-balanced \(k\)-uniform hypergraph from the complete \(k\)-graph, including the triangle case.

The priority representation, independent copies of a recursive survival test, stability estimates and the counting of repeated triangle queries follow the approach of \cite[§§2--6]{OAI} and \cite[§§2--5]{Keevash}. A calculation with one or two uniformly sampled edges suffices for the leading edge count. The tests here require control of cancellation, the joint distribution of a growing sample, or relative errors for very small probabilities.

\lead{Fixed patterns and fixed samples.}
An \cite[Theorems 1--2]{An} gives survival probability \((1+o(1))(2n)^{-b/2}\) for every prescribed copy of a \emph{fixed} triangle-free graph with \(b\) edges, as well as induced counts, a spectral bound and limiting joint laws of codegrees and distances on a fixed number of vertices. In particular the sampled codegrees tend jointly to independent Poisson variables of mean \(1/2\). The three precision requirements here are different.
\begin{itemize}\setlength{\itemsep}{2pt}
\item A raw four-cycle count is of order \(n^2\). The signed effect in Theorem~\ref{th:cycle} is of order \(n^{3/2}\), smaller by a factor of \(\sqrt n\). Relative \(o(1)\) errors in the uncentred terms need not cancel.
\item A critical sample has order \(\sqrt n\) vertices. A test of its full adjacency can depend on the exact positions of all the edges outside a spanning forest.
\item A graph \(K_{2,k}\) witnesses a codegree at least \(k\). For the maximum, \(k\) grows as \(\log n/\log\log n\), and a prescribed copy has probability smaller than every fixed inverse power of \(n\).
\end{itemize}

\lead{Static distributions.}
Jenssen, Perkins, Potukuchi and Simkin \cite{JPPS} study sampling from \(G(n,p)\) conditioned on triangle-freeness and estimating its conditioning probability. Our whole-graph reference additionally fixes degree parities and allows arbitrary weights across sizes. The direct sample reference has only the triangle restriction on the sampled positions. Theorem~\ref{th:global} makes no assertion about models that reweight graphs \emph{within} a size and parity class.

\clearpage
\section{Matching the edge count still leaves a discrepancy}\label{overlap}
We prove Theorem~\ref{th:global} from Theorem~\ref{th:cycle} and two estimates for a switching statistic. Write \(P=P_n\), \(p_m=P(M=m)\) and \(Q^*=\sum_m p_m U_{n,m}\). Put
\[
 \mu(G)=\min\{P(G),Q^*(G)\},\qquad \sum_G\mu(G)=1-\TV(P,Q^*).
\]
Any event rare under either law has small \(\mu\)-mass. This lets us use the symmetry of \(Q^*\) and the typical geometry of \(P\) in the same estimate, without assuming the laws are close.

For distinct \(u,v,x,y\), write \(c_{uv}(x,y)\) for the number of common neighbours of \(x,y\) outside these four labels. Define
\[
 \begin{split}
 B&=\tfrac14\sum_{u,v,x,y\ {\rm distinct}}
    (A_{ux}-A_{vx})(A_{uy}-A_{vy})
    [c_{uv}(x,y)-(n-4)q^2],\\
 S&=4(n-3)N_4q^5.
 \end{split}
\]
The sum is ordered. Each factor in parentheses colours an exclusive neighbour according to which of \(u,v\) it sees. The exclusive neighbours induce a bipartite graph. Interchanging the colours throughout a component preserves triangle-freeness and the edge count. The degree parities constrain the flips of odd components.

\lead{Two estimates.}
The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticObservedColorLimit.lean}{colour estimate} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticTrueDegreeNativeBiasTV.lean}{degree estimate}, applied together \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/TerminalDegreeLateEnergyThinSameMOne.lean}{under the deletion law}, give
\[
 \begin{split}
 \mu(E_c)&=o(1),\qquad E_c=\{S\le0\}\cup\{|B-2S|\ge S/8\},\\
 P(E_b)&=o(1),\qquad E_b=\{S\le0\}\cup\{|B-4(n-3)T_q|\ge S/8\}.
 \end{split}\tag{A}
\]
Part~\go{10}{I} explains the estimates and the constant \(2\). See also the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticPhysicalRatio.lean}{exact normalization} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticPhysicalSeparation.lean}{exceptional sets}.

\lead{Proof of Theorem~\ref{th:global}.}
Off \(E_c\cup E_b\) we have \(|X-2|<1/4\). This excludes \(|X-8/3|<1/4\). Hence
\[
 1-\TV(P,Q^*)\le P(|X-8/3|\ge1/4)+\mu(E_c)+P(E_b)=o(1).
\]
Equal weights on disjoint classes give \(\TV(P,Q^*)=\mathbb E\,\TV(P(\cdot\mid M),U_{n,M})\), proving the conditional assertion. For \(Q=\sum w_mU_{n,m}\) and \(K\ge1\), the overlap on classes with \(w_m\le Kp_m\) is at most \(K\sum_G\mu(G)\). The other classes have total \(P\)-mass at most \(1/K\). Let \(n\to\infty\), then \(K\to\infty\). \hfill\(\square\)

The argument needs no typical value of \(X\) on any particular static class. In particular (A) does not identify a universal four-cycle threshold test on all such classes.

\clearpage
\section{How much information does a sample retain?}\label{masked}
\lead{Critical samples.}
Explore the induced graph in breadth-first order. Recording how many children each vertex discovers gives a forest. We also need every surplus edge. When a child enters the queue, it can see an older active vertex. Whether it does depends on the host labels of its parent and that older vertex. These labels also help determine past surplus edges, so conditioning on the record can bias the next probability.

Part~\go{11}{J} compares the integer discovery counts, keeps the hidden labels, and estimates the whole sequence of extra edges. The key is to delay conditioning on the last few generations. If the conditional probability of any extra edge in each batch given the fine past is at most \(\beta\), the effect of conditioning on the last \(h\) batches is at most \(4h\beta^2\) on average (\subgo{11}{3}{J.3}). The total cost tends to zero even when the expected number of extra edges grows. At the next empty queue we can compare the remaining graph separately. There are then no edges across the cut.

\lead{The size of the window.}
Let \(D=(n-1)q\). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticTrueDegreeGateHostEdgeMassFinish.lean}{edge-count estimate} used for deterministic sizes gives \(M-n^{3/2}/(2\sqrt2)=o_{\mathbb P}(n^{4/3})\). Hence \(q^{-1}=\sqrt{2n}+o_{\mathbb P}(n^{1/3})\). Both sizes of Theorem~\ref{th:sample} have \(r^{1/3}|rD/n-1|=O_{\mathbb P}(1)\). Applying \go{11}{J} in a fixed sufficiently wide window gives its positive assertions. The accuracy needed for this substitution exceeds that of the leading edge-count limit.

\lead{A subset of the observed pairs.}
Write \(J\subseteq\binom{[r]}2\) for a predetermined set of pairs and \(t(J)\) for the number of triples with all three pairs in \(J\). The following \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeCriticalGrowingDeterministicMasks.lean}{uniform estimate} includes the full sample. With
\[
 R_n=\left\lfloor\sqrt{2n}+\tfrac18 n^{1/3+1/10240}\right\rfloor,
\quad \nu_J=\operatorname{Ber}(q)^{\otimes J},
\quad A_J=\{\text{no triangle entirely in }J\},
\]
we have, for \(H_r|_J\) the vector of queried entries,
\[
 \max_{r\le R_n}\ \max_{J\subseteq\binom{[r]}2}
 \TV\big(\mathcal L(H_r|_J\mid G_*),\nu_J(\cdot\mid A_J)\big)\probto0 .
 \tag{B}
\]
The maximum ranges over fixed masks, with no sequential choice of the next pair based on earlier answers. A bipartite mask therefore gives independent edges to this accuracy. The distance to the unconditioned \(\nu_J\) is, uniformly,
\[
                     1-\exp(-q^3t(J))+o_{\mathbb P}(1). \tag{C}
\]
For the full critical sample the exponent tends to \(1/6\) in absolute value. For \(rq\to\lambda\in(0,1)\) it tends to \(\lambda^3/6\).

\clearpage
\subsection{Why partially hidden triangles disappear}
Here is a direct deduction of (B)--(C) from the full adjacency estimate at \(R=R_n\). Conditional on the host, the first \(r\) draws from \(R\) ordered draws have the exact law at \(r\). Pad \(J\) with unobserved pairs up to \(R\). It suffices by contraction of TV to analyse the projection of \(\tf(R,q)\). We work where \(Rq=O(1)\).

Start with product edges and let \(A=A_J\), \(B=\{\text{no triangle using a hidden pair}\}\). Given the visible bits \(Y\), take two independent completions, with events \(B_1,B_2\). The density of the visible law under the full conditioning relative to \(\nu_J(\cdot\mid A)\) is \(\Pr(B\mid Y)/\Pr(B\mid A)\) on \(A\). Its second moment is
\[
                 \frac{\Pr(A)\Pr(A\cap B_1\cap B_2)}{\Pr(A\cap B)^2}.
\]
For any of these no-triangle probabilities, list the forbidden triangles once each, writing \(E_i\) for the event that triangle \(i\) occurs. With \(N\) events,
\[
 \log\Pr\Big(\bigcap_i E_i^c\Big)
    =-Nq^3+O\Big(Nq^6+\sum_{j<i:\,j\sim i}\Pr(E_i\cap E_j)\Big).
\]
Here \(j\sim i\) means sharing a bit. Indeed, conditioning on no prior occurrence gives an upper bound \(q^3\) on the next probability by positive association of independent bits. For a lower bound first forbid only earlier events using disjoint bits. This leaves the probability \(q^3\) unchanged. Subtract the costs of the remaining earlier intersections, each bounded by its unconditional probability by the same association. Dropping the conditional denominator only lowers the result. Taking logarithms gives the estimate. The association used here follows by conditioning on the last bit and inducting, since two increasing functions of one bit have nonnegative covariance.

Distinct triples sharing a bit contribute \(O(R^4q^5)\). The same partially visible triple in two completions requires at least four bits, giving \(O(R^3q^4)\). The counts \(N\) in the numerator are \(t(J)\) and \(2\binom R3-t(J)\). Their leading terms cancel the denominator. The density thus has variance \(O(R^{-1})\) and TV cost \(O(R^{-1/2})\) by Cauchy--Schwarz. Finally \(\Pr(A)=\exp(-q^3t(J)+O(R^{-1}))\), and conditioning a law on \(A\) costs precisely \(1-\Pr(A)\) in TV. This proves (B)--(C).

\lead{What if the original labels are disclosed?}
The sample then agrees with the host with certainty. Given the labels, the probability of any one prescribed adjacency under the independent reference is at most \((1-q)^{\binom r2}\) when \(q\le1/2\). At critical size this tends to zero and the conditioning probability stays bounded below. Hence disclosing the injection changes the conclusion.

\clearpage
\subsection{Failure at a fixed multiple of the critical size}\label{failure}
A sample from a given host must occur somewhere in it. At a large enough constant multiple of the critical size, a typical reference graph contains a subgraph so dense that even the union over all placements in the host has negligible probability. This proves the last assertion of Theorem~\ref{th:sample}.

\lead{One round suffices.}
Set \(c=3.7\), \(k=\lfloor c/q\rfloor\). For the moment assume \(q\sim(2n)^{-1/2}\), so \(n=O(k^2)\) and \(kq\to c\). In \(G(k,q)\) retain precisely the vertices of degree at least three and the edges between them. Let \(V,E\) be the two resulting counts. Then
\[
 \begin{aligned}
 V/k&\probto a=1-e^{-c}(1+c+c^2/2),\\
 E/k&\probto b=\tfrac c2\big(1-e^{-c}(1+c)\big)^2 .
 \end{aligned}
\]
The first mean follows from the binomial degree law. Conditional on a given edge, its endpoints need two other neighbours each and their remaining degrees are independent binomials. This gives the second mean. For concentration, resample one edge. The counts can change only if the bit changes, with probability at most \(2q\). Only the two endpoint statuses can change. Each such change occurs across degrees two and three, so the change in the edge count is bounded by seven. Summing the mean squared changes gives variances \(O(k^2q)=O(k)\) by the resampling inequality, equivalently by the martingale of successive bit exposures and conditional Jensen.

Here \(a<0.715\) and \(b>1.445\), so \(E\ge2V+0.01k\) with high probability. The absence of triangles has probability tending to \(e^{-c^3/6}>0\) by the preceding calculation. The same count inequality therefore holds after conditioning.

\lead{Counting placements.}
For a subset of \(v\) retained positions and an injection of those positions into the given host, the induced pattern is fixed. If it has \(e\ge2v+0.01k\) edges, the unconditional probability of matching it is at most \(q^e\). Ignoring the selection rule only enlarges the upper bound. Thus the probability of any such match is at most
\[
                 \sum_v\binom kv n^v q^{2v+0.01k}
                  =(1+nq^2)^k q^{0.01k}=o(1).
\]
Every host sample belongs to the set of patterns embeddable as induced subgraphs. Testing membership separates the two laws.

\lead{Extension to every fixed \(\lambda\ge3.7\).}
For \(K=\lfloor\lambda/q\rfloor\ge k\), apply the same membership test to the first \(k\) positions. The host probability is one. Under unconditioned \(G(K,q)\) it tends to zero by the calculation at \(k\), and conditioning costs at most a bounded factor for fixed \(\lambda\). Since \(q\sqrt{2n}\probto1\), the result holds in probability over \(G_*\). \hfill\(\square\)

\clearpage
\section{Why the maximum codegree has constant two}\label{maximum}
The event \(C(u,v)\ge k\) has a certificate consisting of \(k\) distinct vertices adjacent to both \(u\) and \(v\). We call the \(2k\) required edges a \emph{book}. Its anchors \(u,v\) cannot be adjacent if \(k>0\). For \(p_*=(2n)^{-1/2}\) the independent probability of a prescribed book is \(p_*^{2k}\). We need relative precision even when that quantity is smaller than the probability of failure of our preliminary estimates.

\lead{Keep one common event.}
Let \(\mathcal G\) be the event that the preliminary estimates hold through the deterministic stopping step used for the continuation. It is the same event for every choice of the anchors and common neighbours. Parts~\go{12}{K} and \go{14}{L} give the following bounds for \(k=O(\log n/\log\log n)\). For any one book \(F\), and any two books with union \(J\),
\[
 \Pr(\mathcal G,\ F\subseteq G_*)=(1+o(1))p_*^{2k},\qquad
 \Pr(\mathcal G,\ J\subseteq G_*)\le(1+o(1))p_*^{e(J)}.
\]
All edges of the union are counted once. The lower bound compares independent survival tests after conditioning them all to succeed. A repeated priority is witnessed by at most two branches, so conditioning costs only the reciprocal of the probabilities that those branches fail to delete their roots. The upper bound omits triangles using two requested edges. On success none was accepted, even if the two edges belong to different books.

\lead{Proof of Theorem~\ref{th:max}.}
Count all surviving books on \(\mathcal G\), setting the count \(X_k\) to zero elsewhere. With \(k\sim a\log n/\log\log n\), Stirling's formula gives
\[
 \mathbb E X_k=(1+o(1))\binom n2\binom{n-2}k(2n)^{-k}
              = n^{2-a+o(1)} .
\]
For \(a>2\) the chance of any book is at most \(\Pr(\mathcal G^c)+\mathbb E X_k=o(1)\). For \(0<a<2\), disjoint pairs of books contribute at most \((1+o(1))(\mathbb E X_k)^2\). After division by that square, pairs with distinct anchors and at least one common vertex contribute \(O(k^4/n)\), and pairs with identical anchors contribute at most \(n^{a-2+o(1)}\) (\go{13}{M}). Thus \(\Pr(X_k>0)\to1\) by the second moment inequality. Letting \(a\) approach two from either side proves the theorem. \hfill\(\square\)

\lead{A sharper sufficient condition for separation.}\phantomsection\label{core}
The placement test of \S\ref{failure} also works for every fixed \(\lambda>c_2\simeq3.588047\), the \(2\)-orientability constant \cite[§3.3]{KMT}. Write \(\psi_j(x)=\Pr\{\operatorname{Poisson}(x)\ge j\}\),
\[
 f(x)=x/\psi_2(x),\qquad g(x)=x\psi_2(x)-4\psi_3(x).
\]
Define \(c_2=f(x_0)\) where \(g(x_0)=0\) in \((2.68,2.69)\). Indeed \(g(2.68)<0<g(2.69)\), and
\(\psi_2^2 f'=g'=1-e^{-x}(1+x+x^2)>0\) for \(x\ge2.68\).

Take \(x>x_0\) with \(c=f(x)<\lambda\), so \(c>\min f\) and \(x\) is the largest solution of \(f(x)=c\). For \(r=\lfloor\lambda/q\rfloor\), the \(3\)-core of \(G(r,c/r)\), its largest induced subgraph of minimum degree at least three, has \(V\) vertices and \(E\) edges with
\[
 (V/r,E/r)\probto\big(\psi_3(x),x\psi_2(x)/2\big)
\]
by Pittel, Spencer and Wormald \cite{PSW} in the form of \cite[Theorem 1.1(ii)]{JL}. Hence \(E-2V\ge\delta r\) with high probability for \(0<\delta<g(x)/2\). Since \(rq\to\lambda\), a monotone coupling gives such a vertex set in \(G(r,q)\) as well. Conditioning on triangle-freeness costs a bounded factor. The probability of any induced match on such a set in the host is at most \(O((1+nq^2)^r q^{\delta r})=o(1)\). Thus \(d_r(G_*)\probto1\).

\clearpage
\section{Guide to the proofs and formal statements}\label{formal}
The mathematical details below and the accompanying Lean~4 proofs are complementary. We state the estimates used in each reduction. Some long estimates, in particular the full signed drift bound and the exploration estimates before and after the surplus comparison, are cited from the formal development. The printed arguments explain the cancellations and derive the conclusions from those inputs. They do not reproduce every intermediate lemma of the formal proofs.

\begin{center}
\small\renewcommand{\arraystretch}{1.21}
\begin{tabular}{@{}p{.12\linewidth}p{.632\linewidth}r@{}}
\toprule
Part & Question & Page\\ \midrule
\go{3}{A}--\go{2}{B} & How large is the signed predictor before the final deletions? & \pageref{part3}\\
\go{4}{C}--\go{5}{D} & Which terms remain after restoring the two diagonals? & \pageref{part4}\\
\go{6}{E}--\go{7}{F} & How do adjacent edges share a deletion time? & \pageref{part6}\\
\go{8}{G}--\go{9}{H} & How does a repeated triangle affect a single edge? & \pageref{part8}\\
\go{10}{I} & Why do uniform colour switches give the constant two? & \pageref{part10}\\
\go{11}{J} & How can one recover the full labelled sample? & \pageref{part11}\\
\go{12}{K}--\go{13}{M} & How likely are one and two growing books? & \pageref{part12}\\
\hyperref[more]{N} & How does the statistic relate to the spectrum? & \pageref{more}\\
\bottomrule
\end{tabular}
\end{center}
\lead{Theorems~\ref{th:global} and \ref{th:cycle}.}
The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleNativeTerminalEndpoints.lean}{three final statements} give the coefficient, matched sizes and arbitrary mixtures. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/UniformDeletionLaw.lean}{finite law identity} identifies every adjacency event with the recursion averaging uniformly over the live triangles. The two distinguished labels in that proof are ordinary vertices, so a carrier of size \(n-2\) handles order \(n\). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/JSP960EndpointNormalization.lean}{statistic identity} divides the ordered cycle sum by eight. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/SameMFiberNativeSpecialization.lean}{mixture construction} permits extra nonempty parity classes. Give inadmissible sizes weight zero.

\lead{Theorem~\ref{th:sample}.}
The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeCriticalSignedComplete.lean}{density-dependent} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeCriticalNominalSignedComplete.lean}{deterministic} sample results include conditional convergence. Both use the actual density. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/JSP960CriticalGrowingWindowEndpoints.lean}{growing window} includes (B). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/JSP960SupercriticalQueryContrastEndpoints.lean}{supercritical results} include \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQuerySupercriticalFilterActual37.lean}{\(3.7\)} and fixed multipliers above four. The extensions in \S\ref{failure} and on p.~\pageref{core} are paper proofs outside these Lean statements.

\lead{Theorem~\ref{th:max}.}
The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookJointSurvivalUniformDeletionTheorem.lean}{maximum codegree theorem} uses the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookJointSurvivalOriginalDeletionMaximum.lean}{uniform deletion law}. Its proof and the sampling proofs belong to the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/README.md}{base project}. The whole-graph proofs use the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/README.md}{continuation} with its own source selection. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/checks/README.md}{recorded checks} for that selection cover the three whole-graph results and both finite identifications.

All project links refer to \href{https://github.com/ChanTinPing/QRS/tree/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0}{revision \texttt{9c3b4b25c774}} (Lean 4.19.0). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/README.md}{additional notes} discuss wider sampling windows, bipartite observations and the graph outside the largest component. These extensions are separate from the formal claims above.

\clearpage
\section{Survival tests and the estimates used below}\label{technical}
\kicker{THE RANDOMNESS AFTER A FIXED NUMBER OF STEPS}
Write \(H\) for the graph at a deterministic number of accepted deletions, at density \(p\sim n^{-1/2+\epsilon}\) on reaching that step. For the four-cycle comparison we use the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookJointSurvivalIntegerPadded.lean}{common cut} of the formal proof, with \(\epsilon=10^{-10}\) and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookSingleSurvivalIntegerCut.lean}{accepted step} \(\lfloor\binom n2(1-n^{-1/2+\epsilon})/3\rfloor\). This rounds the target edge count up by less than three. Arguments describing the dependence on the cut allow other sufficiently small fixed exponents. The word \emph{prefix} means the history up to this step, and the \emph{continuation} uses fresh priorities on the triangles of \(H\). Write
\[
 d=np,\quad h=np^2,\quad Q(t)=(1+2ht)^{-1/2},\quad
 q_0=Q(1),\quad p_*=(2n)^{-1/2}.
\]
Thus \(p q_0/p_*=1+O(h^{-1})\). Below \(P\) in error bounds denotes a possibly different fixed power of \(1+\log n\) at each occurrence. Local letters for graph parameters are reset at the start of each part. Equations are numbered locally.

\lead{Recursion.}
A triangle is also called a \emph{type}, its priority a \emph{clock}, and its three edges its \emph{resources}. To test whether an edge survives to time \(t\), inspect the triangles containing it, in priority order up to \(t\). A triangle at \(u\) deletes it if the other two edges have jointly survived up to \(u\). Test that pair recursively, merging its two candidate lists in priority order and omitting the parent triangle. Expose the candidate clocks at each call, including those whose children will never be visited. Stop at the first successful deletion. The recursion is exact by induction, since times strictly decrease.

The \emph{independent cover} instead uses a private clock each time a triangle occurs in the recursion. Separate branches are now independent even if their labels coincide. If \(m_e(t)\) is the resulting survival probability and \(m_{e,T}(t)\) omits parent \(T\), then
\[
 I_{e,T}(t)=\int_0^t m_{f,T}(s)m_{g,T}(s)\,ds,\qquad
 m_e(t)=\prod_{T\ni e}(1-I_{e,T}(t)),
 \qquad T=\{e,f,g\}.
\]
Omit one factor to obtain \(m_{e,T}\). These formulas follow by conditioning on each candidate clock \cite[Proposition 3.4]{OAI}. On a finite graph the probability of exploring a decreasing path of length \(\ell\) is bounded by \((2n)^\ell/\ell!\), which justifies the recursion. Absent edges have zero survival.

\lead{Why signed sums arise.}
In the actual test a repeated type reuses the original clock. Couple both tests by using the private value at the first read of each type. The tests agree until a repeat. An unsigned count of repeats suffices for the leading mean but loses too much for \(T_q\). When an earlier deletion prevents a later one, successive layers of the recursive probability contribute opposite signs. Parts~\go{3}{A}--\go{9}{H} retain those signs before estimating the totals.

\clearpage
\subsection{A common event for many prescribed edges}\label{spread}
We use the following early-process estimates. Up to the chosen step, with failure probability \(n^{-\omega(1)}\), all degrees and pair codegrees are \(np_i\) and \(h_i=np_i^2\) to relative error \(O(n^{-\kappa})\), for some fixed \(\kappa>0\) and current density \(p_i\). In each vertex link (the graph induced on the neighbours), the adjacency operator divided by \(h_i\) differs from the averaging projection in Euclidean operator norm by \(O(n^{-\kappa})\), decreasing \(\kappa\) if necessary. We use the uniform prefix and link estimates of \cite[Lemmas 7.15 and 10.1]{JK} as specialized in \cite[Proposition 2.2 and §4.2]{OAI}. The proposition uses one particular cut. To vary the cut, as in \cite[Lemma~3]{An}, one tracks the fixed even link walks at the lowest chosen exponent, with length large enough for the trace bound. The same estimates through the earlier steps use the same stopping event. Replacing the density with \(2e(H_i)/n^2\) changes relative errors by \(O(1/n)\).

\lead{A useful consequence.}
Let \(\mathcal G\) be the common, label-invariant event of the prefix estimates. For any deterministic set \(J\) of \(s\) edges on at most \(n^\theta\) vertices, with fixed \(0<\theta<1/2\), one has for some \(c>0\)
\[
 \Pr(J\subseteq H,\mathcal G)\le (p\,e^{O(n^{-c})})^s. \tag{D}
\]
For fixed \(s\) the probability is \((1+o(1))p^s\).

Indeed, as long as \(J\) survives, count the triangles which can delete one of its edges. The sum of the codegrees is \((1+O(n^{-\kappa}))s h_i\). Multiple counting costs at most the sum over vertices \(x\) of the edges in the link induced on \(S_x=N_J(x)\). Each count is at most
\[
 \tfrac12 h_i |S_x|\big(|S_x|/d_{H_i}(x)+O(n^{-\kappa})\big).
\]
Since \(d_{H_i}(x)\gg n^{1/2}\), the total correction is \(O(n^{-c}s h_i)\). The number of available triangles is \((1+O(n^{-\kappa}))e(H_i)h_i/3\). The hazard is therefore \(3s(1+O(n^{-c}))/e(H_i)\). For the upper bound discard paths failing the estimates as soon as they fail. Multiplying the resulting survival bounds and using \(\sum_i3/e(H_i)=\log(1/p)+O(1/e(H))\) proves (D) with a smaller \(c\). For the reverse bound at fixed \(s\), subtract the probability of first failure at each step, totalling \(n^{-\omega(1)}\), and use \(\sum_i e(H_i)^{-2}=O(1/e(H))\).

In the applications, a \emph{birth} along an edge introduces a new label and two edges. Thus after summing labels its typical cost in (D) is \(np^2=h\). An \emph{extra edge} between already named labels costs \(p\) with no compensating label factor. This distinction will control errors involving several dependent branches.

\clearpage
\subsection{From survival tests to the signed statistic}\label{technical2}
For the independent cover the comparison curve \(Q\) solves \(Q'=-hQ^3\), \(Q(0)=1\). With normalized time \(s=-\log Q(t)\), the linearized equation for logarithmic deviations has generator \(-C\), where \(C_{ef}=1/h\) for distinct edges of a common triangle and zero otherwise. The link bounds give
\[
 \sup_{0\le s\le \frac12\log(1+2h)}\|e^{-sC}\|_{\infty\to\infty}\le P .
\]
The same bound holds in \(\ell^1\) by symmetry. See \cite[Propositions 4.1--4.2]{OAI} for the link argument and product equations. In particular, in the fixed polynomial range with the above power savings, the relative errors of the independent probabilities compared with \(Q(t)\) are \(O(n^{-c})\) for some \(c>0\). A candidate has success probability \(O(\log h/h)\). Parts~\go{3}{A} and \go{2}{B} also use the stronger quantitative estimates for the evolving predictor specified there.

\lead{Proof of Theorem~\ref{th:cycle} from the four estimates.}
For each cycle suppress the four triangles on its labels, and expand the product of its four centred indicators about their conditional means. This is a separate experiment for each cycle. A single deviation has zero conditional mean. After summing over cycles, four terms remain. The following table gives their limits in units \(N_4 p_*^5\). Links identify the corresponding steps in the formal argument.
\begin{center}
\small\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}p{.68\linewidth}cl@{}}
\toprule
Contribution & Limit & Details\\\midrule
\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleRestoreActualTwoSided.lean}{Effect of restoring internal triangles} & \(8/3\)&\go{4}{C}, \go{5}{D}\\
\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleTerminalFromPrivateForecast.lean}{Product of the four centred conditional means} & \(0\)& \go{3}{A}--\go{2}{B}, \go{7}{F}--\go{9}{H}\\
\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleAdjacentNativeLocalBoxAllTail.lean}{Two deviations on adjacent edges} & \(0\)&\go{6}{E}--\go{7}{F}\\
\href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleHigherOffNativeAbsTail.lean}{An opposite pair, three or four deviations} & \(0\)&\go{5}{D}\\
\bottomrule
\end{tabular}
\end{center}
For the product term the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleTerminalFromJointThinPath.lean}{signed prefix estimate} first controls the independent predictor. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleEffectiveSignedResourceProxyPathActualRankPrivateTerminalWhp.lean}{terminal marginal estimate} controls the change to actual marginals (\subgo{9}{5}{H.5}). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/TrueFourCycleNativeTerminalConcentration.lean}{conditional variance estimate} bounds the noise about the conditional mean. For the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleEffectiveProxyForecastNativeFinish.lean}{private predictor} and the actual graph (below), the changes of centre are negligible. Thus the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleTerminalCoefficientFromNativeSectors.lean}{sum of the four contributions} gives \(T_q(A)/(N_4p_*^5)\probto8/3\). The edge-count limit gives \(q/p_*\probto1\), proving Theorem~\ref{th:cycle}. \hfill\(\square\)

{\small\phantomsection\label{observedcentre}\lead{Changing the centre in the actual graph.}
For \(c\) between \(p_*\) and \(q\), put \(B=A-c(J-I)\), with \(J\) all ones. Set \(z=d-(n-1)q\mathbf1\) for the terminal degree deviations and \(s=(n-1)(q-c)\). By \S\ref{masked}, \(s=o_{\mathbb P}(n^{1/3})\) uniformly. We use only \(\max d_i=O(\sqrt n)\) and \(\|z\|_2^2\le n^{3/2+1/12}\) with high probability, as in \subgo{11}{1}{J.1}. Since \(B\mathbf1=z+s\mathbf1\), the total weight of ordered three-step walks is
\[
 \mathbf1^{\mathsf T}B^3\mathbf1=z^{\mathsf T}Bz+2s\|z\|_2^2+ns^3
          =O_{\mathbb P}(n^{2+1/12}).
\]
Indeed the absolute row sums are \(O(\sqrt n)\), which bounds the operator norm. Walks repeating a vertex have absolute weight in total \(O(n^2)\). Fix a repeated pair of positions, choose the first label and sum along at most two steps to new labels using the row bound, bounding other entries by one. Each simple three-step path closes to a unique cycle, so \(-2\partial_c T_c(A)\) is the ordered simple-path sum. Multiplication by \(|q-p_*|=o_{\mathbb P}(n^{-2/3})\) gives \(T_q(A)-T_{p_*}(A)=o_{\mathbb P}(b_n)\).\par}

Prefix estimates are averaged over the random prefix unless explicitly uniform.

\clearpage

\appendix
\clearpage\hypertarget{part3}{}\section{Following the independent predictor along the deletion history}\label{part3}

Write \(\mathcal T_c=T_c\). At a deterministic cut we can compute a prediction for \(\mathcal T_{p_*}\) by giving each edge its independent survival probability. As the random graph changes, that prediction has a martingale part and a predictable drift. The former is small by a direct second moment estimate. For the latter we first derive an absolute bound, then explain where the signs matter.

Let \(H_i\) be the accepted-step graph, \(p_i=M(H_i)/\binom n2\), \(h_i=np_i^2\), \(d_i=np_i\), and \(p_*=(2n)^{-1/2}\). Use \(m_i=\widehat m(H_i)\) for the independent-occurrence cavity field (zero for absent edges), not the conditional marginal. For a symmetric off-diagonal array \(m\), write \[
 F(m)={\cal T}_{p_*}(m),\qquad D_e(m)=\partial_{m_e}F(m),
\] so \(D_{\{u,v\}}\) has one term for each injective signed 3-path from \(u\) to \(v\). The matrix diagonal is zero. The sign centre stays at the same terminal nominal \(p_*\) during every actual step. Changing \(p_i\) only renormalizes the estimates of the matrix of weights.

Choose \(p_H=n^{-1/2+\epsilon_H+o(1)}\) with \(2/15<\epsilon_H<1/6\), and \(p_L=n^{-1/2+\epsilon_L+o(1)}\) with any fixed \(0<\epsilon_L<\epsilon_H\). The cuts are deterministic accepted counts rounded to the process lattice. On the real stopped trajectory use the uniform degree, codegree and link estimates of §\ref{spread}, together with the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/TrueFourCyclePrefixSignedGradientAssembly.lean}{weighted gradient estimates}. Choose the fixed wheel list using the lower exponent and track it uniformly by the prefix stopping theorem, which avoids taking a union of snapshot statements. Logarithm powers may depend on this fixed list and the endpoint exponents.

\hypertarget{sec3-1}{}\subsection{The one-step drift}

At a good pre-state \(H\), let \(T\) denote a possible selected real triangle and let \(q^T(a)\) be the survival array on independent covers with type \(T\) independently made a time-zero deletion at each occurrence with probability \(a\). Then \(q^T(0)=m(H)\) and \(q^T(1)=m(H-E(T))\) exactly. Taylor expansion gives the integral in (1), since the sum of first derivatives vanishes. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleSameMOrdinaryThinSignedPrefix.lean}{prefix comparison} uses two different norm bounds. With \(q_0=(1+2h)^{-1/2}\), \(P=\operatorname{polylog}(n)\), and \(\mathfrak T\) the real number of live triangles, they are \[
 \begin{aligned}
   &0\le q_e^T(a)\le Cq_0 A_{H,e},\qquad
      \|m(H-E(T))-m(H)\|_1\le Pq_0
         \\[-1pt]&\hspace{1em}\text{for each deletion};\\
   &\rho_e(H):=\mathbb E_i[m_{i+1,e}-m_{i,e}]
     =\frac{1}{\mathfrak T}\int_0^1(1-a)\sum_{T\subset H}(q_e^T)''(a)\,da,
       \qquad |\rho_e(H)|\le Pq_0/\mathfrak T
         \\[-1pt]&\hspace{1em}\text{for each occupied resource}.                         
 \end{aligned}\tag{1}
\] The first line is from the first-derivative aggregate \textbf{over resources for a fixed type}, not from the second line's signed type aggregate \textbf{at a fixed resource}. These deterministic gate estimates require only the good current graph/operator bounds and a fixed positive lower density exponent for absorption. The cover identity and the corrected max/mixed norm estimates apply starting at the denser \(p_H\), since their source bounds use only the same inputs including \(c_e=O(h)\). No separately guarded next graph is needed for the first line: its gate interpolation includes the potentially stopped last jump. The true Markov transition selects \(T\) uniformly on live triangles.

\hypertarget{sec3-2}{}\subsection{Taylor remainder and martingale}

For any \(m\) on the straight segment between the two endpoints of this step, (1) implies \[
 |m-p_*(J-I)|\le C h^{-1/2} S,\qquad S=A_H+p(J-I).
\] The nonnegative matrix \(S\) has row sums \(O(d)\), distinct-endpoint entries of \(S^2\) of order \(O(h)\), and diagonal entries of \(S^2\) of order \(O(d)\). Thus \(\max_e |D_e(m)|=O(h^{-3/2}d(1+h))=O(\sqrt n)\), with the intermediate row corresponding to the endpoint controlled by the diagonal of \(S^2\). The simple-cycle Hessian has zero diagonal by squarefreeness. For adjacent distinct edges it is bounded by a two-path between their other endpoints, at most \(C h^{-1}(S^2)_{uv}=O(1)\) for \(u\ne v\). For disjoint edges there are at most two completing pairs, each bounded by \(O(h^{-1})\). Thus every Hessian coordinate along the segment is \(O(1)\).

Let \(m'=m(H-E(T))\). Taylor and (1) give \[
 \begin{gathered}F(m')-F(m)=\sum_{e\in E(H)} D_e(m)(m'_e-m_e)+O(P/h),\\
 \mathbb E_i\Delta F(m_i)=\sum_{e\in E(H_i)}D_e(m_i)\rho_e(H_i)
                                     +O(P/h_i).\end{gathered}\tag{2}
\] The centre is common with no time or density derivative. The accumulated remainder is \(O(Pn/p_L)\), since there are \(\binom n2/3\) steps per unit density and \(\sum_i h_i^{-1}=O(n/p_L)\). The conditional squared-step bound is \(O(Pn/h_i)\) by (1) and the gradient sup bound. Stop on the first failing pre-state, counting the jump out of the last good pre-state. The stopped martingale variance is \(O(Pn^2/p_L)\), and its size is \(O_{\mathbb P}(Pn/\sqrt{p_L})\), also uniformly over intermediate cuts by the maximal inequality. Both errors are \(o_{\mathbb P}(n^{3/2})\) for every fixed positive lower exponent. Removing the stop costs only the high-probability joint guard. The remaining term is the \textbf{predictable signed pairing} \[
      {\cal I}_{H,L}
         =\sum_{i=i_H}^{i_L-1}\sum_{e\in E(H_i)}D_e(m_i)\rho_e(H_i).
                                                                         \tag{3}
\] Equations (1) and (3) use only visited pre-states and deterministic functions thereof. They avoid a Palm division at a graph close to actual termination.

\hypertarget{sec3-3}{}\subsection{An absolute estimate for the drift}

At a good pre-state write \(m-p_*(J-I)=r_0(B+E)\), with \(r_0=p_*/p\), \(B=A_H-p(J-I)\), \(E=m/r_0-A_H\). The uniform ungated field estimate for this part of the argument has \(|E|\le \alpha A_H\) with \(\alpha\le P h^{-1/2}\). Put \(W=B+E\). Then \[
 |(W^2)_{uv}|\le P\sqrt h\ (u\ne v),\qquad
 (W^2)_{uu}\le Cd,\qquad
 \|W^2\|_{\rm F}^2\le P nd^2.                                          \tag{4}
\] Indeed \(|BE|\le\alpha S A_H\) entrywise, and \(S A_H\) has off-diagonal entries \(O(h)\) and diagonal \(O(d)\). Use its transpose for \(EB\), and \(|E^2|\le\alpha^2A_H^2\). Add the original \(B^2\) estimates. This avoids an unrestricted operator-norm perturbation of \(B\).

Each restricted Gram \(\|P_vW^2P_v\|_{\rm op}\le P d\sqrt h\), with \(P_v\) the projection to the original occupied neighbour set, so \(\sum_v\sum_{u\in N_H(v)}|(W^3)_{uv}|^2\le Pnd^3\sqrt h\). The repeated-endpoint correction to \((W^3)_{uv}\) is \(W_{uv}[(W^2)_{uu}+(W^2)_{vv}-W_{uv}^2]\), order \(O(d)\) per occupied pair. Cauchy--Schwarz over occupied pairs and multiplication by \(r_0^3\) give \[
             \sum_{e\in E(H)}|D_e(m)|
                 \le P r_0^3nd^2h^{1/4}\le P n^2h^{-1/4}.            \tag{5}
\] Since \(\mathfrak T\asymp ndh=n^{3/2}h^{3/2}\), the uncorrected but valid pointwise bound (1) times (5) gives one step of (3) at most \(P\sqrt n\,h^{-9/4}\). With \(p=\sqrt{h/n}\), \(dp=dh/(2\sqrt{nh})\), summing on the deterministic grid gives \[
                        |{\cal I}_{H,L}|\le P n^2 h_L^{-7/4},         \tag{6}
\] the last lattice endpoint is dominated by the displayed integral bound. This is \(o(n^{5/3})\) when \(\epsilon_L>2/21\). The starting predictor is \(o_{\mathbb P}(n^{5/3})\) by the weighted thick estimate. Consequently this bound propagates to the prefix's computable predictor for every fixed \(\epsilon_L>2/21\) below the upper cut. Larger polynomial exponents are covered by the thick estimate. No actual suffix comparison at \(\epsilon_L>2/21\) is asserted.

\hypertarget{sec3-4}{}\subsection{The signed estimate at the final cut}

We record the weaker consequence first. For the small fixed final exponent, the continuation estimates of \go{5}{D} make the difference between the predictor at the lower cut and the observed statistic negligible on the larger \(n^{5/3}\) scale. Equivalently one can use the bound for the unmodified predictor from the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleTerminalFromJointThinPath.lean}{full signed comparison} together with the continuation estimates. Thus the starting estimate and (2)--(3) yield, with \(q_*=e(G_*)/\binom n2\), \[
                 {\cal T}_{q_*}(A_*)={\cal I}_{H,L}
                                         +o_{\mathbb P}(n^{5/3}).      \tag{7}
\] This coarser reduction alone cannot give a limit at scale \(n^{3/2}\). In particular (6) would improve to \(P n^2h_L^{-9/4}\) under an additional factor \(h^{-1/2}\) in the drift bound. Even this would give only the range \(\epsilon_L>2/27\) for an \(o(n^{5/3})\) conclusion by absolute summation.

\lead{The signed estimate used in the proof.}
The formal calculation takes the upper exponent \(3/20\), groups the differentiated terms by the paths leading to the two occurrences of a common type, and sums their signs before estimating the result. The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleThinNativeOwnerClosure.lean}{partition of the path terms} and the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleThinFreshLongSectorPath.lean}{long return estimate} give the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleNativeTerminalEndpoints.lean}{signed drift bound} at scale \(o_{\mathbb P}(n^{3/2})\). Together with the denser part of the evolution and the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleTerminalFromJointThinPath.lean}{change to the conditional density forecast}, this bounds the centred independent predictor at the required scale. Part~\go{2}{B} details the cancellation for one class of paths. The full estimate uses all classes, including paths with disjoint starting labels.
\clearpage\hypertarget{part2}{}\section{Two branches that return to the same edge}\label{part2}

Consider the second derivative in \go{3}{A} (1). Mark the two occurrences at which we differentiate. Follow their common ancestry (the trunk) until the paths diverge into two arms. We treat the case where the two marked occurrences refer to the same actual edge, their shared triangle has a new third vertex, and no other label is repeated. This is the case covered by the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleThinFreshShortSectorPath.lean}{short} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleThinFreshLongSectorPath.lean}{long} return estimates.

Use \(H,p,h=np^2,d=np,q_0=(1+2h)^{-1/2},S=\frac12\log(1+2h),\zeta=\log n/\sqrt h\), with fixed positive polynomial endpoint exponents. Let \(\sigma^{\rm ret}_e(a)\) be the signed sum over the indicated pairs of ordered marks in the second derivative of the cover survival at resource \(e\), over all common real types. In this sector the two formal exposing resources share one formal label \(x\). Their nonanchor formal endpoints realize the same real label \(v\). That is the only repetition among the positive-path labels, and the common type \(T=xvz\) has \(z\) outside the entire real positive-path label set. Then \[
     \mathbb E[\mathbf1_{\cal G}\|\sigma^{\rm ret}(a)\|_1]
                    \le P (nd) q_0 p(1+h\zeta)+n^{-M},              \tag{1}
\] uniformly in \(a\) and at deterministic indices, with \(P=\operatorname{polylog}(n)\) and any desired fixed tail power \(M\). Consequently this sector of the true synchronized-gate predictor's signed pairing, stopped and then unstopped, is \(o_{\mathbb P}(n^{3/2})\) on every fixed polynomial prefix interval.

\hypertarget{sec2-1}{}\subsection{The sign of a pair of marks}

In the cover each marked gate is a separate Bernoulli coordinate even if their two exposing edges have equal actual labels. Different formal occurrence lists remain different, with independent off-path clocks. The fork-product and ancestor-candidate Boolean differentiation gives sign \((-1)^{\ell+m}\), once for each positive trunk call (length \(\ell\)) and once for each positive call of the two arms (total length \(m\)). The two end-mark minuses multiply to plus. The sign depends only on the formal calls.

The only chosen formal resources mapping to \(xv\) are the two exposing resources: the formal anchor has no duplicate label, the repeated label \(v\) has exactly its two exposing occurrences, and the formal positive forest has at most one resource for each pair of its labels. The other two resources of \(T\) involve the fresh label \(z\) and cannot occur among the chosen focuses. No chosen positive call is of type \(T\). Thus no additional raw gate multiplier of type \(T\) occurs on any selected clock or unmarked factor in a chosen focus's list. It may occur arbitrarily within its independent off-path subtrees, where the same regular cavity approximation applies. For a bounded-log-length pattern the exact full-horizon response therefore differs in relative absolute error \(O(P\zeta)\) from sign \((-1)^{\ell+m}\) times the homogeneous product \(q_0\prod_{\text{positive calls}}q(t)^2\), integrated over its path-ordered clocks. The forced-off terminal mark regular factors cost only \(1+O(P/h)\). At any fixed completed positive union the eligible fresh gate tips are all common neighbours of \(x,v\) outside that union. They have size \(h(1+O(P\zeta))\), uniformly, by the codegree estimate and at most \(O(\log n)\) exclusions. A fresh tip never gives the omitted parent at a marked focus.

\hypertarget{sec2-2}{}\subsection{The path in the link of the common vertex}

A formal anchor is carried throughout both arms, so the selected pivot choices there are forced except the bounded initial focus choice. For given ordered arm lengths \(a,b\) and starting focus choices, traverse the first arm along the link of \(x\) to \(v\), then traverse the second in reverse. The extra link edge used for distinct endpoints is absent: both arms end at \(v\). The result is a link path of length \(m=a+b\).
\begin{itemize}
\item With the same initial focus \(xv_0\), its prescribed endpoints are \(v_0,v_0\). The only allowed return on the concatenated sequence is this prescribed closure. A positive arm may have length zero, in which case the other arm returns to that initial link vertex.
\item With distinct initial focuses \(xv_0,xw_0\), its endpoints are \(v_0,w_0\), and the fixed parent rim \(v_0w_0\) is not part of the traversed path. With that rim it forms a link cycle. Either arm may be empty.
\end{itemize}

Here ``simple'' means no repeated label internally and no additional occurrence of a prescribed endpoint. The only duplicate in the two formal arm representations is their join: its two terminal formal occurrences identify, but the concatenated link path has only one visit to it (except when it is the same-start closure with an empty arm). Earlier trunk labels outside the prescribed fork state must be avoided. For given ordered focus choices and split \(a,b\), reading a simple link path in this manner recovers the two formal arms uniquely. For long \(m\) this does not produce equal first outgoing occurrences at a fork or reuse its omitted parent. The short case below explicitly excludes those invalid local geometries.

\hypertarget{sec2-3}{}\subsection{Long paths and prescribed endpoints}

For \(m\ge m_0\) with sufficiently large fixed \(m_0\) and \(m=O(\log n)\), use the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleLongInjectiveLinkPin.lean}{simple link path estimate with prescribed endpoints} at length \(m\), not length \(m+1\). Uniformly given an injective earlier trunk, the fixed fork focuses and the split, there are \(h^m D_x^{-1}(1+O(P\zeta))\) allowable choices, where \(D_x=|N_H(x)|\). The endpoint-conditioned collision proof there covers both same and different prescribed endpoints and excludes the earlier trunk labels. Multiplying by the actual fresh-type choices \(h(1+O(P\zeta))\) gives \[
                     p\,h^m(1+O(P\zeta))
\] uniformly. This is the same coefficient as the corresponding case with distinct endpoints for a different reason: \(1/D_x\) comes from returning to the same actual focus, and the factor \(h\) comes from choosing the independent real gate type rather than an extra link step.

For no positive trunk, there are two root-anchor choices. With a nonempty trunk, there are four same-focus and two different-focus choices at the terminal merged call. For long arms these multiplicities are independent of the earlier labels, and the count above covers empty arms, when allowed, without extra normalization. Thus after replacing the homogeneous factors and geometric counts, the ordered split sum of length \(m\) is \((-2u)^m/m!\) at final call horizon \(u\), and the nonempty signed trunk kernel sums to \(-e^{-2(S-u)}du\) with the same first-rate-one/rest-rate-two convention for the trunk. Accordingly the leading long signed sum is polylogarithmic after extracting \(q_0 p\), by subtracting finitely many terms from \(e^{-2u}\) and keeping the negative trunk exponential. All local replacements and cutoff errors are bounded separately using the unsigned \(P q_0 p h\) budget (and a long-depth factorial tail). The error is \(P q_0 p h\zeta\) per root. This proves the long part of (1) even pointwise over roots.

\hypertarget{sec2-4}{}\subsection{Short paths and rooted returns}

For fixed \(m<m_0\), define the normalized path counts \(g_m^\circ(e)\) and \(g_m(f)\) using the exact local legal return paths above and including the choice of the fresh type in their counts. For the nonempty-trunk field, \(f\) is the incoming pivot of the final common call \(\Gamma\). Normalize each term by \(h^{m+1}a!b!\), and for a root fork by \(h^m a!b!\). In the local field the fresh gate tip is outside all local labels. Avoidance of the earlier trunk will be imposed together with the other backwards exclusions. Exclude two marks in the same call, coincident outgoing occurrences, or any candidate/survival path that would use its parent, before defining this field.

The local return walk is a simple link cycle after adjoining the prescribed parent rim in the different-focus case. The shortest same-focus length-two return cannot occur: with one empty arm it immediately traverses its parent triangle, while with both arms of length one it chooses the same outgoing candidate occurrence twice. A different-focus length-one return is the omitted parent. Thus allowable link cycles have length at least three. One can bound the total expected positive fields by counting these fixed rooted wheels.
\begin{itemize}
\item Root same-focus return of length \(m\) uses a local link cycle with \(m\) rim vertices and \(m\) rim edges, joined to the anchor by \(m\) spokes. Summed over roots this costs \(O(n h^m)\) in stopped expected embeddings before gate-tip choice.
\item Nonempty same-focus return. Add the final common call's third label and two edges (the starting focus is already a spoke in the wheel). That label cannot also occur along the arm walk with only one repeat. It is not an initial endpoint of either arm and would require a second positive repeat. The count is \(O(n h^{m+1})\) before gate-tip choice.
\item Nonempty different-focus return. The fixed parent rim makes a link cycle of length \(m+1\). The count is again \(O(n h^{m+1})\).
\end{itemize}

The estimates count only positive edges of the stated simple local templates via the stopped-prefix inclusion bound. For the type multiply these labelled counts by the deterministic \(O(h)\) choices for a fresh candidate at \(xv\). With the indicated normalizers this gives \[
 \mathbb E[\mathbf1_{\cal G}(\|g_m^\circ\|_1+\|g_m\|_1)]
                               \le P n h = P(nd)p .
\] No independence of the two arm ends or of the type count from the local wheel is required.

For a fixed completely labelled local configuration \textbf{including its chosen gate tip}, enumerate the earlier trunk backwards from the final pivot. Apart from the single prescribed repeated endpoint already in the local true configuration, all earlier labels must be distinct and must avoid the local real set, including the gate-tip label. Include all the distinct local real labels and the tip in the forbidden set, and every earlier backwards birth then must add one new real label. The prior permitted repetition lives entirely in the local arms/fork, since no nonlocal trunk label can be carried into either short arm unless it is initially in the local focus. Removing incompatible earlier trunks loses at most \(P/h\) of the standard unsigned \(2^k\) bound (after normalization), including parent reentry. Thus the earlier sign can again be summed by the exact \(\ell^1\)-bounded resource semigroup \(e^{-sC}\) as in the short injective proof. The root term is \(q_0\sum_m(-S)^m g_m^\circ\). The nonempty-trunk term is \(-q_0\int_0^S e^{-(S-u)C}\sum_m (-u)^m g_m\,du\). The legal-trunk and full-horizon approximations are bounded before this signed sum against \(P q_0 h\sum_m\|g_m\|_1\), with respective losses \(P/h\) and \(P\zeta\). This proves the fixed-short part of (1).

Divide (1) by the true pre-state triangle count \(\mathfrak T\asymp ndh\), integrate \(1-a\), and pair with the current signed predictor-gradient maximum \(P\sqrt n/\sqrt h\). The time-grid cost is \(P n^{3/2}\int_{h_L}^{h_H}(h^{-1}+\zeta)\,dh/h=o(n^{3/2})\) for fixed polynomial \(h_L\), after Markov and removing the stop. This completes the estimate of this class in the prefix drift. We next consider the effect of shared clocks in the continuation.
\clearpage\hypertarget{part4}{}\section{Restoring the triangles on a four-cycle}\label{part4}

This identifies the exact first-order response to a change in the list of admissible triangles. For each fixed labelled \(C_4\), compare the natural continuation to one with the four triangles on its four labels suppressed, using the \emph{same true initial snapshot}. The response equals \((8/3)(1-t^{3/2})p_*^5\) from any fixed suffix start \(t\), and \((8/3)p_*^5\) from a sufficiently late polynomial cut. Neither result identifies the unmodified terminal signed cycle itself, since the suppressed baseline could have a signed mean of the same order.

Put \(p_*=(2n)^{-1/2}\). For a fixed cycle \(F\) write \(Z_F(c)=\prod_{e\in F}(A_e-c)\), with a deterministic \(c/p_*\to1\), and let \(\mathcal B\) be the four possible triangle types on its four vertices. Each triangle type has one diagonal and two boundary edges of \(F\). The two types on a diagonal constitute a diamond.

\hypertarget{sec4-1}{}\subsection{The effect of restoring one or two triangles}

From a common snapshot, run four-label interventions indexed by \(K\subseteq\mathcal B\). Only the tags in \(K\) are enabled in the suffix, and all other priorities are common. A tagged type that is already absent is immaterial. \(K=\mathcal B\) gives the standard natural suffix. For \(S\subseteq F\), let \(\mathcal Q_K(S)\) be the probability that \(S\) survives the suffix. Define \[
         D_J(S)=\sum_{K\subseteq J}(-1)^{|J|-|K|}\mathcal Q_K(S)
                                   \quad(\varnothing\ne J\subseteq\mathcal B).
\] The natural-minus-off difference is the sum of these Möbius terms, weighted by \((-c)^{4-|S|}\) and summed over \(S\). These identities also hold for conditional expectations given the snapshot.

Write \(I(S,J)\) for the union of \(S\) and the three edges of every tag in \(J\). A term \(D_J(S)\) in the common-clock coupling vanishes unless all edges of \(I(S,J)\) belong to the snapshot: if a tag is absent, its on/off pair agrees exactly. If a requested edge is absent, survival is impossible. Thus the conditional absolute term is at most \(2^{|J|}1_{\{I(S,J)\subseteq\mathrm{snapshot}\}}\). At fixed \(t\in(0,1)\), a term has negligible signed contribution \(o(p_*^5)\) whenever \(|I(S,J)|+4-|S|\ge6\), by the snapshot estimate (3) below. The same bound will be used at the thin snapshot by choosing its exponent small enough.

Two kinds of terms have total exponent five.
\begin{itemize}
\item A singleton \(J=\{T\}\) with \(S\) including the two boundary edges \(R=E(T)\cap F\). Write \(j=|S\setminus R|\in\{0,1,2\}\). \(I\) has \(3+j\) edges, and \(1+1_{\{j=2\}}\) internal triangles.
\item A pair \(J\) of tags on one diagonal, with \(S=F\), so \(I\) is the five-edge diamond with two internal triangles.
\end{itemize}

Indeed a singleton union has \(|I|=3+|S\setminus R|\). Two tags on different diagonals already use five edges, and adding all of \(F\) forces the sixth. Three or four tags use all six. A same-diagonal pair already uses all four boundary edges so requires \(S=F\) to avoid an extra centring factor.

Here are the \textbf{exact} survival identities in those two leading cases. In the world with all internal tags off let \(L\in[0,1]\) be the suffix lifetime of the relevant diagonal, rescaling suffix priorities to \([0,1]\). On \(I\subseteq\mathrm{snapshot}\), all target tags are present. If \(S\supseteq R\), then \[
 D_{\{T\}}(S)=-\mathbb E_{\rm off}
          [1_{\{I\subseteq\mathrm{snapshot}\}}1_{\{S\text{ survives}\}}L].
                                                               \tag{1}
\] For the same-diagonal pair, \[
 D_J(F)=+\mathbb E_{\rm off}
           [1_{\{I\subseteq\mathrm{snapshot}\}}1_{\{F\text{ survives}\}}L^2].
                                                               \tag{2}
\] Indeed on the protected survival event all requested resources are live throughout. If any enabled tag were accepted it would delete a requested resource. Conversely, when the tag-free world protects \(S\) and the enabled tag priorities are all above the diagonal lifetime, the enabled world is identical along the path, since none of the extra types can be accepted. One may check identity up to the first possible successful tag. No statement about evolution after it is needed. The independent uniform tag clocks are omitted in the off world, so protection gains the factor \((1-L)^k\) for \(k\) enabled tags. Its first difference is \(-L\), and its second difference is \(L^2\). This argument does not assume that a tag edit has small forward effects.

\hypertarget{sec4-2}{}\subsection{Restoration after a fixed positive time}

Use a common actual polynomial cut followed by uniform priorities, as in §\ref{technical}. \(G_t\) denotes the actual graph at priority \(t\), \(0<t<1\) fixed. For a fixed positive graph \(I\) on the four labels, write \(e_I=e(I)\), \(\tau_I\) for its internal triangles and \(p_t=p_*/\sqrt t\). The snapshot law is \[
                  \Pr(I\subseteq G_t)=(1+o(1))p_t^{e_I}(1-t)^{\tau_I}.
                                                               \tag{3}
\] Given the censored prefix, priorities of live triangles have independent uniform residual values in \((t,1)\). On the off suffix, the fixed resources of \(I\) used in (1) or (2) have independent limiting cavity trees of mean \(A=(1-t)/(2t)\), with survival \[
              Q_t(w)=(1+2Aw)^{-1/2},\qquad Q_t(1)=\sqrt t.          \tag{4}
\] Here the Palm convergence is conditional on \(I\subseteq G_t\) and annealed over the remaining graph and clocks. The calculation conditions simultaneously on finitely many root edges. In detail, a new live factor with a fresh graph vertex costs two edges and one triangle and gives \(np_t^2(1-t)=A\). With all four-label types suppressed, the first factor using only already-enrolled graph labels must add at least one new adjacency: on the seeded core graph every contained triangle is suppressed, and at each fresh addition the only new triangle is the birth type. The factor with its parent omitted is not explored twice. Dividing (3) for the enlarged fixed positive certificate by (3) for the seed, any first nonordinary addition loses \(n^{-1/2}\) or more, and further attachments cannot undo the loss. The same reasoning for finitely many simultaneous factors gives independent Poisson offspring via factorial moments. Vertex degrees in each fixed-radius neighbourhood are tight by the finite path counts. A root survival query to any time \(w\le1\) can be truncated by checking decreasing-clock paths of length \(\ell\). The limiting expected number of such paths is at most a constant times \((2A)^\ell/\ell!\), so as \(n\to\infty\) then \(\ell\to\infty\) the truncation error vanishes uniformly in \(w\). Marks on the resulting finite lists are independent, and the survival probability on the limit tree solves \(Q_t'=-A Q_t^3\), \(Q_t(0)=1\), by Poisson thinning of child branches. Thus \(L^j=j\int_0^1w^{j-1}1_{\{\text{diagonal live at }w\}}\,dw\) can be used in (1) or (2) by bounded convergence, with the other tested resources surviving independently in the limit. The same argument applies to two vertex-disjoint seed templates and gives independent limits. In particular this use is a bounded survival query, not a claim about unbounded edit stabilization.

For one singleton and a given \(S\) in the leading case, the magnitude of (1) is asymptotic to \[
 p_t^{3+j}(1-t)^{1+1_{\{j=2\}}}
        Q_t(1)^{2+j}\int_0^1 Q_t(w)\,dw .
\] The normalized sum over the other two boundary edges uses signs \(1,-2,1\), and the last term has the extra factor \(1-t\) because its positive support contains the second triangle. This sum would be zero in a product snapshot, but equals \(-t(1-t)\) after including the common triangle factor. Carrying the negative sign of (1) and powers \(c^{2-j}\) gives the positive contribution, per singleton, \[
 t(1-t)g_1(t)p_*^5(1+o(1)),\qquad
            g_1(t)=\int_0^1[t+(1-t)w]^{-1/2}dw=\frac{2}{1+\sqrt t}.
                                                               \tag{5}
\] There are four singleton terms. For each same-diagonal pair (2), the snapshot gives \(p_t^5(1-t)^2\), survival of the four boundary resources gives \(Q_t(1)^4=t^2\), and \(\mathbb E L^2=\sqrt t\,g_2(t)\) with \[
                      g_2(t)=2\int_0^1 w[t+(1-t)w]^{-1/2}dw.
\] The normalized contribution is therefore \((1-t)^2g_2(t)\) per diagonal. Both diagonal terms and all four singleton terms give \[
 \frac{\mathbb E[Z_F^{\rm natural}(c)-Z_F^{\rm off\ after\ }t(c)]}{p_*^5}
      \ \longrightarrow\ 2(1-t)^2 g_2(t)+4t(1-t)g_1(t)
      \ =\ \frac83(1-t^{3/2}).                                   \tag{6}
\] The equality follows by the substitution \(z=\sqrt{t+(1-t)w}\) in \(g_2\).

There is also a concentration form of (6): sum the suffix conditional-mean difference given \(G_t\) over all cycle edge sets (each off world suppresses the types of \textbf{that cycle}), and divide by \(N_4p_*^5\). The result converges in probability to the right side of (6). For each leading term separately, disjoint-cycle product moments factor at relative precision by (3) and the bounded two-seed neighbourhood calculation above. Conditional expectation products may use independent suffix clock arrays given \(G_t\). For overlapped pairs sharing \(s\ge1\) named vertices and \(j'\) support edges, relative to \(n^8 p_*^{10}\) the summed bound is \(O(n^{-s+j'/2})\) from (3), including their explicit centring factors. Every support on four vertices has fewer than \(2s\) edges on any \(s\) labels, so this vanishes. The nonleading terms have total expected absolute magnitude \(o(N_4p_*^5)\) and are discarded by Markov. The limit describes a sum of conditional intervention effects, not a difference between two globally generated terminal adjacency matrices.

\hypertarget{sec4-3}{}\subsection{Restoration from the polynomial cut}

Let \(H\) be the actual deterministic accepted-step snapshot of edge density \(p_0=n^{-1/2+\epsilon+o(1)}\), \(h=np_0^2\), with \(\epsilon>0\) chosen small as a function of the finitely many roots and templates. Start all continuation clocks at this snapshot. On this \(H\) the fixed positive snapshot probability is \((1+o(1))p_0^{e_I}\) even for supports containing triangles. There is \textbf{no} \((1-t)^{\tau_I}\) because the uniform continuation times have not run. By the independent product equations in §\ref{technical} and the stability estimate in \subgo{5}{2}{D.2}, suppressing any fixed collection of internal seed types still has independent-occurrence survival factors \((1+o(1))Q_0(w)\) uniformly on the good \(H\), where \(Q_0(w)=(1+2hw)^{-1/2}\). We need this for a fixed number of different horizons, one equal to \(w\) and the others equal to 1. The same merged one-defect comparison applies: all the internal seed types are suppressed, so sharing in a zero-extra history is impossible. The annealed bad-query budget is \(O(p_0^{e_I+1}h^C)\) uniformly over these horizons, since all may be bounded by horizon 1 for the certificate and the finite-deletion cavity estimate is time-uniform. The main term is uniformly at least a constant times \(p_0^{e_I}Q_0(1)^{|S|+1}\). Choose \(\epsilon\) small after \(C\) so that \(p_0 h^{C+(|S|+1)/2}=o(1)\). Thus the weighted positive survival products are approximated relatively and uniformly in \(w\). This includes the error for failed root comparisons by the stopped positive-template estimate. In particular time integration in (1)--(2) preserves their relative accuracy. For all nonleading supports, the rough bound of §C.1 is already \(p_*^{\,|I|+4-|S|}n^{\epsilon |I|+o(1)}=o(p_*^5)\), by further decreasing \(\epsilon\) if needed.

For a singleton, \(p_0 Q_0(1)\sim p_*\) and \(p_0\int_0^1 Q_0(w)\,dw=O(p_*)\). There is no extra triangle factor for \(j=2\), so its leading normalized alternating sum is \(1-2+1=0\). For a same-diagonal pair, \[
 p_0^5 Q_0(1)^4\,2\int_0^1 w Q_0(w)\,dw
            \ \sim\ \frac43 p_*^5 ,
\] since \(2\int_0^1 w Q_0(w)dw/Q_0(1)\to4/3\). Hence from this common cut \[
   \frac{\mathbb E[Z_F^{\rm natural}(c)-Z_F^{\rm off\ after\ }H(c)]}
          {p_*^5}\ \longrightarrow\ \frac83 .                      \tag{7}
\] This is an annealed, true-process comparison on a shared \(H\). The small exponent is chosen first and then fixed as \(n\to\infty\). No joint thinning/time limit is used in (7).

\lead{The positive-time calculation.}
For (3) at fixed \(t\), condition first on the bounded edge set \(I\) being present at the polynomial cut. In order to keep it until \(t\), every triangle internal to \(I\) must have priority above \(t\), contributing exactly \((1-t)^{\tau_I}\). Suppress those triangles and test survival to \(t\). The same first-repeat estimate used for (7) gives the remaining factor \((1+o(1))(p_0 Q_0(t))^{e_I}\sim p_t^{e_I}\). A further edge within the prescribed labels costs \(O(p_0^{e_I+1})\), negligible after reducing the fixed exponent. This also proves the estimate for the bounded extensions used in the branching calculation, choosing the exponent after fixing the truncation. 
To see why the cut can be chosen separately for each bounded extension, couple the different cuts by assigning independent rate-one exponential arrival times at the outset. At each deletion the next waiting time has rate equal to the number of live triangles. The independent standardized waiting times are independent of the chain of triangle choices. On the good prefix, the sum of the reciprocal rates through a polynomial cut is
\[
 O\left(\sum_i(n p_i)^{-3}\right)=O(1/(np_0^2)).
\]
Thus for each fixed \(\delta>0\) the probability of reaching this cut after time \(\delta\) is superpolynomially small. Indeed the \(m\)-th moment conditional on a good chain is \(O_m((np_0^2)^{-m})\) by the triangle inequality in \(L^m\), for every fixed \(m\). Fresh uniform priorities at the cut correspond to residual times \(s\) via \(1-e^{-s}\). By monotonicity, the graph at any fixed residual time in one continuation lies between the graphs at times shifted by \(\pm\delta\) in another, except on a superpolynomially small event. Let \(\delta\downarrow0\) in the scaled probabilities in (3).

Formula (6) illustrates the role of time. Only (7), taken directly at the polynomial cut, is needed for the coefficient.

\clearpage\hypertarget{part5}{}\section{Separating the effects of shared priorities}\label{part5}

All four terms in §\ref{technical2} must refer to the same random graph at the cut. We suppress the triangles on each cycle, compare the resulting marginal probabilities to the independent cover and quantify the remaining effects. This gives two signed sums. Parts~\go{6}{E}--\go{7}{F} bound the adjacent covariance and Parts~\go{8}{G}--\go{9}{H} bound the error of the single-edge marginal.

Let \(p_*=(2n)^{-1/2}\), \(N_4=(n)_4/8\), \(b_n=N_4p_*^5\), \(p=e(H)/\binom n2=n^{-1/2+\epsilon+o(1)}\), \(h=np^2\), \(q_0=(1+2h)^{-1/2}\). Choose the positive fixed \(\epsilon\) sufficiently small after all finite query lists, tail powers and template orders. Unless otherwise noted probabilities given \(H\) concern actual triangle-priority continuations. Let \(m_e=\widehat m_e(H)\) be the independent-occurrence predictor with all types present as applicable to \(H\), and \(r_e\) the actual single-edge conditional terminal marginal. Both vanish when \(e\notin H\). Write \(B_e=m_e-p_*\), \(\Delta_e=r_e-m_e\), and \(D_e(m)\) for the simple signed three-path derivative of \({\cal T}_{p_*}(m)\) at edge \(e\) (between its two endpoints).

For a four-cycle \(F\), let \(G^{F,-}\) remove the four internal triangle types on its four labels from the continuation's type list, without deleting any graph edge of \(H\) (the rest of the array is ordinary and shared). Write \(X_e^F\) for the resulting terminal indicator, \(r_e^{F,-}\) for its conditional mean, \(m_e^{F,-}\) for the analogous private-occurrence mean, and \[
       C^{F,-}_{ef}=\operatorname{Cov}(X_e^F,X_f^F\mid H).
\] Define the two exterior signed sums \[
 \begin{split}
   {\cal J}_{\rm self}(H)&=\sum_{e\in E(H)}D_e(m)\,\Delta_e,\\
   {\cal J}_{\rm adj}(H)&=\sum_{F\simeq C_4}
      \ \sum_{\{e,f\}\subset F:\ e\sim f}
           C^{F,-}_{ef}\prod_{g\in F\setminus\{e,f\}}B_g .
 \end{split}                                                         \tag{1}
\] Here \(e\sim f\) means incident boundary edges. The result is \[
     \frac{{\cal T}_{q_*^{\rm act}}(A_*)}{b_n}
       =\frac83+\frac{{\cal J}_{\rm self}(H)+{\cal J}_{\rm adj}(H)}{b_n}
                           +o_{\mathbb P}(1),\qquad
       q_*^{\rm act}=M(G_*)/\binom n2.                                 \tag{2}
\] We now derive (2) from the prefix estimate and the continuation bounds.

\hypertarget{sec5-1}{}\subsection{Two extra edges and the incidence graph}

Enroll all four original labels initially, with those rim edges required present for a positive expansion as root seeds. Some seeds serve only as presence constraints. They need not be tested. Distinct ordinary \(H\)-births add a new graph label to a pivot edge and two new resources of its colour. Record every other adjacency as an extra resource, including seed chords or other initially present but nonrequired rim edges. We use the stopped counting argument of \go{6}{E}--\go{7}{F}, with no pivot marks. If there are \(k\) required root edges and an explicitly indicated extra count at least two in a complete true query/coupling list, its summed expected weight per four-label template, after expanding signed controls, is at most \[
        P\,p_*^{\,4-k}p^{k+2}h^C .
\] Indeed probabilities of surviving tests and true/private differences may be bounded by one. Every missing centred control contributes \(p_*\). The two-extra budget sums to \(n^{1+O(\epsilon)}=o(b_n)\) over all four labels, including separate copies of arrays if several conditional expectations are multiplied. The derivative terms involve only finitely many arrays, so choose \(\epsilon\) after the largest \(C\). Initial or subsequently suppressed internal types neither require false off-core tests nor violate parent omission. They are a fixed set excluded from all the relevant lists. There is no deterministic claim of relative error for a pinned incomplete \(H\).

For the incidence argument, an ordinary connected component consists of the resources and ordinary triangle factors grown from one seed resource. It is literally a tree. With one extra resource, any nonordinary factor contains that resource. Otherwise its latest vertex and its two birth parents give an ordinary factor, or it is an initial internal tag. In the off process these initial internal tags are absent. The one-extra classification now gives the following distinction.
\begin{itemize}
\item If two different original colours meet, they are incident rim seeds, and only \textbf{one} nonordinary factor can join their two ordinary trees and the tree of the extra seed. To see uniqueness, if the later endpoint of the extra has two older common neighbours with the earlier endpoint, both are its ordinary parents. The older joining triangle not using the extra is an ordinary birth, so both exceptional factors use just one original colour. If there is only one older common neighbour there is just the one exceptional factor. Any newer common neighbour comes from a birth on the extra and is ordinary. The two-colour connection is therefore an incidence tree and cannot create a \textbf{one-root} repeated type by itself.
\item A one-root mismatch between true shared and private-occurrence answers needs a cycle of ordinary resources and added factors in that root's connected incidence region. A tree has a unique non-backtracking path from its single root. Two distinct exposed focuses cannot reread a type unless it was their omitted parent. This includes eager candidate reads whose child is not taken. With the one extra, such a cycle can touch only the one original seed colour (and possibly the extra seed) by the preceding dichotomy. In particular it cannot produce two separate roots' one-root mismatches or a different colour pair's covariance with the same extra.
\item In the \textbf{natural} unsuppressed process, the extra may instead be an initial chord. Its one or two internal tags touch distinct pairs of boundary resources and the common chord resource. Even including both tags the resulting incidence core is a tree: two triangle factor nodes with exactly one common resource, and distinct boundary leaves. Attaching ordinary descendants preserves that tree. Thus restoring initial tags can change one-root answers using an ordinary tree, but does not create a one-root shared-vs-occurrence mismatch at the same one-extra order.
\end{itemize}

These statements concern the swept incidence region, not a claim that conditioning on a one-extra geometric event leaves clocks independent. Use actual/private first-read couplings before discrepancy. For a covariance use coalesced two-root true queries versus independent full actual arrays (self repeated reads are identical on the two sides as long as no cross-read conflict). For a one-root discrepancy compare a complete one-root actual array to an independently unfolded occurrence array by synchronizing first reads until a type would be re-assigned. For conditional products, independent copies may be used and enrolled jointly before the corresponding defects are found. One extra capable only of a single self-cycle cannot certify another root's mismatch even in a different array: its geometry does not contain the requisite cycle in the other root region. Likewise a two-root cross-read and a different root's self-cycle require two extras. Use the two-extra budget for these products, \textbf{not} an inequality multiplying annealed one-extra event probabilities.

\hypertarget{sec5-2}{}\subsection{Removing boundedly many types per resource}

In the independent cover, suppress a set of triangle types containing at most a fixed number per resource, leaving all resources in place. On the good prefix each survival probability changes by at most \(P Q(t)/h\), uniformly for \(0\le t\le1\). Here is the direct stability bound. The normalized log product equations of §\ref{technical} have only \(O(1)\) masked candidate summands per resource. In the log equation this is an \(O(P/h)\) source and a row-kernel change \(O(1/h)\). In remaining incidence equations it changes only the coupled log/message terms. The removed incidence messages can be set to zero and their old values are \(O(P/h)\). The same small-ball/variation-of-constants argument with \(e^{-sC}\) polylogarithmic in maximum norm bounds the log difference by \(P/h\): the incidence difference at remaining sites is \(O((P/h)(\|\Delta \ell\|_\infty+\|\Delta I\|_\infty))\), plus the removed \(O(P/h)\) sites only as bounded source. The log coefficients beyond \(-C\) are \(O(n^{-c})\) for some \(c>0\), with the same uniform product lower bound. Absorb the resulting polynomially small feedback, starting at zero messages. Multiplying by the survival \(O(Q(t))\) gives the claim. For the four-cycle application there is no perturbation if none of its four internal tags is live in \(H\).

Now compare the quartic signed product of \(m^{F,-}\) to that of \(m\) at each \(F\), telescoping one field entry at a time and bounding all remaining signs by \(C(q_0 1_{\{g\in H\}}+p_*)\). In each expansion choose \(k\) present rim edges, including the perturbed one. For a nonzero perturbation there is an internal tag already present at \(H\). Its three-edge support together with these rim edges requires at least \(k+1\) distinct edges, because there is an initial chord. Taking absolute expectations over the true prefix bounds each term by \[
              (P/h)\,q_0^{k}p_*^{4-k}p^{k+1}
                   \le Pp_*^5 h^{-1/2},
\] where \(p q_0\asymp p_*\). Thus the entire sum of private off-minus-natural predictor products is \(o_{\mathbb P}(b_n)\), without signed inference about \(H\). This uses the \textbf{private} cover perturbation, not a uniform comparison of actual marginals under restarting a real gate.

\hypertarget{sec5-3}{}\subsection{Reduction to the two exterior sums}

Expand each bit about its own conditional mean and take conditional expectations of the expanded product. A single deviation has zero conditional mean. Three or more centred roots or an opposite-centred pair require two extras to avoid an isolated synchronized read. The two survivors are the product of conditional actual off marginals and the four adjacent covariance terms.

In the product of actual off marginals write \[
 r_e^{F,-}-p_*=(m_e^{F,-}-p_*)+(r_e^{F,-}-m_e^{F,-}) .
\] Terms with two or more of the discrepancies require two extras by the incidence distinction in §D.1, so can be discarded in the summed mean. The linear discrepancy terms can use the \textbf{unmodified} private signs and \(\Delta_e=r_e-m_e\). To justify the replacement of a sign, the difference is supported on at least one initial internal tag. The accompanying exterior self discrepancy needs an additional noninitial extra. For the difference between the off and unmodified self discrepancies, couple the shared arrays and the cover arrays respectively with the internal tags enabled/disabled. If no such tag is present the differences are identical. If the only extra is the initial diagonal, there is no single-root incidence cycle in either variant. Thus this difference also requires a second extra. All those argument events include the presence of the tested edge and the internal tag in the combined list, so they are covered by the stopped budget of §D.1. Using §D.2 for the product of private fields, the off marginal product contributes, up to \(o_{\mathbb P}(b_n)\), \[
                 {\cal T}_{p_*}(m)+\sum_e D_e(m)\Delta_e .
\] For the adjacent covariance term, replace the other two actual off signs by the two unmodified independent signs. A cross-read conflict giving this covariance and a single-root mismatch of either of the other colours cannot occur with the same one extra. Private off-to-natural sign differences need an initial chord, while a two-colour covariance in the off process needs a noninitial extra. Thus these replacements also discard only two-extra histories. The adjacent term is exactly \({\cal J}_{\rm adj}(H)\) up to \(o_{\mathbb P}(b_n)\).

In particular, to this scale the sole exterior cases are (i) a one-colour incidence cycle, affecting the actual one-edge marginal relative to its own cover, and (ii) an adjacent two-colour incidence junction using one exceptional factor, affecting the two-root joint law but not creating a one-root cycle. Longer ordinary birth trees may lead to either junction. The statement does not remove their time-dependent branches or set their signed inherited fields to their population means.

\hypertarget{sec5-4}{}\subsection{Concentration of the restoration term}

The same-cut true internal restoration of \subgo{4}{3}{C.3} gives \(8/3\) in leading annealed mean. Its conditional sum also concentrates at this cut. For completeness, for each leading positive template with root set \(I\) and required boundary set \(S\), its exact conditional effect from (1)--(2) in Part~C is a sign times \[
  1_{\{I\subset H\}}\int_0^1 j w^{j-1}
     \Pr_{\rm off}(S\hbox{ survives to }1,\ \text{diagonal lives to }w
                       \mid H)\,dw,\qquad j\in\{1,2\}.
\] Retain its original deterministic centre factors. For two disjoint templates use independent future arrays given \(H\). The joint positive pin has \((1+o(1))p^{|I_1|+|I_2|}\) uniformly for these finite supports. Given the pins the zero-extra independent occurrence limits are uniformly \(Q_0(1)^{|S_1|+|S_2|}Q_0(w_1)Q_0(w_2)\) with relative \(o(1)\), \(Q_0(w)=(1+2hw)^{-1/2}\). All intended internal tags are suppressed in their queried geometry. The multi-array first-defect bound costs \(O(p^{|I_1|+|I_2|+1}h^C)\) annealed, negligible \emph{relative} to this product even at \(w_1=w_2=1\) by choosing the fixed cut sufficiently thin. The same uniform estimate applies to each single template. For overlap on \(\ell\) labels and \(j'\) required edges, bound the conditional effect by its positive support and absorb the finite missing terminal-survival factors by taking the cut thinner. The summed overlap normalized to \(b_n^2\) loses \(n^{-\ell+j'/2+O(\epsilon)}=o(1)\), since no such four-label support has \(2\ell\) edges on any nonempty shared set. Thus each leading conditional sum concentrates at its already computed mean, their signs may be combined, and the expectation of the absolute nonleading total is \(o(b_n)\). Consequently the \emph{conditional mean} restoration is \((8/3+o_{\mathbb P}(1))b_n\). There is no globally sampled off graph.

Finally, the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/TrueFourCycleNativeTerminalConcentration.lean}{conditional variance bound} makes the continuation noise \(o_{\mathbb P}(b_n)\). For the independent predictor use the signed prefix estimate of \S\ref{technical2}. The whole priority interval is essential here. Starting at a fixed positive priority as in \subgo{4}{2}{C.2} gives only the fraction \(1-t^{3/2}\) of the response.

The change of centre on p.~\pageref{observedcentre} completes (2).

\clearpage\hypertarget{part6}{}\section{Covariance of adjacent edges}\label{part6}

To measure the dependence of two survival indicators \(f,g\) on shared clocks, take independent priority vectors \(X,Y\), order the types and put \(Z_j=(X_1,\ldots,X_j,Y_{j+1},\ldots,Y_N)\). Then
\[
 \operatorname{Cov}(f,g)=\tfrac12\sum_{j=1}^{N}
 \mathbb E[(f(X)-f(X^{(j)}))(g(Z_j)-g(Z_{j-1}))],
\]
where \(X^{(j)}\) replaces \(X_j\) by \(Y_j\). Indeed, telescope \(\mathbb E f(X)g(Z_j)\), then interchange \(X_j,Y_j\). A \emph{pivot} is the switched coordinate. A nonzero product needs two chains of calls ending at that coordinate. We count the errors when the chains are replaced by a single common path in a vertex link, with independent trees attached elsewhere. We call this the effective model. A \emph{pair of runs} always uses the same other clocks before and after the switch.

As before, \(H\) is the common accepted-step cut, \(p=e(H)/\binom n2=n^{-1/2+\epsilon+o(1)}\), \(h=np^2\), and \(\epsilon>0\) is chosen fixed and sufficiently small after the finite input constants. Fix \(F=(u,v,w,z,u)\) with four distinct labels, and two tested roots \(e=vu,f=vw\). The four internal triangle types of \(F\) are off. There are \(k\) required positive rim seeds after expanding the other two signed weights (including the two tested roots), \(2\le k\le4\). The four labels are reserved throughout. We work on the through-prefix good event and use the stopped small-support spread of (D), not conditional independent prefix edges.

\hypertarget{sec6-1}{}\subsection{Two errors in the covariance sum}

Take the polynomial depth cutoff \(D=\lceil n^\theta\rceil\) in \go{7}{F}. Restrict the following counts to the shallow runs defined there. Let \[
 \mathcal B_{\rm a}=\sum_j \mathbb E[\,|\delta f_j\,\delta g_j|\,
                                           {\bf1}_{\rm bad}\mid H\,]
\] on the real-type coordinate telescope, where each \(\delta\) is a difference between the two pivot-clock variants in its pair of runs. On the effective side let \(\mathcal B_{\rm p}\) sum the corresponding absolute marked bad diagnostics over \textbf{simple paths \(P\)} in the link of \(v\) and pivot \textbf{occurrences} in their joined trees. Bad means the mandated geometric match reaches a second extra, with positive-tested type loci. Use the common clean sweep to that point. The effective side may already have that extra among the labels planted by its \(P\) and original controls. Factors of two from the telescope are immaterial in these error estimates. The bound needed is \[
        \mathbb E\big[{\bf1}_{\mathcal G}
                  {\bf1}_{\{\mathrm{required\ seeds}\subset H\}}
                     (\mathcal B_{\rm a}+\mathcal B_{\rm p})\big]
                       \ \le\ C p^{k+2}h^{C}.                     \tag{1}
\] In each term the two nonzero differences force an actual positive timed dependency chain from each queried root to its switched pivot. Compare the two Boolean products, select a differing candidate that succeeds in the failing version, and recurse if it is not the pivot. A surviving version at each paired call supplies its off-core failures throughout that call's incoming horizon. Both branches need not use the same version at successive nodes, and neither entire query is assumed independent of another. The chosen chain stops when it reaches the changed type. Its last candidate is a \textbf{marked} factor, and its one or two raw pivot copies are treated separately from ordinary births. This certificate makes the marked type/occurrence part of a specified ancestral path, not a summation over every raw clock in a rare bad run.

\hypertarget{sec6-2}{}\subsection{Counting marked paths with ordered times}

The unmarked error probability alone does not bound the sum over pivots. Keep the location of each switched coordinate as part of the witness.

\begin{itemize}
\item
  Retain the two pivot dependency ancestries and the ancestors witnessing the endpoints of finitely many prescribed extra edges. Stop a diagnostic at the first named extra count (as specified in §§E.3--E.4). Include also the exposing focus and required third label of the pivotal candidate. When it is an ordinary newly exposed factor, specifying its last parent focus and its third label specifies the marked type. If already enrolled, it is one of the factor types encountered on the selected paths or is a bounded-core exceptional type. On the effective side the ancestral \textbf{route through the core and into its off-core tree} specifies the marked occurrence, so two occurrence pivots at the same real label only contribute through different selected routes. There is no free factor equal to the number of types in \(H\), or to the size of an unrolled occurrence tree, in the counted finite-extra sectors. The marked end may cost one unweighted final birth (at most \(h\) after its pivot is assigned) or another fixed exception. This is allowed in \(h^C\).
\item
  In a physical part with a fixed cap \(B\) on extra edges, its ordinary resources and births form incidence trees. The finitely many exceptional triangle factors are placed in the core, using the youngest-vertex rule. The ancestors of their endpoints and the selected pivot/defect paths give a bounded collection of monotone routes. Their length can be \(O(D)\), but their \textbf{number} is bounded in \(B\). Within each actual pair of runs all ancestors before the pivotal type use identical clocks in the pair of runs's two worlds, so the selected route is strictly ordered in one fixed hybrid array. A real exceptional factor can occur at most once on that route prior to its marked end. Cut the ordinary paths at exceptions, branch points, shared-path endpoints, and at the bounded side incidences required by the forest decomposition. This leaves a bounded number of monotone chains and loses only a bounded number of timing/failure constraints. An ordinary segment shared by two selected routes is charged \textbf{once}, choosing one traversal/world covering the segment. The two directions could use different master copies, so they need not contradict each other. We only retain one ordering and one pair of failure tests, not a fictitious product for both. The unnormalized \(\ell^1\) estimate sought is absolute, so losing the second constraint is allowed.
\item
  On the interiors of those chains, use one off-core full-horizon pair constraint per charged ordinary birth mark. For ancestors chosen solely from witness enrollments, this is the before-next-child failure condition. For pivot causal ancestors it follows from the surviving version above. After deleting the core candidates, the disjoint ordinary entrances and disjoint focus resources ensure an outside actual type is read in at most one retained necessary test. This includes eager list entries: a candidate listed at two distinct focus resources would already have its three endpoints enrolled, hence either is an exceptional/core type or forces parent reentry on the forest, which is omitted. The hybrid worlds are fixed choices of \(X\) versus \(Y\) for each real type, ordered at the assigned marked pivot (apart from the bounded switched coordinate). Distinct real types still have independent raw pairs; \textbf{same} real type in more than one world is never charged as two independent outside tests. In the effective continuation beyond its last physical stop, one may instead use the disjoint ordinary \textbf{occurrence} subtrees (see §E.4). There the route is in an abstract tree and the same occurrence, if used twice, again pays only once. The remaining off-core candidate failure products are bounded by \(C Q(s)^2\) at the marked call horizon \(s\), \(Q(s)=(1+2hs)^{-1/2}\), by the ordinary independent-cover message bounds. At most finitely many exceptions around the marked pivot can be dropped, including the second copy of the pivot clock. In a planted simple core path the number of removed candidates at a single resource is bounded independently of its length; \subgo{5}{2}{D.2} supplies the uniform message estimate with such removed factors. If a chain enters and exits the core, cutting those endpoints loses only the bounded boundary budget for the selected routes. In particular, selecting the surviving comparison version at a positive step can be unioned at a fixed factor per step. It does not impose a new independent test in the other version.
\end{itemize}

If there are \(m\) ordinary charged births, this gives a volume in time coordinates at most \[
       C h^C (C a_h)^m/m!,\qquad
                  a_h=\int_0^1 Q(s)^2ds=O(\log h/h).
\] Indeed split into the bounded number of monotone chains, then use their factorials and the multinomial bound with that fixed number of chains. Bounded exceptional marks can cost \(h^C\). The count of shapes and marking specifications is at most \(C^m(m+1)^C\), as in a bounded number of ordinary paths with fixed marked endpoints/exceptions. In the physical portion, the closure to old selected labels and pivot endpoint incidences is by their retained ancestor paths. Those labels admit the same stopped inclusion bound (D) on \(O(D)\) labels. Necessary tests are evaluated by first-read compilation on the conforming prefixes, with the marked side and core list entries excluded, not by independence after conditioning on a nonrepeat event. Thus averaging over \(m\) yields a polynomial in \(h\) once the factor \(h^m\) of positive ordinary births has been included. This argument applies equally to increasing or decreasing order on a retained segment. Here only the dependency order of the selected pivot ancestries and actual side tests is used.

\hypertarget{sec6-3}{}\subsection{Pivots in the actual process}

Fix a large constant \(B\). For the part of \(\mathcal B_{\rm a}\) whose combined four actual records have from two to \(B-1\) distinct extras, use the skeleton of §E.2, retaining the pivot ancestries and all needed exceptions (at most a constant depending on \(B\)). Both pivot effects are Boolean differences, so there is no extra weight beyond the probability of these necessary witnesses. For \(m'\) physical births the labelled graph has \(k+2m'+j\) required edges with \(j\ge2\) extras and \(m'\) assignable new labels. One chooses the two designated extra endpoints and the other bounded core incidences along their respective retained ancestor routes. The stopped spread and label sum cost \[
                      C^m p^{k+2} h^{m'}
\] in the relevant bound. Every such ordinary birth is represented by at least one retained ordinary timed node, apart from the bounded charge allowed at the final pivot and segment boundaries. Counting the pivotal type is already included in its end incidence. Any bounded unweighted terminal birth is controlled by \(h^C\), not by \(n^3\). The time-volume sum of §E.2 proves the desired \(p^{k+2}h^C\) part.

If instead the diagnostic has at least \(B\) extras, one may sum \(n^3\) candidate \textbf{real} pivots crudely. Apply the stopped first-\(B\)-extra bound to the finite list of actual query records up to that geometric stop. The mixed hybrids require no new physical clocks on an ordinary retained factor (deterministic choice between its two copies). Select one sufficient traversal exactly as in §E.2, with no repeated-coordinate independence. Its usual stopped bound is \(p^{k+B} h^{C_B}\) after summation over times. Choose \(B\) sufficiently large before the fixed \(\epsilon\), so \(n^3 p^{B-2}\) has slack for the stated bound. Here the capped piece is only an error estimate. No actual pivot ancestry after this geometric stop is enumerated. This proves the part of (1).

\hypertarget{sec6-4}{}\subsection{Pivots on a path with independent branches}

For an effective term with nonzero \(\delta f_\alpha\,\delta g_\alpha\), the two chosen paths in the joined \textbf{abstract tree} contain the entire designated physical \(P\) in their union. If \(\alpha\) is off-core, it is specified by one attached branch and the unique abstract route from its attachment to that marked occurrence. Both root ancestries then share that last abstract route in the same direction. One timing/failure charge is enough for each coordinate visited on it. If \(\alpha\) is a core factor the routes simply end at it, with the same bounded marked-end rules. In particular there is no separate sum over an arbitrary occurrence unconnected to \(P\).

Pre-enroll the physical \(P\) by joining the two arms at their first contact. It is simple and by itself adds exactly one extra to the required seeds. Consider the first additional geometric extra in the combined matching diagnostic (this includes an initial nonrequired edge among the planted labels when present). Retain its endpoints' ancestor paths in the clean matching prefix, or its two already enrolled endpoints. The witness charges at least one \textbf{further} physical edge beyond the planted path. Before this diagnostic the physical attachments of \(P\) are ordinary trees. Any nonordinary factor already needed at the canonical seam is one of the bounded core exceptions. A stopping birth producing more than one edge is cut before recursing into it. If the stopped discrepancy is first read at a type, its physical prerequisites are included (two different focus positions for that type already expose its labels). The common matching-prefix witness is present in the observed effective and/or locked actual histories up to that first geometric discrepancy. No divergent future true side is used to certify this effective remainder.

Now retain, in addition, the full two justified abstract pivot ancestries of the effective tree. They may extend beyond the physical diagnostic. No cap on their eventual \textbf{real} label repetitions is imposed or needed. Up to the diagnostic the required physical labelled template is the specified core plus its ancestor-closed witness (with distinct ordinary labels and at least two total extras). Beyond it, only complete the selected \textbf{abstract} positive pivot routes, with at most \(Ch\) choices of the real third vertex of each further occurrence at its pivot. The effective regular occurrence branches even after a physical overlap still have independent clocks by definition. On the abstract joined tree the union of the two pivot routes and the bounded witnessing prefixes is a bounded collection of paths. The side exposures before the match stop map to that same tree. Cut at their bounded route intersections/branches and at the marked pivot, and select disjoint retained full-horizon constraints. This is where one uses occurrence independence \textbf{after} a physical overlap on the effective side, not on the true side. If two of these routes share a coordinate within the same effective tree, its survival factor and time constraint are selected only once. Because the physical portion counts the core as one extra and the diagnostic as at least one further, and the rest of the abstract route is filled by a codegree bound, the label cost is at most \[
                         p^{k+2} C^m h^{m'}
\] where \(m'\) now includes further ordinary occurrence births that need not introduce new physical labels. Each such extra completed occurrence is charged as an ordinary timed \textbf{occurrence}, not a further real-label birth in the stopped prefix. The bounded-path time sum of §E.2 pays those factors as well. This counts simultaneously all candidate paths \(P\), the factor at which their roots meet the pivot route, and that pivot occurrence. It does not use an \(n^3\) bound on effective pivots, nor sum the number of arbitrary graph paths times an unmarked discrepancy probability. Additional physical failures beyond the first two extras cause no additional cost: we already stopped counting their physical support there and completed only the pivotal \emph{occurrences} with the independent reference messages. This proves the effective part of (1).

\hypertarget{sec6-5}{}\subsection{Summation over cycles}

Part~\go{7}{F} controls the depth error separately. In particular we only apply the probability bounds for full independent branches when their answers are computed before the cutoff.

Thus the finite clean matching, (1), and the depth errors give the coalesced-minus-private off covariance as the sum of singly joined effective path covariances, with total stopped bad terms \(p^{k+2}h^C\) in each positively expanded four-label template. Two remaining controls cost \(p_*^{\,4-k}\) in their absent slots. Summing all labels leaves \(n^{1+O(\epsilon)}=o(n^{3/2})\). The mask of the four original internal tags can be removed from the effective side profiles after the path has been planted: any one of these masks is live only if there is an additional initial chord, which is a second extra alongside a clean exterior path. A route using the reserved label \(z\) is either already suppressed or costs a second extra. Thus the clean coefficient does not depend on \(z\) except for explicitly forbidding the originally named fourth label from the path and its clean sweep. Its geometric exclusions can be controlled by the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleAdjacentNativeLocalBoxAllTail.lean}{signed path estimate}, or by the same stopped second-extra diagnostic for an actual side return to the reserved label. Removing only the path's core factors from the private profiles changes each profile by a relative \(P/h\), \subgo{5}{2}{D.2}. This change is independent of \(z\) and costs \(o(n^{3/2})\) against the collapsed signed control and the full unsigned effective envelope. These are now exactly the conditions for the signed path estimate, which gives the bound \(P n^{3/2}/\sqrt h=o(n^{3/2})\).

This proves the reduction of \(\mathcal J_{\rm adj}\) in \go{5}{D} (1) to the signed path estimate, subject to the depth bound below. A repeat within a single root still needs its own analysis.
\clearpage\hypertarget{part7}{}\section{Controlling the depth of a marked recursion}\label{part7}

Truncating the recursion changes its terminal answers. One cannot invoke estimates for the full survival profile at a site assigned a boundary value by truncation. We first discard deep ancestry using only the ordering of independent priorities and then count shallow paths with the full survival estimates.

\hypertarget{sec7-1}{}\subsection{Choice of depth}

Use a small fixed \(\theta\in(0,1/2)\), for example \(\theta=1/100\), and let \(D=\lceil n^\theta\rceil\) be the endpoint recursion depth of the finite telescope. Choose the accepted-cut exponent \(\epsilon>0\) fixed sufficiently small \textbf{after} \(\theta\), the fixed extra cap \(B\), the survival/wheel parameters and the finite exponent budgets. In particular take \(\epsilon<\theta/1000\). Then \(h=np^2=n^{2\epsilon+o(1)}\).

The selected paths use only \(O_B(D)\) vertices: retain two pivot routes and the ancestors for a bounded number of extra/exceptional endpoints, with at most \(D\) calls per route (or the corresponding complete planted core of length at most \(2D+1\)). This size is \(o(\sqrt n)\). With any slightly larger exponent still below \(1/2\), the bound (D) applies to every retained template. The upper bound is of form \((p e^{o(1)})^{|E(J)|}\) on \(\Pr(J\subset H,\text{prefix guard})\), uniformly in such \(J\). Since we already sum \(C^m(m+1)^C\) shapes, its harmless factor may also be absorbed as a constant per retained birth. We do \textbf{not} require that an entire depth-\(D\) neighbour ball have this size or that its full graph presence be pinned. The marked cut retains only the specified paths and fixed-cardinality extra-edge set.

The actual-prefix structural assumptions after the cut remain those already used: \(O(h)\) candidate factors per occupied resource (each paired list has at most twice this), uniform regular private cavity messages on every good state, and the same bound after deleting the internal four types and the fixed simple core's types. Regular message estimates are for the \textbf{complete} independent occurrence queries, not truncated artificial boundary values.

\hypertarget{sec7-2}{}\subsection{Long paths with decreasing times}

For any fixed good \(H\), every root or path-attached occurrence tree has branching of candidate choices at most \(C h\). An executed chain of \(r\) positive child calls requires \(r\) strictly decreasing raw marks after the query horizon. In one actual compared array (including a deterministic hybrid) a real type cannot recur on such a chain: it would have the identical raw mark. In one effective compared array different occurrence coordinates are independent, and no occurrence can recur along one decreasing chain. Within each particular compared world, the clocks on a named legal chain are thus independent uniforms. A selected first switched candidate can have two copies across different worlds, but in a single chain one uses that world's one version, and this has the same raw bound. Add all candidate chains by union: \[
            \Pr_H(\text{some raw positive chain of length }r)
                          \le (C h)^r/r! .                         \tag{1}
\] No cavity survival factor is used here. Every witness to a change between a truncated endpoint value and its full value contains such a chain, because a difference can only propagate from an artificial answer through strictly decreasing eligible child calls.

Call the four compared records \textbf{shallow} if all their positive ancestries have depth less than \(D/4\). The true sum has at most \(O(n^3)\) real pivots conditional on \(H\). The effective finite-depth sum may run over all core paths of length at most \(2D+1\) and all possible visited occurrence pivots within distance \(D+O(1)\) of a tested root. Conditional on good \(H\), there are at most \((C h)^{C_0D}\) such \((\text{path},\text{occurrence})\) pairs for a numerical fixed \(C_0\) (indeed path length at most \(2D+1\) in the link of degree \(O(h)\), followed by at most \(D+O(1)\) occurrence choices. One can take \(C_0=10\)). This crude count is used \textbf{only on the discarded deep-tail event}, not for the stopped two-extra main budget. For each such pair, each compared world with its given coordinate switch/hybrid still has a product law for the raw clocks, and (1) applies in each. A union over the fixed number of worlds and multiplication by that entire conditional count gives at \(r=\lfloor D/4\rfloor\) \[
        (Ch)^{C_0D}\,(Ch)^r/r!
          \le \exp\!\left[-cD\log n\right]
\] after taking \(\epsilon\) sufficiently small relative to \(\theta/(10C_0)\), as above. The true \(n^3\)-marked sum is covered as well. This also absorbs summing \(O(n^4)\) original rim templates and their finitely many sign choices. In a coupling between actual and effective records a stop can only shorten a record, so checking the full compared versions with their valid marginals gives the same upper bound. No bound on the size of a scanned side neighbourhood, only existence of its raw chronological path, was used.

On the remaining shallow contributions there is no pivotal artifact created by the artificial depth cutoff: their completed records are exact full-clock calculations. For a necessary surviving-call test or off-core recomputation retained by the stopped cut, the relevant actual branch was actually queried in its surviving version before any possible artificial boundary. Its complete answer is the same on the shallow event. On a conforming ordinary region the corresponding independent full-cover checks can be compiled at the same first reads as the completed checks. They are then \textbf{actual full-cover} failures of those tests, not failures of an imposed truncated oracle. In using their probabilities we drop the shallow event as a restriction, so this is an upper bound by full-message products, not a conditional independence assertion under shallow depth.

\hypertarget{sec7-3}{}\subsection{One survival factor or two}

In a single compared pair of runs, all nonpivot marks are identical between its two versions. If a call's Boolean survival changes, take the \textbf{first} successful eligible candidate in the failing version. The surviving version has no successful candidate and examines that same type if it is not the pivot. Thus both compared records really invoke its child test when the mark is common, not a merely hypothetical route beyond an earlier stop. The particular candidate formally succeeds on the failing side only if \textbf{both outgoing resources survive to its raw mark} in the parent-omitted child computation. This yields a surviving paired call on that side, with the two boundary resources as focuses and incoming horizon that selected mark. In the nested propagation its role flips at the next difference as appropriate. The root call at a selected initial resource has only \textbf{one} focus (cost \(O(Q)\)) and is not charged \(Q^2\). At the switched terminal factor one may drop this charge and either of its newly constrained mark copies as a bounded marked endpoint.

To obtain the \(C Q(s)^2\) factor in the stopped cut after choosing the surviving version, require both paired focuses to have no successful off-core candidate through the same incoming time \(s\). The cut omits only a bounded number of core candidates at each retained focus and then compiles its two disjoint off-core entrance sets. Hence the product of the two full-cover regular survivor probabilities is \(C Q(s)^2\). The clock density remains the candidate's own original raw mark, not a second sample time for one of those resources. A retained ancestor chosen only to witness an extra uses the corresponding before-next-child failure constraint from the stopped cut. One selects one such paired charge on an ordinary chain interior as in Part~\go{6}{E}. A shared physical mark on overlapping actual cycles pays \textbf{one chosen} survival/time charge, not separate charges for several query records. In the abstract continuation the analogous rule is one per visited occurrence. Preview alternatives for the two true copies of the marked pivot can be treated as bounded exceptional marks. This explains the compensated \(a_h=\int Q(s)^2ds=O(\log h/h)\) in the stopped skeleton for all ordinary timed nodes, with at most a bounded number of omitted charges. It is not an assertion that every successful factor sees such a pair independently on the actual graph.

\hypertarget{sec7-4}{}\subsection{Counting the shallow paths}

For actual finite-extra terms retain the physical endpoint ancestries and the two pivot routes as in \subgo{6}{3}{E.3}, shortened now by the shallow bound but with no artificial answers inside. The shared-chain cut, one selected copy per ordinary factor and the full paired-message estimate of §§F.2--F.3 give the same \(h^{O(1)}\) weighted factorial sum with the stopped \(p^{k+2}\) physical price. Neither the increased cutoff nor the four query worlds creates an extra shape factor depending polynomially on \(D\): the fixed marks/exceptions and their positions are charged as \((m+1)^C\) for the \emph{retained} positive length \(m\), then summed by the factorial. On the \(B\)-extra branch an \(n^3\) bound can still be used with \(B\) set large first, applying the full stopped first-\(B\) bound.

For the effective portion, the planted physical path and first extra witness are retained before the physical failure. Beyond it only the selected \textbf{abstract} pivot ancestries have to be completed. They are full private occurrence histories on the shallow contribution, where regular off-path functions hold. Abstract paths can repeat actual labels beyond the stop but the algebraic occurrence tree has a bounded number of selected routes and branch points. When two routes use a common abstract factor only one time/survival charge is used. Thus the same compensated factorial sum applies, with the core plus one extra witness charged \(p^{k+2}\) before this completion. This is the same physical/abstract marked count of \subgo{6}{4}{E.4}, now without using full-message estimates for arbitrary truncated inputs. Together with (1), the two \textbf{marked} residuals in the finite-depth expansion are bounded by \(p^{k+2}h^C\) summed at their correct relative scale.

\hypertarget{sec7-5}{}\subsection{Removing the truncation}

For the actual conditional covariance on the fixed actual graph, its difference from the finite-\(D\) covariance is bounded directly by the endpoint answer discrepancy probability, at most \(C(Ch)^D/D!\) by (1). Summing this raw bound over original rim templates is harmless. This step follows the marked finite-depth comparison. It is not used to justify pruning marked terms in that comparison.

For each effective joined path of length at most \(2D+1\), its finite-\(D\) and full covariance differ by the same endpoint raw tail, conditional on \(H\) and the declared path, because its abstract tree degrees are \(O(h)\). Even multiplying by the number of such paths \((Ch)^{2D+O(1)}\) leaves a superpolynomial bound. An effective path of length \(>2D+1\) has no finite-depth joint pivotal term (the two truncated coordinate neighbourhoods are disjoint). For the unrestricted covariance, paths this long can be excluded using the \textbf{signed path formula's absolute tail} of \go{6}{E.5}: at least one chain length is large, and the bounded normalized arm weights and overlap segments give a factorial tail even after all link-walk summation. This uses full \textbf{effective} regular lifetimes, where the time normalization is legitimate. It makes no assertion about tails of the unconditioned rooted graph at a vanishing phase.

Combining this bound with \go{6}{E}, the histories with two extra edges contribute \(n^{1+O(\epsilon)}\) after the remaining factors are included. The single joined path contributes at most \(P n^{3/2}/\sqrt h\) by the signed estimate. Both are \(o(n^{3/2})\) for sufficiently small fixed \(\epsilon>0\).
\hypertarget{part8}{}\section{A single edge and one disabled triangle}\label{part8}

We next control the error in a single conditional survival probability. When differentiating with respect to time one faces the joint survival of three edges in a process in which their triangle is disabled. We use one such deletion at a time. This part gives an exact identity and bounds its nonlinear terms. Part~\go{9}{H} describes the joint probability and applies the terminal estimate. The intervening calculations explain how the comparison works. The quantitative input for \(\mathcal J_{\rm self}\) is stated separately in \subgo{9}{5}{H.5}.

\hypertarget{sec8-1}{}\subsection{The identity at unequal times}

Fix a planted triangle \(T=\{a,b,c\}\) (letters denote its resource edges). Write \(r_a(t)\) for the unconstrained survival, \(L_a(t)=r_{a,-T}(t)\) for actual survival with its type disabled globally, \(m_a(t)\) for the ungated independent-occurrence profile, and \(M_a(t)=m_{a,\mathrm{parent}=T}(t)\) for the private profile omitting that type at its \emph{current root} only. The symbols \(L,M\) in this section depend on \(T\). Use the same raw clocks in the enabled and disabled worlds other than \(T\), and condition on that mark being \(s\). The two worlds agree until \(s\). If \(T\) cannot fire at \(s\) in the disabled world, the worlds continue to agree. If it can fire, the enabled world deletes \(a\) at \(s\), while in the disabled world its subsequent survival is an ordinary event. Thus for \(a\in T\) \[
 L_a(t)-r_a(t)=\int_0^t
  \Pr_{-T}(a\text{ survives to }t,\ b,c\text{ survive to }s)\,ds .
 \tag{1}
\] Requiring \(a\) through \(t\), not merely through \(s\), is essential. If \(a\) survives through \(t\) in the disabled world, it was certainly available at \(s\). Endpoint ties have probability zero.

Let \(\Theta_{a,T}(t,s)\) denote the mixed joint probability in (1) minus \(L_a(t)L_b(s)L_c(s)\), and put \(E_{a,T}(t)=\int_0^t\Theta_{a,T}(t,s)\,ds\). Writing \(I_a^M=\int_0^t M_bM_c\), \(z_a=r_a/m_a-1\) and \(Z_a= L_a/M_a-1\), the exact single-gate relation is \[
 Z_a-z_a=\frac{E_{a,T}}{m_a}
  +\frac{1+Z_a}{1-I_a^M}
       \int_0^t M_b M_c\,(Z_b+Z_c+Z_bZ_c)(s)\,ds .     \tag{2}
\] This is just \(L_a(1-I_a^M)=r_a+E_{a,T}
   +L_a\int_0^t(L_bL_c-M_bM_c)\), divided by \(m_a\). The only denominator is the private \(1-I_a^M\ge1-P/h\). One does not divide by \(1-\int L_bL_c\), or declare \(1+Z_a\) bounded. The terms with that factor expanded into \(Z_a(t)\) are nonlinear. Each has distinct resource indices.

With \(\Theta_T(t,t)=\Theta_{a,T}(t,t)\) (independent of \(a\)), the real drift is \(\dot r_e=-\sum_{T\ni e}(\prod_{a\in T}L_a+
\Theta_T)\), and the private drift is \(\dot m_e=-\sum_{T\ni e}\prod M_a\). In normalized time \(U=-\log Q(t)\) this yields the exact normalized marginal equation \[
 \frac{dz_e}{dU}=-\sum_{T\ni e}
   \frac{\prod_{a\in T}M_a}{h Q(t)^2m_e}
    \bigl[(1+Z_e)(1+Z_f)(1+Z_g)-(1+z_e)\bigr]
  -\sum_{T\ni e}\frac{\Theta_T(t,t)}{hQ(t)^2m_e}.    \tag{3}
\] The diagonal zeroth-order \(z_e\) cancels on writing \(Z=z+(Z-z)\). The coefficients of \(z_f,z_g\) in the main drift are precisely a deterministic resource kernel, with weight \(h^{-1}[1+O(n^{-c})]\) for some \(c>0\) on each ordered adjacent resource pair by \S\ref{technical}. The two resources determine their common triangle uniquely. Its negative ordered evolution has \(\ell^1,\ell^\infty\) norms \(P\) by the time-dependent star projector argument. This formulation never requests \(r_{a,-F-T}\) with a growing \(F\) and never substitutes global gate removal for the local private parent omission.

\hypertarget{sec8-2}{}\subsection{An estimate for nonlinear terms}

The useful random bound, uniformly for choices of the times below, is \[
 \frac1h\sum_{T\subset H}\left[
   \sum_{\{a,b\}\subset T}|Z_a(t_a) Z_b(t_b)|
                    +|Z_a(t_a)Z_b(t_b)Z_c(t_c)|\right]\le Pn
 \quad\text{with probability }1-o(1).                \tag{4}
\] Here and below \(P\) can be enlarged by a fixed log power to convert an annealed bound into high probability. This is not a uniform statement for arbitrary deterministic hosts with comparable degree/codegree. Its proof uses the good stopped actual-prefix spread, paying all extra edges in the same annealed geometry.

For a fixed gated root \(a\) in \(T\), run its private local-omission query and stop at either the first repeated actual triangle type (including eager reads) or the first read of \(T\) below the omitted root occurrence. Prior to this it couples exactly to the physical globally-\(T\)-disabled query: on first reads the private variables can be used as the real raw variables. Hence \[
   |Z_a(t)|\le (C/Q(t))\,\Pr(\text{its violation by horizon }t\mid H).
 \tag{5}
\] The violation event can be dominated by its horizon-1 experiment: root candidates of a shorter run, in priority order, are a prefix of the same run until the first success, and all their descendant deadlines are their parent's marks. We may also bound the normalizer in (5) by \(C/Q(1)\). Conditional on \(H\), products of the right-hand side are realized using independent private arrays for \textbf{distinct} initial roots. This is not a multiplication of annealed one-extra probabilities.

Enroll all three planted seed edges before the scans, and record all other actual prefix edges encountered as in \subgo{5}{1}{D.1}. The histories before the first violation of the private scans are exact \emph{stopped physical scans} on the independent arrays. If a scan would read the suppressed \(T\), stop before that raw read. With no extra edge the three searches stay in disjoint trees and cannot violate. If their combined stopped scans register at least two extra edges, the bounded-path witness bounds the average mass of this case over labelled planted triangles by \(O(n^3p^5 h^C)\). The inverse normalizers in (5), and the factor \(1/h\) in (4), cost at most another fixed power of \(h\), so this is \(n^{1/2+O(\epsilon)}=o(n)\) for a sufficiently late fixed cut. In applying the witness proof one keeps actual array indices: different arrays can use the same geometry but have different clocks. Within each array, before its stop, candidate types have not repeated. All required ancestral paths have been completed or begun before their designated stop. Histories with no violation give no contribution.

With just one extra, its type classification is particularly simple. Two new labels of different ordinary seed colours have at most one ordinary common neighbour, the intersection of their seed endpoints. Same-colour labels have common neighbours only in that colour. If the extra joins a new label to an initial endpoint of its own seed, any common neighbours are still in its colour. If it joins to the third initial vertex, the ordinary common neighbours can only be one or both endpoints of its own seed. One gives a two-colour anchor path. Both give the four labels of the tetrahedron. An extra between initial labels cannot occur because all three initial edges are planted. Later children born on the extra edge attach an ordinary tree. Two distinct starting resources can therefore both violate in only two one-extra geometries.
\begin{itemize}
\item a two-colour connection between those two resources (no incidence cycle), in which both scans must read the disabled type \(T\) at the opposite root resource, or
\item the three enabled faces of the tetrahedron, with the implanted \(T\) disabled. Its three outside spoke resources form the only incidence cycle.
\end{itemize}

A one-colour wheel, or one-colour tetrahedron, does not give a violation in any other planted colour. In a two-colour connection the path is unique, and both scans must invoke each of its factors to reach the opposite focus resource. Its length \(\ell\ge2\), since the only one-step factor between the two planted adjacent resources is the disabled \(T\). Independent-arrays visitation along that specified path is bounded in either direction by \[
    \frac{C^\ell (1+S)^\ell}{(\ell-1)!\,h^\ell}\,e^S,
      \qquad S=-\log Q(1).                            \tag{6}
\] Indeed the first chosen priority requires failure of earlier off-path candidates at a single-focus root, at cost at most \(C Q(u_1)\). At remaining calls the corresponding factor is \(C Q(u_i)^2\), because the scanner has two focus resources. The prior private off-path tests are independent once the selected path clocks are fixed. Selected path candidates are omitted from the failure bound. Their small individual hit probabilities preserve the private upper envelope. The two candidate lists at a call omit only their parent. Strictly decreasing priorities, with \(Q(u)^2du=dU/h\), give (6).

For fixed short \(\ell\), the total number of such paths closed by planted \(T\) is \(O(nh^{\ell+1})\) by the bounded rooted wheel count. Square (6) because the two root arrays are independent, then multiply by \(1/(hQ(1)^2)=O(1)\). The contribution is \(Pn h^{2-\ell}\le Pn\). A third distinct root cannot violate in this one-extra component. For all \(\ell\) past a sufficiently large fixed cutoff use at most \((Ch)^\ell\) linked paths at each of the \(O(n^3p^3)\) planted triangles, without the closing gain. The geometric factor \((C(1+S)^2/h)^\ell\) after squaring (6) beats the missing polynomial factor for that fixed cutoff.

In the tetrahedron with \(T\) disabled, a root first accesses the core through its own face. Merely visiting that face cannot repeat a type, since its two new outside resources see the other two faces in different list slots. Nor has the scan reached another planted root at that stage. Thus each violating root uses at least two positive core marks along its own ancestry: its first face and then one of the other two. Conditions before this two-step history cost \(C Q(u_1)\) and \(C Q(u_2)^2\) respectively, as above. The integral is \(P h^{-3/2}\). The \(O(nh^3)\) tetrahedral placements therefore contribute \(Pn\) for two independent roots (inverse normalization \(Q(1)^{-2}\) and \(1/h\)) and \(Pn/h\) for three. These are the shared-extra cases. No assertion of independent host edges in them is needed. This proves (4), also for arbitrary mixed times, by the horizon-1 domination already noted.

\hypertarget{sec8-3}{}\subsection{The linear forcing term}

Let \[
 W(U)=\frac1h\sum_{T\subset H}\sum_{a\in T}|Z_a(t)-z_a(t)|,\qquad
 \mathcal B(U)=\frac1h\sum_{T,a\in T}|E_{a,T}(t)|/m_a(t).
\] By (2), \(M_bM_c\,ds=O(dU(s)/h)\), the bounded normalized incidence degrees, and (4), \[
 W(U)\le\mathcal B(U)
    +\frac{P}{h}\int_0^U
          \{\|z(v)\|_1+W(v)+Pn\}\,dv.                 \tag{7}
\] Only the linear part is estimated as a small Volterra operator. The terms containing \(Z_a(t)\) times some other \(Z_b(s)\) are controlled by the independent-root budget (4). From (3), after extracting the main negative transport, the error in the right side has \(\ell^1\)-norm \(O(W(U)+Pn)\), apart from the linear connected source \(\Psi_e(U)=-\sum_{T\ni e}\Theta_T(t,t)/(hQ(t)^2m_e(t))\).

Here is a useful sufficient condition for the linear estimate. Write \(S=-\log Q(1)\), \(X(U)=\|z(U)\|_1\) and \(Y(U)=\int_0^U W(u)\,du\). Suppose for some \(A\ge n\) that
\[
 \int_0^U \big(\|\Psi(u)\|_1+\mathcal B(u)\big)\,du
       \le A e^U \qquad (0\le U\le S).                    \tag{8}
\]
Then (3) and the evolution bound give \(X(U)\le P(Ae^U+Y(U))\). Integrating (7) and absorbing the term \(PSY(U)/h\) gives
\[
 Y(U)\le P\left(Ae^U+h^{-1}\int_0^U(U-u)X(u)\,du\right).
\]
Since \(\int_0^U(U-u)e^{u-U}\,du\le1\), substitution in the first inequality costs a factor \(P/h=o(1)\) on \(\sup_{U\le S}e^{-U}X(U)\). Thus \(\|r(1)-m(1)\|_1\le C Q(1)X(S)\le PA\). This implication allows polynomial slack in \(A\). It also explains why integrated errors suffice. In particular, a pointwise expectation bound for a remainder can be integrated before applying Markov's inequality. No simultaneous probability bound over all horizons follows from that operation.

\clearpage\hypertarget{part9}{}\section{Three survival tests with one triangle disabled}\label{part9}

The last comparison switches one clock at a time between the priority arrays for the three roots. Only two root tests change in each difference. The third contributes its actual survival indicator. This permits the same geometric counting as for adjacent edges, with one additional configuration on four vertices.

\hypertarget{sec9-1}{}\subsection{Two ways of connecting the roots}

Use the notation of Part~\go{8}{G}. A triangle \(T\) of \(H\) is planted but disabled everywhere. Its three resources are roots \(a,b,c\). Allow arbitrary horizons \(\mathbf t=(t_a,t_b,t_c)\in[0,1]^3\). Set \[
 \Theta_T(\mathbf t)
   =\mathbb E^{\, -T}(F_aF_bF_c\mid H)
       -\prod_x\mathbb E^{\, -T}(F_x\mid H),
\] where \(F_x\) tests survival at its own horizon. The following is the three-root version of the marked comparison, uniformly for every deterministic \(\mathbf t\): \[
 \Theta_T(\mathbf t)=
     \sum_{P}\Theta_{T,P}^{\rm cov}(\mathbf t)
       +\sum_{\substack{x\notin T\\K_4(T,x)\subset H}}
             \Theta_{T,x}^{\rm tet}(\mathbf t)
       +R_T(\mathbf t),\qquad
 \mathbb E\!\left[{\bf1}_{\mathcal G}
     \sum_{T\subset H}|R_T(\mathbf t)|\right]
                    \le C n^3p^5 h^C .              \tag{1}
\] Here \(\mathcal G\) is the common through-prefix good event, \(p\) the deterministic cut density, \(h=np^2\), and the fixed thin exponent is chosen after the finite constants in this proof.

A path \(P\) joins a specified pair of roots sharing anchor \(v\): its ordinary link word runs between the other two endpoints. It is simple, and \textbf{has at least three steps}. A two-step word through \(x\) together with the planted \(T\) is exactly \(K_4(T,x)\), so is never included again as an open path. For \(P\) the two roots use a physically joined incidence-tree core, and the third root uses a separate occurrence tree. The superscript cov denotes the full three-product connected difference in that model: because the third root is independent it equals its survival profile times the two-root path covariance. The core factors have one raw coordinate each, and each core-resource outside tree is independent of the other outside trees. The tetrahedral model has the three faces other than \(T\), one clock per face, and separated outside trees at its six resources. Its contribution is its full three-product connected difference (pair terms plus three-root centred product), not three copies of this difference.

For the comparison itself, make the outside occurrence trees by omitting the designated core types and \(T\) in all their ordinary candidate sets, routing a core occurrence to the core where appropriate. These private profiles, even for polynomial-length simple \(P\), satisfy \(m_g^{\rm off}/m_g=1+O(P_0/h)\) on the advanced good host, where \(P_0=\mathrm{polylog}(n)\). Indeed a physical resource belongs to at most two path factors, or at most two tetrahedral faces after adding back \(T\). The per-row omission is bounded. The finite gated cavity perturbation from \subgo{5}{2}{D.2} therefore applies simultaneously, without a factor proportional to total path length. The same applies to the separate third-root tree. In \subgo{9}{5}{H.5} we explain why one changes profiles only after cancelling the disjoint terms.

\hypertarget{sec9-2}{}\subsection{Two changing roots and one fixed root}

For three actual Boolean raw-clock functions, \[
 \Theta=\operatorname{Cov}(F_a,F_bF_c)
                      +(\mathbb E F_a)\operatorname{Cov}(F_b,F_c).
 \tag{2}
\] Apply the raw identity at the start of \go{6}{E} to each covariance, using the same total order by actual raw triangle type. In the first covariance decompose the product pair of runs as \[
  \delta(F_b F_c)
       =(\delta F_b)F_c^+ + F_b^-(\delta F_c),
 \tag{3}
\] where \(+\) and \(-\) are the two hybrid arrays at the pivot. In the second term we can realize \(\mathbb E F_a\) using a third independent raw array. The formal \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleNativeEffectiveSourceAssembly.lean}{finite comparison} and \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleNativeConnectedSourceAssembly.lean}{recombination} instead keep that actual mean as a scalar and set the unused horizon in the second covariance to zero. These give the same identity (2) before comparison. The descriptions of individual effective terms below use the independent array convention. Each of the resulting summands consists of two active Boolean differences and one passive Boolean answer. All terms can use the same depth cutoff; (2)--(3) are exact on these finite functions. The passive root does not need a pivotal ancestry, and its positive value can be dropped when bounding a diagnostic. Its swept trace, however, must be included in that diagnostic, with whichever fixed array the formula assigns. There are at most a fixed number of records and three master arrays, independently of lengths.

In each active pair of runs choose, at a changed call, the first successful child on the failing side as in \subgo{7}{3}{F.3}. The surviving side queries that child unless the candidate is the pivot itself. This gives a visited strictly decreasing path to the pivot, with the same \(Q^2\) full-horizon off-core requirement at ordinary paired child focuses. A root has one focus and the marked end costs only a bounded loss. This argument uses no equality between the two horizons or between the passive and active horizons.

\hypertarget{sec9-3}{}\subsection{Matching the two experiments}

Include all three initial vertices and seed edges, even a passive root not reached by an active ancestry. With at most one extra, the seed-colour classification in \subgo{8}{2}{G.2} applies. An active pivot used from two roots forces their incidence regions to connect. If that connection has two colours only, there is one oriented simple link path between them. Its two pivot ancestries contain the whole path, ending at its marked factor or following a common outside attachment. The passive root has no connection to that component. Its private value therefore comes from a separate ordinary tree even when its true raw array is an \(X/Y\) hybrid shared by name. If all three colours connect, the unique core is \(K_4(T,x)\) with \(T\) off. Two active ancestries need not use all three of these faces, but they must access the outside label \(x\). The extra geometry is precisely that full four-label support. At most three cyclic core factors can occur, each of which is either designated or globally disabled. The independent ordinary branches have a unique attachment to this core. A one-colour self cycle has no two-active summand unless another extra connects it to another colour.

Order effective coordinates by actual type and tie-break unvisited duplicates. Apply (2)--(3) on every declared core. On a path the components of the internal joined model are independent of the third-root tree. On a tetrahedron use all the terms of (2)--(3) with its common three core factors. The active exterior pivot is uniquely specified by its attachment and its factor sequence, or by its core coordinate. Even for the tetrahedron an exterior ordinary tree attaches only once. Two entrances at distinct resources would require another nonordinary contact. Thus there is no ambiguity between two polarized paths to the same pivot, nor an extra coefficient for how many of the three core faces were used by an active ancestry.

Match the real and declared model records by first-read compilation as in \subgo{6}{3}{E.3}. Assign the appropriate \(X,Y\), and independent passive \(W\) slots when used, at their first corresponding type reads. Match an actual core type to its designated core coordinate, including when one reaches it through a different incident resource. Suppress \(T\) in both laws. All other occurrence identities are inherited from their unique ordinary branch. A repeated eager type on distinct outside ordinary focuses would already have all its vertices enrolled. Inside its one ordinary tree it is either the omitted parent, or gives another incidence connection. Between different outside attachments it likewise gives another connection. The only possible cycles of the specified tetrahedron were included by design. Therefore away from a second-extra diagnostic, the Boolean signs and the extra passive positive factor match term for term. This is a claim about visited coordinates in these finitely many records, not about independence of unread occurrence trees in the physical actual graph.

Conversely a clean effective marked term on a two-colour path needs both active ancestries to reach the same coordinate, so they cover its rooted link path. Other active pairs that try to use a disjoint passive tree contribute zero. A clean effective tetrahedral marked term needs at least two of its rooted regions and therefore includes \(x\). If there is a different physical connecting path or tetrahedron in the matched support, it adds another geometric extra: two different anchored paths have an additional rim edge after merging their endpoint incidences. In the tetrahedral case its external label is common to all three seed colours and any other join adds an extra. In particular, length-two paths must not be present as alternate owners of a tetrahedron. These are the clean assignment and reverse assignment for the summands of (2)--(3). Removing clean indicators now requires an absolute \textbf{marked} remainder on both sides, rather than comparison of bare failure probabilities.

\hypertarget{sec9-4}{}\subsection{Counting histories with a second extra edge}

Use the cut of Parts~\go{6}{E} and \go{7}{F}, with the following shape and measure details. There are now \(k=3\) planted edges, a fixed additional passive record (or its two hybrid forms), and the true order is the original real-type order on the active pivot. None changes the ordinary forest count. A diagnostic is stopped at its required extra count, and a physical selected skeleton consists of the two positive pivots, the ancestries of the finitely many retained extra endpoints before stop, and its bounded forest branch points. Passive queries need neither a third marked pivot nor a third time-constrained path unless a passive ancestry supplies one of the finitely many retained extra endpoints. Horizon monotonicity of the absolute upper bound allows all times to be at most 1. The selected chronology has only a bounded number of chain breaks (cut also at the tetrahedron's three fixed faces), so one retains a paired full-horizon failure factor on each ordinary paid birth except a bounded number. A shared physical mark is charged once, choosing one sufficient occurrence of its \(X,Y,W\) raw copies. No product of ancestor-survival factors is extracted just because the pivot or passive path met several worlds.

On the actual side, for a fixed cap \(B\) on extras the labelled count is \(p^{3+2}h^{m}\) for \(m\) paid ordinary births, times \(C^m(m+1)^C\) encodings. The last pivotal candidate or a cut edge can add a bounded number of unweighted birth choices and is paid in \(h^C\). The volume in the retained time coordinates is \((C\log h/h)^m/m!\), again up to \(h^C\). A \(B\)-extra tail can sum all \(n^3\) real pivots and apply the stopped \(B\)-extra count to the finite set of sweeps. Set \(B\) large before choosing the thin exponent, so \(n^3p^{B-2}\) is harmless.

On the effective side fix in advance the one-extra declared core. For a simple \(L\)-step link its \(L-1\) new labels add \(2(L-1)+1\) edges beyond \(T\). They are supported by the two marked paths, including at most one marked-end boundary candidate. For a tetrahedron fix in advance the one label \(x\) and its three spokes. All specified labels except at most a bounded marked-end budget are therefore represented by the selected positive ancestry routes. Specifying the core is not a separate sum over all core choices with an unrelated unmarked failure probability. Stop the \textbf{physical} diagnostic at the first additional extra (including a nonrequired adjacency already among planted labels). The static fixed pattern contains the \textbf{entire specified core from the start}, including any suffix not yet queried at the diagnostic. When a diagnostic edge ends at a far specified core label, charge the new required edge with no new label there. If a diagnostic endpoint is an as yet unregistered exterior label, include its selected incoming positive ancestor route in the same static template together with that full specified core. The core support and this first additional edge are controlled by one annealed stopped spread event, not two sequential conditional probabilities. Past the diagnostic, use \(Ch\) candidate choices only for the retained \textbf{noncore} abstract occurrences, with independent occurrence side lifetimes. Any still unread core suffix has already been planted, so its timed occurrences bring no new choice of physical labels. Never count such a suffix by \(Ch\) after stopping. A physical cutoff does not truncate the remaining abstract route witnesses. The union of the two abstract active routes and the bounded witness prefixes consists of a bounded number of chains after cutting the same core/branch incidences as above: in a path there is no cyclic core, and in a tetrahedron each positive route can use its three core types at most once before the pivot, by strict chronology. Multiple visits to one abstract occurrence from different active/passive records are charged once. This gives \(p^{3+2}h^C\) for each fixed labelled \(T\) for the \textbf{annealed} quantity with the factor \({\bf1}_{\{T\subset H\}}{\bf1}_{\mathcal G}\), after summing core, marked occurrence, ordinary labels and times. It is not a bound conditional on \(T\subset H\), and it is not multiplied by an extra core or pivot count.

For completeness the depth cutoff is polynomial as in Part~\go{7}{F}. Take \(D=n^\theta\) with fixed small \(0<\theta<1/2\) and then \(\epsilon\ll\theta\). A selected stopped physical support has \(O_B(D)\) labels and hence at most \(n^{\theta^{\prime}}\) for any fixed \(\theta<\theta^{\prime}<1/2\), as required by (D). On long-line events use raw chronological volume \((Ch)^{D/4}/(D/4)!\) \emph{before} any use of regular lifetime factors. It beats the crude effective candidate multiplicity \((Ch)^{O(D)}\) as well as the true polynomial pivot count after the stated order of parameter choice. Thus regular \(Q^2\) factors are only used on shallow full-cover tests, not on an artificial cutoff answer. Removing the true endpoint cutoff costs only its long-chain probability. Removing the effective cutoff for cores of length at most \(2D+O(1)\) costs the same raw tail over its candidate count. Longer path terms have no finite-depth marked term and their actual effective covariance has the ordinary time-factorial tail from the exact path expansion, uniformly in the horizons including the passive factor. This verifies (1).

\hypertarget{sec9-5}{}\subsection{Completing the single-edge estimate}

The two kinds of error have different roles. In (1), let \(\Psi_R\) and \(\mathcal B_R\) denote the quantities in \subgo{8}{3}{G.3} with \(\Theta\) replaced by \(R\). The inverse private probabilities are \(O(\sqrt h)\) on the good event. Integrating (1) over the deterministic horizons used in these quantities therefore gives
\[
 \mathbb E\left[{\bf1}_{\mathcal G}\int_0^S
         \big(\|\Psi_R(U)\|_1+\mathcal B_R(U)\big)\,dU\right]
       \le n^{1/2+O(\epsilon)}.
\]
For the effective terms the order of summation matters. On a path, disjoint contributions to the joint and product probabilities cancel before one replaces the outside profiles by the common private field. With at most \(\lceil(\log n)^2\rceil\) factors, the relative errors \(O(P/h)\) in the individual profiles still give a relative \(O(P/h)\) error in their product, enlarging the log power. For longer ordered chains the factorial estimate in \subgo{6}{2}{E.2} gives a tail bounded by \(n^C 2^{-\lceil(\log n)^2\rceil}\) on a phase interval of length \(O(\log n)\). The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleEffectiveSignedResourceProxyPathLogSquareTail.lean}{tail bound} absorbs any fixed polynomial factor. In the tetrahedron each root has just one incident enabled face. A root whose face is removed is independent of the other two. The pair contribution therefore requires both corresponding faces and the centred triple requires all three.

\lead{The estimate used at the common cut.}
The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleEffectiveSignedResourceProxyPathActualGlobalRank.lean}{signed and mixed-time estimates} in the formal proof allow small powers of \(n\) in the errors. We use their \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleEffectiveSignedResourceProxyPathActualRankPrivateTerminalWhp.lean}{terminal marginal estimate} directly. At the accepted step of \S\ref{technical}, let \(\gamma>0\) denote the fixed constant \texttt{canonicalBFLGamma} of that estimate. For each fixed \(0<v\le\gamma/10000\), with probability tending to one,
\[
 \sum_{e\in E(H)}|r_e(1)-m_e(1)|
     \le n^{7/8+1/1000}+4455\,n^{1+4v}.                 \tag{4}
\]
The two probabilities here use the same prefix and the full continuation. The private field is the limit of the independent tests of \S\ref{technical}. The decreasing-priority path bound makes that limit independent of the truncation rule.

\lead{Pairing at the nominal centre.}
The formal \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Continuation/Sources/TrueFourCycleEffectiveSignedResourceProxyPathActualTerminalGradientPairing.lean}{gradient pairing} uses the density predicted from the prefix. For the centre \(p_*\) in \go{5}{D} we give a direct bound. Let \(A_H\) be the adjacency matrix, \(\rho=p_*/p=(2h)^{-1/2}\), and \(V=m(1)/\rho-p(J-I)\), with \(J\) the all-ones matrix. Choose \(0<\alpha\le\min(\epsilon,\kappa,c)\), where \(\kappa,c>0\) are the relative error exponents for the prefix counts and private field in \S\ref{technical}. Since \(Q(1)/\rho=1+O(h^{-1})\),
\[
 V=A_H-p(J-I)+E,\qquad |E|\le C n^{-\alpha}A_H.
\]
For distinct \(x,y\), the \(xy\) entry of \((A_H-p(J-I))^2\) is
\[
 C_H(x,y)-p(d_H(x)+d_H(y)-2A_{H,xy})+(n-2)p^2
       =O(hn^{-\alpha}),
\]
where \(C_H\) denotes codegree in \(H\). The same bound holds for \((V^2)_{xy}\), by expanding the error terms and using \(C_H(x,y)=O(h)\) and \(p\,d_H(x)=O(h)\). Also \(\sum_x|V_{ux}|=O(np)\) and \(\max_{u,x}|V_{ux}|=O(1)\). For \(e=\{u,w\}\) the simple three-path derivative is
\[
 D_e(m)=\rho^3\sum_{x\ne u,w}V_{ux}\big((V^2)_{xw}-V_{xu}V_{uw}\big).
\]
The subtraction excludes a return to \(u\). Thus \(\max_e|D_e(m)|=O(\rho^3 np(hn^{-\alpha}+1))=O(\sqrt n\,n^{-\alpha})\).

Choose \(v>0\) after fixing the cut and its error exponents, with \(v\le\gamma/10000\) and \(4v<\alpha\). Multiplying (4) by this gradient bound gives
\[
 |\mathcal J_{\rm self}|
       =O_{\mathbb P}(n^{3/2+4v-\alpha})
       =o_{\mathbb P}(n^{3/2}).                          \tag{5}
\]
Combining (5) with the adjacent estimate and \go{5}{D} (2) gives
\(T_q(G_*)/[(n)_4p_*^5/8]\probto8/3\).
Since \(q/p_*\probto1\), this proves Theorem~\ref{th:cycle}.
\clearpage\hypertarget{part10}{}\section{Colour switching at fixed edge count}\label{part10}

In this part \(p=M/\binom n2\) is the realized terminal density and \(b=1/\sqrt2\). We write \(B_{\rm all}=B\) for the statistic in §\ref{overlap}, \(S_{uv}\) for the set of exterior vertices adjacent to exactly one of \(u,v\), and \(C_4\) in a count formula for the number of unoriented simple four-cycles. The two inputs of (A) have separate proofs. First we explain the deterministic cancellation that bounds the bias.

\hypertarget{sec10-1}{}\subsection{The exact colour identity}

Take the sum over unordered root pairs \(u,v\), and unordered outside tip pairs \(x,y\), of \[
 (A_{ux}-A_{vx})(A_{uy}-A_{vy})
       \big[c_{G-\{u,v\}}(x,y)-(n-4)p^2\big].
\] Call this sum \(B_{\rm all}\), and split it as \(B_{\rm in}+B_{\rm cross}\) according as the tips lie in the same or different components of the graph \(G[S_{uv}]\). Terms involving tips outside \(S_{uv}\) vanish. Let \(W=\sum_x\binom{d_x}2\), \(D_2=\binom M2-W\) be the number of unordered disjoint edge pairs, and \(P_j\) the number of unoriented simple \(j\)-edge paths. Exact multiplicities give \[
     B_{\rm all}=4(n-4)C_4-P_4-(n-4)p^2\big[(n-3)W-4D_2\big].             \tag{1}
\] For the positive same-root adjacency term, each circle has two pairs of opposite tips and two ordered choices of the common-witness roots, and its other comparison root can be any of \(n-4\) labels. For the opposite-root term the endpoints and the intermediate common witness specify an unoriented four-edge path, each counted once. Without the common-witness factor the same-root term is a wedge with \(n-3\) choices of comparison root, while orienting one endpoint of each of two disjoint edges as a root gives four choices. This proves (1).

Here is the cancellation on the fluctuation scale. Write \(D=2M/n=(n-1)p\), \(\delta_x=d_x-D\), \(V=\sum\delta_x^2\), \(Q=\delta^{\mathsf T}A\delta\), and \(R=(\|A\delta\|_2^2-\sum_x d_x\delta_x^2)/2\). Triangle-freeness gives exactly \[
\begin{aligned}
 P_3&=(D-1)^2M+(D-1)V+Q/2,\\
 P_4+4C_4&=(D-1)^2(W+V)+(D-1)Q+R .
\end{aligned}
\] For the first, choose the central edge and one remaining neighbour at either end. Equality of the two end labels would be a triangle. For the second, choose a middle vertex \(z\) and two distinct neighbours, then one other neighbour of each. The only way to repeat a vertex is equality of the two outside endpoints, which counts each circle four times. The mixed term is \((D-1)\sum_z(d_z-1)(A\delta)_z=(D-1)[(D-1)V+Q]\), as \(\sum\delta_x=0\) and \(\sum(A\delta)_z=V\). The quadratic term in the two endpoint degrees is \(R\).

The centred-cycle expansion is \[
 \mathcal T_p=C_4-pP_3+p^2[(n-3)W+2D_2]
        -p^3(n-2)(n-3)M+p^4N_4.
\] Here a path of length three belongs to a unique candidate circle. A wedge can use any fourth label, two disjoint edges are opposite in two circles, and a single edge belongs to \((n-2)(n-3)\) circles.

On graphs with \(D\sim b\sqrt n\), \(V=O(nD)\), \(\max d_x=O(\sqrt n)\), and \(\|A-p{\bf1}{\bf1}^{\mathsf T}\|=o(\sqrt n)\), the terms \(DQ\) and \(R\) are \(o(n^{5/2})\). In substituting into (1), one may replace \(p\) by \(D/n\), each \(n-j\) in coefficients by \(n\), and \(D_2\) by \(n^2D^2/8\) in the \(p^2\)-weighted total terms. These changes cost \(O(n^2)\). Direct collection then gives \[
 B_{\rm all}-4(n-3)\mathcal T_p
   =3nD^4-4nD^3-6D^2 W+2DW+3D^2V+o(n^{5/2}).
\] Using \(2W=n(D^2-D)+V\), the \(nD^4,nD^3,D^2V\) terms all cancel, and the remaining \(-nD^2+DV\) is \(O(n^2)\). Consequently \[
                  B_{\rm all}=4n\mathcal T_p+o_{\mathbb P}(n^{5/2}).        \tag{2}
\] The replacement of \(4(n-3)\) by \(4n\) in (2) costs \(O_{\mathbb P}(n^2)\) by the fixed-pattern count for \(C_4\) \cite[Theorem 1]{An} and the displayed expansion. In fact the argument works with \(V\le n^{3/2+\delta}\) and a spectral saving \(n^{-\gamma}\) relative to \(\sqrt n\), for \(0<\delta<\gamma<1/2\). Then \(DQ,R=o(n^{5/2})\) and the term \(DV\) is still \(o(n^{5/2})\). These are the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticTrueDegreeBiasSpectral.lean}{spectral and degree bounds} used in the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/TerminalDegreeLateEnergyThinSameMOne.lean}{formal proof of (A)}. They suffice for the fixed tolerance \(S/8\), since \(S\sim b^5 n^{5/2}/2\) in probability.

\subsection{Components under the common mass}
The statements in (A) are sufficient for Theorem~\ref{th:global}. Here we give a counting argument explaining the colour estimate directly under \(\mu\). The formal route to that estimate uses \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticObservedLongPath.lean}{long paths}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticObservedSusceptibility.lean}{component moments} and the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticObservedCrossEndpoint.lean}{cross term}. For the path bounds below we can instead use the positive-edge inequality \go{14}{L} (2) under \(P_n\), since \(\mu\le P_n\). This avoids any assumption that a uniform static graph is usually similar to the leave.

Fix anchors \(u,v\). Colour each vertex of \(S_{uv}\) according to its unique neighbour among the anchors. Triangle-freeness forces the colours to alternate on every path in \(G[S_{uv}]\). A path of length \(\ell\) uses \(\ell+1\) distinct tips, their \(\ell+1\) spokes and \(\ell\) path edges. For \(1\le\ell\le L_n=\lceil C\log n\rceil\), the expected number, restricted to \(\mathcal G\) in \go{14}{L}, is bounded above by
\[
 (1+o(1)) n^{\ell+1}p_*^{2\ell+1}
       =(1+o(1))\sqrt n\, b^{2\ell+1},\qquad b=1/\sqrt2 .
\]
Two orientations cancel the two choices of initial colour. All patterns used here meet the sparsity requirement of \go{14}{L}. Each tip has one spoke, the tip graph is a path or a forest, and at most two extra edges will be used for one witness. Taking \(C\) large, a union bound over all pairs excludes paths of length \(L_n\) with probability tending to one.

Fix a small \(\delta>0\). With probability tending to one, uniformly in the two anchors, we have
\[
 |S_{uv}|\le n^{1/2+\delta},\qquad
 \max_{C'\ {\rm component}}|C'|\le n^\delta,\qquad
 \max_{x\ne y}C(x,y)\le n^\delta. \tag{3}
\]
For the first bound take a sufficiently large fixed moment of a vertex degree. Grouping by the number of distinct spokes and using \go{14}{L} bounds the restricted moment of order \(s\) by \(O_s(n^{s/2})\). The last bound follows from Theorem~\ref{th:max}. For the middle bound count \(\sum_{C'} |C'|^s\) on \(\mathcal G\) with no long paths. Connect each ordered list of \(s\) tips from one component by a tree with at most \(sL_n\) edges, pruning any unmarked leaves. After suppressing unmarked degree-two vertices there are \(O_s(1)\) vertices. Hence the number of marked shapes at length \(\ell\) is at most a polynomial in \(1+\ell\) depending on \(s\). Each tree uses \(\ell+1\) spokes and \(\ell\) tree edges. Summing the resulting geometric bound gives \(O_s(\sqrt n)\). Markov's inequality and a union bound with \(s\delta>3\) suffice. Choose the constants in \go{14}{L} after \(s,C\). The event \(\mathcal G\) is used in expectations under the dynamic process only. The conclusions (3), which concern the graph itself, pass to \(\mu\).

\subsection{The within-component contribution}
For a fixed \(\ell\ge1\), there are asymptotically \(\sqrt n\, b^{2\ell+1}\) paths per root pair, averaged over root pairs. Indeed apply \cite[Theorem~1]{An} to the path with its spokes and two roots. Every subgraph has density strictly below two, since on the tips the edges form a forest and each tip has one spoke. The presence of the path already forces exclusivity of its tips by triangle-freeness. Summing over ordered roots and unoriented paths gives the stated average.

A common neighbour of the tips at the two ends contributes an extra weight. For \(\ell=1\) there can be none. For \(\ell\ge2\) a new witness outside the path and the roots adds one label and two edges, multiplying the leading count by \(b^2\). The enlarged pattern is triangle-free and still has all subgraph densities strictly below two. An internal witness is forced at \(\ell=2\), giving one additional unit. For \(\ell\ge3\) any internal witness costs at least one further edge and its normalized contribution tends to zero by \go{14}{L}. Pairs with two distinct paths of bounded lengths are negligible. With \(j\) tips their graph contains a cycle, so the \(j\) spokes and at least \(j\) tip edges give \(O(1)\) in expectation per root pair on \(\mathcal G\). Adding a witness preserves this bound.

To pass from bounded to arbitrary distances, bound the absolute weight along a path by the common-neighbour count plus a constant on \(np^2=O(1)\). An outside witness costs \(np_*^2\), and there are at most \(\ell+1\) choices of an internal witness. Consequently the expected contribution of all lengths \(L_0\le\ell\le L_n\), per root pair on the restricted event, is
\[
 O\left(\sqrt n\sum_{\ell\ge L_0}(1+\ell)b^{2\ell+1}\right).
\]
Markov's inequality and then \(L_0\to\infty\) justify summing the fixed-length limits. The sign is \((-1)^\ell\) and the subtracted centre tends to \(b^2\). Length one therefore contributes \(b^2 b^3\sqrt n\) to leading order, length two contributes \(b^5\sqrt n\), and the longer lengths cancel. Multiplying by \(\binom n2\) gives \(B_{\rm in}/n^{5/2}\probto b^5\) under \(P_n\).

\subsection{The cross term under parity constraints}
Expose the graph outside \(u,v\), the bit \(uv\), each exterior vertex's number of attachments to the two roots and the total edge count. Under \(Q^*\) every permitted assignment of the remaining colours is equally likely. A vertex attached to both roots cannot be adjacent to an exclusive neighbour. Thus the only restrictions on component flips come from the root parities. Flipping an odd component changes both parities. Relative to any one allowed colouring, the signs \(\sigma_i\) of the flips are independent fair signs subject to \(\prod_{i\in O}\sigma_i=1\), where \(O\) indexes odd components.

For each pair let \(Z_{uv}\) be its cross contribution divided by \(\sqrt n\), setting it to zero unless (3) holds locally with bounds \(2n^{1/2+\delta},2n^\delta,2n^\delta\) on the set size, component size and exterior codegrees, and \(np^2\le 2\). These tests are invariant under the flips. On passing them,
\[
 Z_{uv}=\sum_{i<j}w_{ij}\sigma_i\sigma_j,\qquad
 |w_{ij}|\le C n^{\delta-1/2}|C_i||C_j|.
\]
Only the pair equal to \(O\), if \(|O|=2\), can have nonzero conditional mean. Two distinct pair monomials have nonzero conditional inner product only when their index sets differ by symmetric difference with \(O\). Each has at most one such partner. This proves
\[
 |\mathbb E[Z_{uv}\mid\text{exposure}]|\le C n^{3\delta-1/2},\qquad
 \mathbb E[Z_{uv}^2\mid\text{exposure}]
 \le 2\sum_{i<j}w_{ij}^2\le Cn^{6\delta},
\]
since \(\sum_i|C_i|^2\le4n^{1/2+2\delta}\). This argument works with any number of odd components. See the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookPrivateCavitySameMStaticObservedAnyParityCross.lean}{parity calculation}.

Choose \(6\delta<a<1/4\), and, independently of the graph, sample \(k=\lfloor n^a\rfloor\) disjoint root pairs uniformly. For fixed pair values, the variance of their sample mean is at most \(C(1/k+1/n)\) times the empirical second moment. Indeed, two sampled pairs are independent uniform pairs conditioned to be disjoint. The excluded probability is \(O(1/n)\) conditional on either pair, so use \(2|xy|\le x^2+y^2\) on the excluded pairs. By the preceding second moment bound the sample and population means differ by \(o_{\mathbb P}(1)\) under \(Q^*\), hence outside a set of vanishing common mass.

Under \(P_n\) the sampled roots span no edge with high probability by the edge-count estimate and \(k^2/\sqrt n=o(1)\). On this event omit the other roots when computing exterior codegrees for each pair. The sets of tips and their components are unchanged. Under \(P_n\) the expected number of lost witnesses per pair is \(O(k)\) by the fixed four-edge pattern bound \cite[Theorem~1]{An}, since each other root gives \(O(n^2 p_*^4)\) in expectation. The normalized average change thus vanishes in probability. The local tests pass for both versions with high probability by (3). These statements pass to \(\mu\).

Under \(Q^*\), conditional on the empty root block and the joint exterior exposure, the component flips factor across root pairs. Each exterior degree is unchanged and no triangle can use two roots. The same mean and variance bounds for the reduced statistics make their sample mean vanish in probability on this event. This last exceptional mass passes from \(Q^*\) to \(\mu\). Combining the comparisons shows that for every \(\eta>0\),
\[
 \mu\{|B_{\rm cross}|>\eta n^{5/2}\}=o(1).
\]
Thus \(B_{\rm all}/n^{5/2}\) is within any fixed positive tolerance of \(b^5\) outside vanishing common mass. Since \(2S/n^{5/2}\probto b^5\) under \(P_n\), this gives the colour estimate in (A). No event was conditioned on the two graphs being equal.

\clearpage\hypertarget{part11}{}\section{Surplus edges and the unexplored sample}\label{part11}

A breadth-first exploration gives a forest, but the forest alone does not determine the sampled graph. We compare the positions of all additional edges, called surplus edges, and then reconstruct the sample at the first late time when the queue is empty. The argument uses two estimates from the formal proof, one for the exploration counts and one for the remaining graph.

Let \(G\) be the terminal graph on \(n\) vertices, \(D=2e(G)/n\), \(p_G=D/(n-1)\), and \(S\) an exact uniform \(r\)-subset with an independent uniform labelling by \([r]\). For every fixed \(0\le L<\infty\), the claim is \[
 \sup_{\substack{1\le r\le n\\ |rD/n-1|\le Lr^{-1/3}}}
 d_{\mathrm{TV}}\!\left(\mathcal L(G[S]\mid G),\
       G(r,p_G)\mid\{\text{triangle-free}\}\right)
       \xrightarrow{\mathbb P}0.                                      \tag{1}
\]
We set the empty supremum to zero. The bound permits a choice of \(r\) depending on \(G\), since on each host the maximum is over a finite set. For \(r\le (2L)^3\), both laws give an empty graph with probability tending uniformly to one by their expected edge counts before conditioning. For the other admissible sizes, \(1/2<rD/n<3/2\). Since \(D\sim\sqrt{n/2}\) in probability, first \(r\asymp\sqrt n\) and then \(r\sim\sqrt{2n}\), uniformly with high probability. Write \(R=\sqrt n\). The window in (1) therefore lies, apart from the bounded sizes, in the range of the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeCriticalRawRosterSigned.lean}{formal uniform comparison},
\[
 R\le r\le 2R,\qquad
 |rp_G-1|\le Lr^{-1/3}+O(n^{-1})\le R^{-1/3+1/5120}.
\]
In the argument below we keep the tighter bound \(|rp_G-1|=O_L(r^{-1/3})\) from (1).

\lead{Two inputs.}
Choose the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeDensityTuning.lean}{exploration horizon} \(K=\lfloor R^{159/200}\rfloor\) and the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeEmptyWindow.lean}{starting time} \(t_0=\lfloor K/4\rfloor\). Each step processes the first vertex in the queue, starting a new component if necessary. Let \(\tau\) be the first number of processed vertices in \([t_0,K]\) at which the queue is empty. We record a failure if no such time exists. The following estimates hold on sets of hosts of probability tending to one, uniformly for the sizes under consideration.
\begin{itemize}
\item The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeOrderedCountTV.lean}{integer exploration comparison}, with the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeProductionPrefix.lean}{terminal host estimates}, replaces the counts through step \(K\) by ordinary Erdős--Rényi (ER) counts while using the original conditional rules for the hidden host labels at each step. The resulting law, called the lift, differs from the original joint exploration law by \(o(1)\) in TV.
\item The \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateNativeGrowingCyclicPGWResidualComplete.lean}{conditional remainder estimate} compares the remaining labelled graph given the full exploration history at a successful stop with \(\tf(r-\tau,p_G)\). The TV distance, averaged over the host exploration histories with the indicator of success, is \(o(1)\).
\end{itemize}
Here \(K\asymp r^\gamma\) with \(\gamma=159/200<4/5\). We explain the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateCanonicalFullTV.lean}{surplus comparison} between these two steps.

\hypertarget{sec11-1}{}\subsection{Candidate surplus edges}

Fix a host satisfying the estimates above. The fine history includes the ordered host labels of discovered vertices and all sample membership decisions made so far. Write \(c'(u,v)\) for its codegree with diagonal set to zero and put
\[
 B=1+\max_{u\ne v} c'(u,v),\qquad v=n^{-1}\sum_u(d_u/D-1)^2 .
\]
We use the accompanying host bounds \(D\asymp r\), \(d_u\asymp D\) uniformly, \(B\le r^\zeta\), \(v\le r^{-1+\zeta}\), with \(\zeta=1/1000\). In particular the degree estimate \(\sum_u(d_u-D)^2\le R^{3+1/20480}\) suffices for the bound on \(v\). For the walk \(P(u,z)=A_{uz}/d_u\) with stationary law \(\pi(z)=d_z/(nD)\), polynomial spectral decay gives a fixed \(s_0\ge2\) such that \(P^s(u,z)=\pi(z)(1+O(r^{-10}))\) for \(s\ge s_0\).

In the lift, first draw the ordinary ER offspring and restart list \(\mathcal F\). We order siblings uniformly and use the order in which vertices join the queue. At an empty queue select a root uniformly among host vertices whose sample membership is still unknown. When processing a parent, draw the prescribed number of children uniformly in order without replacement from its neighbours of unknown membership. Record the remaining such neighbours as outside the sample. These are the conditional rules for a uniform subset with the remaining quota. The reference count cap used in the formal estimate can be removed at TV cost \(o(1)\) by the ER binomial tail bound. Assign arbitrary labels on infeasible histories. Below we restrict to lists with offspring at most \(b_0=\lceil\log^2 r\rceil\), which also costs \(o(1)\).

With probability \(1-o(1)\) the list has at most
\[
 W=\lceil C\sqrt K\log r\rceil \quad\text{active positions},\qquad
 J=\lceil C(\sqrt K\log r+K^2/r)\rceil \quad\text{roots}.          \tag{2}
\]
Indeed, let \(U_i\) be the queue size after step \(i\), \(U_0=0\), and let \(\rho_i={\bf1}_{\{U_{i-1}=0\}}\). The number \(b_i\) of children has conditional binomial law with mean \(\mu_i=(r-i+1-U_{i-1}-\rho_i)p_G\), and \(U_i=U_{i-1}+\rho_i+b_i-1\). The partial sums of \(b_i-\mu_i\) have maximum absolute value at most \(\sqrt K\log r\) with high probability by the martingale maximal inequality, since the sum of conditional variances is \(O(K)\). Also \(\mu_i-1\le O_L(r^{-1/3})-(i-1)p_G\), so the sum of the positive parts is \(O_L(r^{1/3})\). Summing from the last restart gives the bound on \(U_i\). Summing from the start and using \(\sum_{i\le K}|1-\mu_i|=O_L(Kr^{-1/3}+K^2/r+KW/r)\) now bounds \(\sum_i\rho_i\).

For the rest of §§J.1--J.3 fix such a list. At most \(K+W\) vertices have been discovered. For the parent with host label \(x_i\), the number \(m_i\) of fresh neighbours satisfies
\[
 0\le d_{x_i}-m_i\le C B K,\qquad m_i\asymp D                 \tag{3}
\]
over every possible label history. Each earlier neighbour query removes at most \(B\) neighbours by the codegree bound, and there are at most \(K\) separately chosen roots. At least \(n-O(KD)\) host labels have unknown membership. Thus all required choices are feasible.

Index a possible surplus edge by \((i,b,y)\), where \(i\) is the batch, \(b\) is the child rank and \(y\) is an older active position other than the parent. In ordinary ER the indicators of all these distinct pairs are independent Bernoulli(\(p_G\)) given \(\mathcal F\). To see this when indices and counts are random, expose only edges from each processed vertex to its then-undiscovered positions. The surplus pairs use none of these bits, are named by the resulting history and independent order randomization, and never affect later discovery. There are also possible edges between two children in the same batch. They are impossible in the triangle-free host and their reference probability is at most \(p_G\sum_i\binom{b_i}{2}\le C K b_0^2/r=o(1)\). This accounts for all edges within the discovered set. When the later endpoint is discovered, the earlier one is either processed (in which case the edge would already have caused discovery, or is its parent edge), still active, or its batch sibling.

Discard old-queue positions if the processing parent has depth \(<s_0+1\), or its genealogical distance to the other endpoint is at most \(C_*=12(s_0+1)\). The number discarded is at most \[
 r^{o(1)}(J W+K).
\] Indeed each abstract root has only \(r^{o(1)}\) descendants to fixed depth, and every vertex has only \(r^{o(1)}\) vertices within a fixed genealogical distance, by the offspring cap. Per-position probability is at most \(CB/r\) in the conditional lift by (3), and \(O(1/r)\) in ordinary ER. Thus the discarded contribution is \(r^{o(1)}B(K/r+K^{5/2}/r^2)=o(1)\). Only retained positions are used from now on.

\hypertarget{sec11-2}{}\subsection{Approximating one batch at a time}

For each retained position \(e=(i,b,y)\), set \(w_e=c'(x_i,Y)/D\), where \(Y\) is the host label of \(y\). For retained positions the parent and older active labels are known just before the batch. In batch \(i\) a categorical mark selects \(e\) with probability \(w_e\), or selects nothing with the remaining probability. Conditional on the fine past, its total probability of a selection is at most
\[
             \beta=CB b_0 W/r=o(1).                           \tag{4}
\]
Write \(\mathcal M_i\) for the set of actual retained surplus positions in the lift. Couple this set maximally to the categorical mark given the fine past, identifying a selection with the corresponding singleton. To implement this, draw the child labels by their usual rule and then draw the mark from its conditional law in the coupling given \(\mathcal M_i\). Each extra coin is fresh. Include these coins in the fine history from the time they are used. Even given earlier marks, future label choices still use the original kernels. We call these auxiliary categorical marks raw marks.

Counting common neighbours of unknown membership only, let \(v_e=c'_{\rm fresh}(x_i,Y)/m_i\) be the marginal. The total variation cost at this batch is at most a constant times \[
 \sum_e|v_e-w_e|
 +\mathbb E\!\left[|\mathcal M_i|
                  {\bf1}_{\{|\mathcal M_i|\ge2\}}
                         \mid\text{fine past},\mathcal F\right].       \tag{5}
\] This follows by matching masses of the no-mark and singleton states and charging the multi-mark mass. We show that the sum of expectations is \(o(1)\), uniformly in the fixed lists (2).

\textbf{One and three labels.} A single abstract vertex has label marginal at most \(C/n\). For three distinct vertices, two at genealogical distance \(>C_*\) or in different trees, the expected number \(c_3\) of common neighbours of their labels is at most \(CB/r\).

To see both bounds, retain the paths from the marked vertices to their roots. Suppress unmarked vertices with a single child, keeping the roots. The resulting forest has at most three roots, three marks and two branch points. For a segment of length less than \(s_0\) keep every step. On a segment of length at least \(s_0\) keep only the last \(s_0\) steps. For a prescribed label at a retained step, the conditional probability is at most \(2P(u,z)\) from parent \(u\) to child \(z\), by (3) and the offspring cap. At a root it is at most \(2/n\). These bounds also apply when the paths are interleaved. For fixed labels at the ends of the segments, sum out the retained steps in reverse chronological order. At each long segment its last \(s_0\) steps give at most \(2^{s_0}\sup_u P^{s_0}(u,z)\le C/n\), uniformly in the starting label. All other transitions that impose no condition sum to one.

Thus, up to a constant, the joint law is bounded by independent pieces obtained by cutting the long segments, starting each piece uniformly and using independent \(P\)-steps along its branches. Each mark has marginal at most \(C/n\) since \(\pi\) is comparable to uniform. No piece can contain both distant marks, so one piece contains exactly one of the three marks. Set the integrand to zero on label coincidences before applying the bound, since the true labels are distinct. Given distinct labels \(u,v\) for the other two marks, averaging over the single mark now gives at most \(C(D/n)c'(u,v)\le CB/r\).

\textbf{Missing fresh neighbours.} A lost common neighbour of \(x_i,Y\) must be in an earlier processed neighbour row or be a separately forced earlier root. A root of a completed component has no sampled edge to any later component. Its neighbour query either selected a neighbour for that component or excluded it from the sample. In the current component every sampled neighbour of the root was discovered at depth one. The retained parent has depth \(>1\), so a separately forced label does not eliminate a common neighbour here. Every other earlier known positive label was queried in a processed row. Consequently the missing-fresh cost is bounded by the sum of \(c_3(x_i,Y,Z)/m_i\) over prior processed labels \(Z\), over the retained old positions, and over child ranks. The three roles are distinct. The preceding bound gives \[
       O\!\left(b_0 K^2W B/r^2\right)=o(1).                  \tag{6}
\] For the difference of denominators after restoring all common neighbours, (3) gives a relative cost \(C(|g(x_i)|+BK/r)\), \(g(x)=d_x/D-1\). The one-role marginal bounds \(\mathbb E|g(x_i)|\le C\sqrt v\). The sum of this part of (5) is at most \[
             C K b_0 W(B/r)(\sqrt v+BK/r)=o(1).             \tag{7}
\]

\textbf{Multiple marks.} If two older active vertices are hit by the same child, their conditional joint probability is at most \(c_3(x_i,Y_1,Y_2)/m_i\). The retained distance condition on \(x_i,Y_1\) and the three-mark estimate bound the sum over such pairs by \(C K b_0 W^2 B/r^2=o(1)\). If two different child ranks each have at least one mark, the union of all potential hit-neighbours has size at most \(BW\). The two ordered children are drawn without replacement, so the probability is at most \((BW)^2/(m_i)_2\). Summing over ranks and batches costs \(C K b_0^2 B^2W^2/r^2=o(1)\). Indeed, if \(a_j\) counts the marks on child \(j\) and \(m\) counts marked children, then whenever \(\sum_j a_j\ge2\) we have \(\sum_j a_j\le 2\sum_j\binom{a_j}2+2\binom m2\). This bounds the second term in (5). For our choices of \(\gamma,\zeta\), the largest power needed here and in (10)--(11) is \(5\gamma/2+2\zeta-2=-21/2000<0\), before logarithmic factors. A sequential coupling or the union bound for its conditional mismatch costs now replaces the surplus set by the raw set, jointly with the integer list.

\hypertarget{sec11-3}{}\subsection{Conditioning on older marks}

For clarity, the following bounded-hazard inequality has no graph input. Let \(V\) be a random vector of probabilities of the nonempty outcomes with \(\ell^1\)-norm at most \(\beta\). Let \(\mathcal H\) be older information and let \(Z\) be a recent record with a distinguished all-empty value \(0\). Then \[
 \mathbb E\big\|\mathbb E[V\mid\mathcal H,Z]
                     -\mathbb E[V\mid\mathcal H]\big\|_1
                  \le 4\beta\,\Pr(Z\ne0).                    \tag{8}
\] Given \(\mathcal H\), write the old mean as the mixture of its conditional means under \(Z=0\) and \(Z\ne0\). The first case contributes at most \(2\beta\Pr(Z\ne0\mid\mathcal H)\) including its own probability. The second case costs at most the same by the bound on the norm. Integrate. The probability vector augmented by its no-mark mass has TV bounded by the \(\ell^1\)-difference of its nonzero masses.

Fix a retained \(e=(i,b,y)\). If the parent is at depth \(d\), the older active \(y\) has depth \(d\) or \(d+1\). Their two ancestors at depth \(d-s_0\) are distinct, and were both known at the end of processing depth \(d-s_0-1\). The distance exclusion ensures that the private paths from these ancestors to the two endpoints are disjoint. Conditional on the full fine history at that generation cut, couple just these two paths to separate ordinary \(P\)-walks from the known ancestors. Each selected child rank costs \(O((BK+b_0)/D)\) in TV. Equation (3) accounts for lost neighbours and at most \(b_0\) earlier sibling choices are additionally forbidden. The true interleaved sampling proceeds unchanged. At each selected walk step, an ideal step of the indicated \(P\) law is drawn by maximal coupling if the current labels agree and drawn from its \(P\) law otherwise. Given the earlier ideal path steps and fine history, it still has that \(P\) law. Since all retained step schedules are fixed by \(\mathcal F\), their joint ideal law given the generation cut is that of two independent walk paths. There are at most \(2s_0+1\) steps. Therefore uniformly over that fine cut the conditional expected raw rate is \[
 p_G+O\!\left(\frac{\sqrt v+B^2K/r+B r^{-10}+1/r}{r}\right).
                                                                  \tag{9}
\] In fact the walk endpoint expectation of \(c'\) is \(\mathbb E_{\pi\otimes\pi}c'+O(B r^{-10})\). Replacing \(\pi\) by uniform costs \(O(\sqrt v)\) since \(\pi\le C/n\), the row sums of \(c'\) are \(O(n)\), and \(\sum_x|\pi(x)-1/n|\le\sqrt v\). The uniform expectation equals \(D^2/n+O(v+1/r)\) by summing \(\sum_x d_x(d_x-1)\). The path coupling change is bounded by \(O(B^2K/r)\) in the codegree before division by \(D\). This use of the variance avoids needing a fast supremum bound for \(g\).

Put \(h=\lceil(s_0+5)W\rceil\), and let \(\mathcal H_i\) be the marks through time \(i-h-1\), interpreted as empty for negative indices. Each abstract generation has at most \(W\) positions (at the generation transition they are all simultaneously queued). Thus \(\mathcal H_i\) is measurable at the fine generation cut for any retained candidate in batch \(i\). Roots of completed older components do not change this. Apply the tower property in (9) and sum over at most \(K b_0 W\) candidates. The error relative to the deterministic categorical probabilities \(p_G\) per position is \[
           O\!\left(\frac{K b_0 W}{r}
               (\sqrt v+B^2K/r+B r^{-10}+1/r)\right)=o(1).   \tag{10}
\] To replace conditioning on \(\mathcal H_i\) by conditioning on \textbf{all} previous marks, take \(V=(w_e)_e\) and use (8) with \(Z\) the recent mark record. Each recent batch has nonzero probability at most \(\beta\), so summing (8) over \(i\) costs at most \[
                      4Kh\beta^2
          \le r^{o(1)}O(B^2 K^{5/2}/r^2)=o(1).              \tag{11}
\]
The estimate averages over the actual histories of raw marks. Telescoping the conditional kernels, using the actual past up to each replacement and the independent categorical kernels afterwards, bounds the TV distance of the complete mark sequences by the sum of (10) and (11).

Finally the deterministic categorical product at the retained positions differs from the ordinary independent Bernoulli product by at most \(C K (b_0 W p_G)^2=o(1)\), by the per-batch probability of two or more independent successes and the corresponding singleton mass adjustment. Together with the bounds on discarded positions and (5), this gives \(o(1)\) in TV for all surplus positions conditional on any good list in the lift. Integrate over \(\mathcal F\), discard the exceptional lists, and apply the integer exploration comparison to the joint history. The joint laws of the counts and all revealed surplus positions through step \(K\) in the host and ordinary ER now differ by \(o(1)\) in TV.

\hypertarget{sec11-4}{}\subsection{Reconstruction at an empty queue}

Stopping at \(\tau\) and returning a common failure symbol if there is no such time is a deterministic projection of this record. In ordinary ER the queue empties in \([t_0,K]\) with high probability. Otherwise there is no restart after \(t_0\), and the estimates proving (2) give
\[
 U_K\le W+2\sqrt K\log r+O_L(Kr^{-1/3})
                     -p_G\sum_{i=t_0+1}^{K}(i-1)<0
\]
for large \(r\), since \(K^2/r\gg\sqrt K\log r+Kr^{-1/3}\). This contradiction proves the claim. The prefix comparison transfers success to the host. At a successful stop the record gives every edge of the processed components, and no edge crosses to the unseen positions. A triangle in this recorded graph is impossible in the host. By the same prefix comparison it occurs with probability \(o(1)\) in ordinary ER.

Under ordinary ER no edge between two unseen vertices has been queried at the stop. Even given the full stopped history and the names of the processed vertices, the remaining induced graph has law \(G(r-\tau,p_G)\) in any independently chosen order. Uniformly for \(\tau\le K=o(r)\),
\[
 \Pr(G(r-\tau,p_G)\text{ is triangle-free})
                       =e^{-1/6}+o(1),                       \tag{12}
\]
by the product-measure estimate for no triangles in §\ref{masked}.1. The same estimate holds for the entire graph. Thus on successful records free of triangles, conditioning the entire graph to be triangle-free multiplies the record probability by the ratio of (12) to the full conditioning probability, uniformly \(1+o(1)\). The remaining records have total probability \(o(1)\) both before and after conditioning. Consequently the stopped record changes by \(o(1)\) in TV, and on success the conditional remaining graph has law \(\tf(r-\tau,p_G)\).

On the host side, condition on the full history of the exploration at the stop. All actual surplus edges are determined by the selected host labels and the host itself. The auxiliary raw marks are no longer needed. By the conditional remainder estimate, replacing the remaining adjacency by \(\tf(r-\tau,p_G)\) costs \(o(1)\) in TV on average. We may now forget the hidden labels. Applying this common remaining-graph kernel to the two stopped records cannot increase their TV distance. Finally, assign the sample names by a common uniform permutation of \([r]\), independent of the exploration. This \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/CriticalQueryActualLateFinalTVInterface.lean}{reconstruction} gives (1), since the failure probability is \(o(1)\).

\hypertarget{part12}{}\section{Survival of a growing book}\label{part12}

We give a relative lower bound for the probability of seeing one prescribed \(K_{2,k}\) for \(k=O(\log n/\log\log n)\). The bound is averaged over the prefix, with a common event of probability tending to one. Part~\go{14}{L} gives the upper bound for a union of two such graphs.

\hypertarget{sec12-1}{}\subsection{Counting books at the cut}

At the cut \(H\), write \(p\sim n^{-1/2+\theta}\), \(D=np^2\), and \(q=(1+2D)^{-1/2}\), taking \(\theta>0\) sufficiently small and fixed. On the common label-invariant good event \(\mathcal G\) for the cut, with probability \(1-o(1)\), use the following estimates.
\begin{itemize}
\item \(\operatorname{codeg}_H(x,y)=D(1+O(n^{-c}))\) uniformly.
\item \(q_e(1)=(1+O(n^{-c'}))q\) uniformly for the independent-occurrence single-edge tests. Each first-level candidate's success probability \(I_{e,T}(1)\) is \(O(\log D/D)\), and the off-path two-focus estimates of the independent recursion hold.
\item the stopped small-support spread \(\Pr(J\subset H,\mathcal G)\le (p\exp(o(1)))^{e(J)}\) uniformly for deterministic positive patterns \(J\) on \(O(\log^2 n)\) labels.
\end{itemize}

See §§\ref{spread}--\ref{technical2} for these estimates and the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/lean/lean-4.19.0/Sources/BookJointSurvivalPhysicalBFLMaximum.lean}{common stopping event} in the formal argument. We may intersect \(\mathcal G\) with any further label-invariant event from the \textbf{past of the same cut} of probability \(1-o(1)\). All positive spread upper bounds persist and the lower book count is pointwise on that event. The continuation clocks are fresh conditional on the full prefix, so conditioning on such an event does not change their conditional law. The numerical exponents \(c,c'>0\) are fixed after choosing \(\theta\). The path-count constant below is absolute for the one- and two-tip seeds. Choose \(\theta\) after that constant and before \(n\to\infty\).

A prefix book is an anchor pair \(A\) and a \(k\)-set \(S\) of its common neighbours in \(H\). On \(\mathcal G\), their total is uniformly \[
        |\mathcal B(H)|=(1+o(1))\,\mathcal N_H,\qquad
        \mathcal N_H=\binom n2\,D^k/k!.                       \tag{1}
\] This uses the uniform codegree error and \(k^2/D=o(1)\). Let \(\mathcal B^\circ(H)\) retain books with no additional edge among the \(k+2\) book labels. The expected discarded count on \(\mathcal G\) is \(O(k^2p)\mathcal N_H=o(\mathcal N_H)\). For an anchor chord, choose it and one marked tip: the three-edge triangle costs \(O(n^3p^3)\) by prefix spread, and complete \(k-1\) more tips from that anchor pair, at most \((1+o(1))D^{k-1}/(k-1)!\) ways. For a tip chord choose the two marked tips plus the anchors: the five-edge pattern costs \(O(n^4p^5)\), and complete \(k-2\) tips. Both are upper counts over unordered books with only harmless constant factors from orientations. A missing cut is outside \(\mathcal G\) and does not contribute to the lower bound.

\hypertarget{sec12-2}{}\subsection{Conditioning on all roots surviving}

Given \(H\) and one fixed prefix book, run an independent-occurrence test for each of its \(2k\) root edges, with distinct occurrence arrays even where labels are shared. In this section a positive root means its edge survives in that ideal test. Denote by \(\mathcal A\) the event that all its root answers are positive. Then \[
    \Pr_{\rm ind}(\mathcal A\mid H)
          =\prod_{e\in E(A,S)}q_e(1)=(1+o(1))q^{2k}          \tag{2}
\] uniformly on \(\mathcal G\).

The conditioning in the next argument does not divide by the right side of (2). For each root \(e\), its first-level candidate blocks consist of the candidate's uniform clock and the independent occurrence subtree at that candidate. These blocks are independent conditional on \(H\), across candidates of that root and across roots. The root is positive exactly if every first-level block fails to delete it. Hypothetically evaluate each block at its own clock regardless of earlier siblings at the root. This evaluates exactly the branches used on the positive event. Thus under \(\mathcal A\) these hypothetical blocks are still independent, each restricted only to its own failure event of probability \(1-I_{e,T}(1)\).

In particular a specified path or two specified paths that use at most two first-level blocks, and whose descendant visitation requirements are evaluated inside those chosen blocks, have probability under \(\mathcal A\) at most \[
          \prod_{\text{used }(e,T)}
                      (1-I_{e,T}(1))^{-1}
                    \le 1+O(\log D/D)                       \tag{3}
\] times their unconditional hypothetical-block probability. This is an upper bound on necessary path events. It need not condition on a path being reached or on a particular successful/failed child result later visited. It gives no analogous inequality when conditioning on positivity of \emph{the shared-array} roots.

The actual book test reads each real triangle clock with a single shared priority. Couple it with the independent-occurrence arrays by assigning a real type its priority at its first occurrence read and stopping the comparison before any repeat of that type at a new occurrence coordinate. Deferred decisions give the true priority law until the stop. Draw all other real types independently and complete the test on the resulting real array. On no repeat, the outcomes agree, including when candidate lists are read eagerly. Thus if \(\mathcal C\) denotes a repeated real type among the ideal book's complete read sets, then \[
 \Pr(E(A,S)\subset G_*\mid H)
     \ \ge\ \Pr_{\rm ind}(\mathcal A\mid H)
               [1-\Pr_{\rm ind}(\mathcal C\mid\mathcal A,H)] .
                                                               \tag{4}
\] This coupling can be made separately for each book, since we use (4) only to bound its conditional expectation.

\hypertarget{sec12-3}{}\subsection{Repeats under the conditioned law}

A repeat involves one or two of the book's root arrays. For that one-/two-root sublist, retain its roots and the full two-edge support from the anchor pair to each tip of those roots. Its seed is a one-tip path or a two-tip \(K_{2,2}\), with \(m\in\{1,2\}\) tips, \(v=m+2\) labels and \(r_0=2m\) seed edges. There are only finitely many choices of distinct queried root edges inside one seed. All seed labels are enrolled initially, and allow every other adjacency between them as an initial defect. An ordinary birth introduces a fresh third label of a visited triangle and its two edges to the pivot endpoints. Any other edge to an already enrolled label is a defect.

With no defect, the ordinary edge-resource/birth-triangle incidence graph is a forest with one seed resource per tree, even when distinct seed resources share initial \emph{vertex} labels. A parent-omitting recursive search stays in its own resource tree. There is no repeated invocation of an old type. Also, if two different focus resources list the same type eagerly, their union enrolls all three labels. That triangle would have to be an ordinary birth type connecting these resources. In a forest it cannot be listed again after traversal because the child omits its parent, nor can distinct trees both list it. The same focus resource is not returned to by the forest recursion. Initial seed triangles, if present with another edge, are already defects. Hence it suffices to charge a first defect of the one-/two-root sublist, with the shorter seed, or a long path. Other book roots and their occurrence arrays can be ignored: they are independent of this sublist given \(H,\mathcal A\), and none of their history determines how the sublist scans. Using the shorter seed does not remove any actual edge of \(H\).

We use the required bound for each such seed and queried sublist, summed over injective labels \(\phi\): \[
 {\sum_\phi}\ \mathbb E\left[
       1_{\mathcal G}1_{\{\phi(F)\subset H\}}
       \Pr_{\rm ind}(\text{charged defect or long path}
                   \mid \text{sublist positive},H)\right]
         \ \le\ C n^v p^{r_0+1} D^{C_0}.                    \tag{5}
\] Here \(C,C_0\) depend only on the fixed seed/list, not on \(k,\theta\). We prove the bound by counting witnesses in the independent recursion under the conditioned law.

Stop on the first defect, or first invoked path of length \(\lceil\log^2 n\rceil\) if earlier. On a noninitial first-defect witness keep the ordinary birth-ancestry path to the newly enrolled endpoint and the ordinary birth-ancestry path to the other endpoint of a chosen extra edge (the latter path can be empty when that endpoint is a seed label). They are in the ordinary root forests, share at most a common stem, and include the final birth. All required labels are distinct except the explicit shared stem and seed intersections. Thus with \(j\) distinct nonseed births the witness needs \(r_0+2j+1\) distinct edges. For the long-path alternative retain one path without the extra edge and have \(j\ge\lceil\log^2 n\rceil\). An initial defect has \(j=0\). The abstract shape with at most two paths, marked endpoints and one fork has at most \(C^j(j+1)^C\) encodings (each step chooses a focus role and the shared stem and arm lengths are identified). A witness uses at most two selected first-level blocks.

Fix labels and all selected occurrence priorities. In a path interior, necessary prior failures of off-path candidates at the two focus edges give a factor at most \(2(1+2Du)^{-1}\) at next child priority \(u\). Selected candidate factors omitted from that product are bounded below by \(1-O(\log D/D)\). Off-path prospective branches are disjoint independent occurrence subtrees. At a fork charge the two monotone arms by sacrificing a bounded number of factors (loss at most a fixed power of \(D\)), as in the independent-occurrence path estimate of \cite[§6.2, Lemma 6.2]{OAI}. In particular drop all root-level competitor factors: this is the hypothetical selected-block event of (3). The decreasing selected priority order on each path segment integrates to at most \[
       D^C(C\mu_D)^j/j!,
            \qquad \mu_D=\int_0^1 \frac{du}{1+2Du}
                         =\frac{\log(1+2D)}{2D}.
\] One can equivalently use the separate factorials for the at most three ordered chains and absorb their multinomial factor into \(C^j\). By (3), the same upper bound times \(1+O(\log D/D)\) applies under sublist positivity. It is not necessary to impose the stopping event when computing these hypothetical path probabilities. Retaining its distinct ordinary labels in the geometric count and retaining necessary path events only enlarges the bound.

Multiply by the prefix-spread bound for the \(v+j\) distinct labels and count at most \(n^{v+j}\) labelled realizations. Since \(D=np^2\), the sum after factoring out \(n^v p^{r_0+1}\) is a fixed power of \(D\) times \(\sum_{j\ge0}(j+1)^C(CD\mu_D)^j/j!=D^{O(1)}\). Only logarithmic path lengths up to a fixed multiple of \(\log^2 n\) are used in prefix spread. In the long alternative replace \(p^{r_0+1}\) by \(p^{r_0}\), but the same exponential-series tail starting at \(\log^2 n\) is superpolynomially small, so absorbs the lost \(p\). This proves (5).

\hypertarget{sec12-4}{}\subsection{Completing the remaining tips}

For fixed \(H\) on \(\mathcal G\), a labelled one-/two-tip support with its anchors fixed can be completed to the remaining \(k-m\) tips in at most \[
        \binom{D(1+O(n^{-c}))}{k-m}
                   \le (1+o(1))D^{k-m}/(k-m)!
\] ways. Interpret the top of the binomial as its integer upper rounding. This is an upper count even if the completion overlaps the witness's extra labels, again requiring no conditioning on a rare prescribed growing prefix book. Union bound a repeated type by the relevant one-/two-root sublists, sum (5), and complete the other tips. The constant number of possible queries of the same support is accounted for in (5). After absorbing fixed orientation factors and using \(n^m p^{2m}=D^m\), this gives \[
 \mathbb E\!\left[1_{\mathcal G}
       \sum_{(A,S)\in\mathcal B^\circ(H)}
            \Pr_{\rm ind}(\mathcal C\mid\mathcal A,H)\right]
       \le O(k^2pD^{C_0})\mathcal N_H=o(\mathcal N_H),         \tag{6}
\] with \(C_0\) enlarged to cover both seed sizes. Choose fixed \(\theta\) small enough that \(pD^{C_0}\le n^{-c_1}\) for a fixed \(c_1>0\). No shape of order \(k\) was submitted to the relative prefix-spread hypothesis. The large book population and the extra-tip completion use only the uniform pair codegree.

Let \(X=\sum_{|A|=2}\binom{c_{G_*}(A)}{k}\). Equations (1)--(6), and Markov's inequality separately for the removed book count and (6), yield \[
 \mathbb E[X\mid H]\ \ge (1-o_{\mathbb P}(1))\,
                 \binom n2\frac{(Dq^2)^k}{k!}
         =(1-o_{\mathbb P}(1)) \binom n2\frac{(1/2)^k}{k!}.
                                                               \tag{7}
\] The last equality uses \(k/D=o(1)\). Integrating the lower bound restricted to \(\mathcal G\) gives also \(\mathbb E[1_{\mathcal G}X]\ge(1-o(1))\binom n2(1/2)^k/k!\). Alternatively this follows directly from the expectation versions (1) and (6). By exchangeability, for any one labelled book this proves the annealed lower bound on the \emph{same good event}: \[
 \Pr\big(K_{2,k}\subset G_*,\mathcal G\big)
                    \ge(1-o(1))(2n)^{-k}.                   \tag{8}
\] This is an average over prefixes. We do not require relative control conditional on each prefix containing the specified book.
\clearpage\hypertarget{part14}{}\section{Simultaneous survival of two books}\label{part14}

\hypertarget{sec14-1}{}\subsection{A uniform upper bound}

Write \(p_*=(2n)^{-1/2}\). Fix constants \(C_0<\infty\) and \(a<\infty\). Let \(F\) be any prescribed labelled, triangle-free simple graph with at most \(C_0\log n\) nonisolated labels and edges and such that \[
   |E(F[U])|\le a|U|\qquad\text{for every subset of its labels }U.      \tag{1}
\] There is one actual good-prefix event \(\mathcal G\), independent of \(F\), of probability \(1-o(1)\), such that uniformly, \[
    \mathbb P(\mathcal G,\ F\subseteq G_*)\le (1+o(1))p_*^{|E(F)|}.    \tag{2}
\] A prescribed \(F\) containing a triangle has left side exactly zero. Isolated seed labels can be removed, as they do not affect the event.

For two logarithmic books take the union of their \textbf{distinct} positive spokes. On any subset \(U\) each book has at most \(2|U|\) edges, so (1) holds for the union with \(a=4\). This gives the stated upper bound both for two vertex-disjoint books and for every overlap, including equal books, equal roots, roots acting as tips in the other book, and two originally disjoint pairs of roots with crossed tips. The exponent is the actual number \(4k-|E(F_1)\cap E(F_2)|\) for two \(k\)-tip books. Part~\go{12}{K} gives the matching lower bound for a single book.

Use the same label-invariant event \(\mathcal G\) and the same small cut exponent as in \go{12}{K}. Choose the exponent after the fixed sparsity constant \(a\). No event depends on the union or its embedding.

\hypertarget{sec14-2}{}\subsection{Suppressing triangles with two required edges}

At the true accepted-step cut \(H\), put \(p=n^{-1/2+\epsilon+o(1)}\), \(h=np^2\), \(Q(t)=(1+2ht)^{-1/2}\), \(q_0=Q(1)\). The high-probability actual prefix is unchanged. Conditional on \(H\), use its usual independent uniform priorities, the same in both continuations. In the comparison list omit \[
   \mathcal D(F,H)=\{T\in \mathcal T(H): |E(T)\cap E(F)|\ge2\}.
                                                                    \tag{3}
\] This is a deterministic list given \(F,H\), not a condition on the random clocks. The number of disabled types is at most \(\sum_x\binom{d_F(x)}2\le 2|E(F)|^2=O(\log^2n)\). On the real event \(F\subseteq G_*\), no member of (3) is accepted. Removing altogether any collection of unaccepted types leaves the accepted trajectory unchanged, by induction in the priority order. Thus the real positive event is included pathwise in the modified positive event. No monotonicity is asserted off real success. In particular a mixed face with two planted spokes from different books is omitted even when it was not an original page of either book.

\hypertarget{sec14-3}{}\subsection{Stability after suppressing triangles}

The disabled comparison is only a perturbation of the triangle list, not of the prefix edge set or its spread law. For each resource it deletes at most \(d_0=O(\log^2n)\) incident types. The normalized linear operator \(C\) in the independent equation has perturbation with maximum row norm at most \(2d_0/h\). The unmodified bound is \(\sup_{s\le S}\|e^{-sC}\|_{\infty\to\infty}\le P\) for \(S=\frac12\log(1+2h)\), \(P=\operatorname{polylog}(n)\), on the common prefix event. Duhamel bounds the modified semigroup by \(P\exp(2PSd_0/h)=O(P)\). The normalized initial forcing changes by at most \(d_0/h\). The same incidence contraction as in \subgo{5}{2}{D.2} applies with these two changes: the incidence sums retain bounded normalized row norm and the removed incidences are absent from both the root and directed equations. It gives \(Q(t)(1+O(n^{-c}))\) for the private survival profiles uniformly through \(t\le1\), including profiles with the parent omitted, and maximum private candidate hit \(O(\log n/h)\), for a fixed \(c>0\). The two-edge time envelope \(C Q(t)^2\) and the cost of omitting a polylogarithmic number of further core candidates are therefore unchanged. The absolute cap \(O(h)\) on entries in any candidate list remains valid directly from the unmodified prefix, regardless of (3).

\hypertarget{sec14-4}{}\subsection{Counting contacts between the trees}

Enroll all the resource seeds \(E(F)\) at once, assigning one root/colour to each \textbf{distinct} edge, even if it appeared in both books. A geometric initial label has one enrollment and may be shared by many root resources without joining their ordinary incidence trees. An ordinary birth creates a new label with its two older neighbours and joins its two child resources to its unique pivot. Extra host edges are still registered, whether or not they belong to a disabled triangle. Disabled types never enter an enabled scanner list.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  An enabled exceptional face must use an extra. Indeed a fully ordinary face on initial labels would be a planted triangle. If its latest label is noninitial and its other two adjacencies are ordinary, they are exactly the two backwards ordinary edges from that vertex's birth. Consequently the face was its ordinary birth type.
\item
  For a face with only one extra \(g=xy\), if the three labels were initial, its other two edges are in \(F\), and (3) has omitted it. Otherwise, if the other label \(z\) is newer than both endpoints, its two older ordinary edges are \(zx,zy\). It was born on pivot \(g\), possibly itself an extra resource, and the face is ordinary. In all remaining cases the later endpoint of \(g\) is noninitial and \(z\) is one of its two earlier ordinary neighbours. This gives at most two enabled exceptional faces per \(g\), independent of any planted codegree. These cases exhaust the total enrollment order once initial labels are treated together.
\item
  If \(j\) extra edges are enrolled, any ordinary edge in a face with at least two extra edges has both endpoints in the set \(W\) of their at most \(2j\) endpoints. By (1), the old seed edges among \(W\) number at most \(a |W\cap V(F)|\). Later labels among \(W\) contribute at most two backward ordinary edges each. Thus there are \(O_a(j)\) such ordinary resources over all those faces. An all-extra face contributes zero ordinary resources. The number of eligible exceptional faces may be quadratic but the ordinary contacts are linear.
\end{enumerate}

The fixed-degree restriction of the forest argument was used in precisely the initial case of item 2 and the sparsity input of item 3. The replacement above preserves both bounds. Mark the \(O_a(j)\) contacted ordinary resources and the first birth loci of noninitial extra endpoints. Initial endpoints, including all common hubs, need no witness. The union of selected ancestry inside any ordinary tree has its segment ends among these marks and the touched seeds. Hence it splits into \(O_a(j)\) chains and touches at most \(C_a j\) seed \textbf{resource} trees. Additional ordinary side-connection cuts still merge distinct parts of a forest, and need only \(O_a(j)\) further cuts. Eager listings cause no extra case: a repeated type on two distinct focuses has all its labels enrolled. If it is not their ordinary connecting type, it is one of the eligible exceptional faces just included. An omitted face is never read.

For each conforming true transcript, retain one raw-time direction per physical ordered chain, and the completed outside preceding failures from the two-edge tests. The ordinary-incidence forest and the fact that all eligible exceptional contacts were included give no shared off-core types between the retained completed checks or unaffected roots. As in the coupling in \subgo{12}{2}{K.2}, make distinct outside reads independent private occurrences and drop the no-repeat restriction for an upper bound. This supplies the independent product of the necessary \(CQ(s)^2\) factors at the selected chain times and \([q_0(1+O(n^{-c}))]^{(r-C_a j)_+}\) from the untouched full root queries, where \(r=|E(F)|\). The \(O_a(j^2+j)\) core omissions at a focus use the private hit estimate of §L.3. No successful clock has been conditioned on a completed true transcript. In particular the same counting argument here depends on the number of extra edges, not on the number of initial geometric vertices shared by two books.

\hypertarget{sec14-5}{}\subsection{Summing the error probabilities}

For clarity, the timed skeleton count after the geometric substitution is as follows. With \(m\) ordinary births, \(j\ge1\) extras and \(O_a(j)\) ordered chains, count shapes by \(C^m(r+m+j)^{C_a j}\) (initial seed choices and all marked contact/birth positions are endpoint references), and sum over embeddings using the stopped prefix spread for the \(r+j+2m\) specified edges. After summing the labels this is \(p^{r+j}h^{m+O_a(j)}\), up to the standard per-edge spread factor absorbed in the shape and polylogarithmic terms. The ordered time simplex has weight at most \[
   h^{C_a j}(C(j+1)a_h)^m/m!,\qquad
          a_h=\int_0^1 Q(s)^2\,ds=O(\log h/h).
\] The \(O_a(j)\) cut losses were included in the front power of \(h\). Summing \(m\) proves the same completed contribution bound \[
   p^{r+j}h^{C_a j}(\log n)^{C_a j}
      [q_0(1+O(n^{-c}))]^{(r-C_a j)_+}.                         \tag{4}
\] The first-\((r+1)\)-extra stopped branch has the analogous bound without root charges, retaining the convention of stopping before evaluating an overshooting birth. Choose real raw depth \(D=\lceil n^\theta\rceil\) with \(0<\theta<1/2\), \(\epsilon\ll\theta\). A raw path of depth at least \(D\) has conditional probability, summed over roots, at most \(r(Ch)^D/D!=o(q_0^r)\) on the prefix event. All counted cut supports have size \(O(rD+r)\), within the stopped spread domain. The raw cutoff is an error event for the comparisons, not a fabricated negative answer.

At zero extras one retains the full product of all \(r\) private survival profiles by the same first-read upper argument, and uses sharp stopped prefix spread \(p^r(1+o(1))\) for the bare \(O(\log n)\) positive edges. Normalize all positive-extra branches by \(p^r q_0^r\). The cost of missing root charges is at most \(h^{C_a j}\), including the capped branch. Take \(\epsilon>0\) fixed sufficiently small that \(p h^{C_a}(\log n)^{C_a}\to0\) with the enlarged exponent. Then the total relative positive-extra loss is \(o(1)\). Finally \(pq_0=p_*(1+O(1/h))\) and \(r=O(\log n)\). This proves (2) with one common event and finishes the two-book upper. No step uses a lower comparison for disabled pages or an unconditioned rare-event estimate for failure of \(\mathcal G\).
\clearpage\hypertarget{part13}{}\section{The overlap count for the maximum codegree}\label{part13}

The last step is a counting lemma. We state it for a general graph law to isolate the precision needed when books overlap. To apply it, use the leave on \(\mathcal G\) and the empty graph on \(\mathcal G^c\).

Let \(0<\varepsilon<2\) be fixed, put \[
      k=\left\lfloor(2-\varepsilon)
                      \frac{\log n}{\log\log n}\right\rfloor,
      \qquad p\sim c/\sqrt n,\quad 0<c<\infty,
\] and let \(G\) be a random graph on \([n]\). A \textbf{book} \((A,S)\) consists of an unordered anchor pair \(A\) and an unordered \(k\)-set \(S\) disjoint from \(A\). It is present if every edge from \(A\) to \(S\) is present. There is no requirement to list \emph{all} common neighbours. For the triangle-free terminal graph \(p\) would be \((2n)^{-1/2}\). Let \(I_{A,S}\) be the presence indicator and \(X=\sum I_{A,S}=\sum_{|A|=2}\binom{c_G(A)}k\).

Assume the following bounds, uniformly in the fixed indicated books.
\begin{enumerate}
\item \textbf{Single book:} \(\mathbb P(I_{A,S}=1)\ge(1-o(1))p^{2k}\).
\item \textbf{Vertex-disjoint books:} \(\mathbb P(I_{A,S}=I_{B,T}=1)\le(1+o(1))p^{4k}\).
\item \textbf{Books sharing vertices:} \(\mathbb P(I_{A,S}=I_{B,T}=1)\le L_n p^{4k-e_\cap}\) where \(e_\cap\) counts shared required edges, and \(L_n=n^{o(1)}\). More generally any \(L_n\le n^\delta\) with fixed \(\delta<\min(\varepsilon,1)\) suffices.
\end{enumerate}

Then \(\mathbb P(\max_A c_G(A)\ge k)\to1\). Hypothesis 2 needs its relative \(1+o(1)\). Replacing it by the coarse bound \(n^{o(1)}\) only for that dominant class does not give this conclusion by the argument. One may instead compare the disjoint two-book probability directly to \(1+o(1)\) times the square of the true single-book probability, if that probability has a lower bound with enough slack for the overlap terms.

\hypertarget{sec13-1}{}\subsection{Shared vertices in both roles}

Set \[
  M=\binom n2\binom{n-2}k,\qquad \mu=M p^{2k}
     =\frac{n^2}{2}\frac{(np^2)^k}{k!}(1+o(1))
     =n^{\varepsilon+o(1)} .
\] Thus \(\mathbb EX\ge(1-o(1))\mu\). View an ordered pair of books as two independent uniform choices from the \(M\) formal books when doing the deterministic count. For first \((A,S)\) and second \((B,T)\), put \[
 t=|A\cap B|,\qquad u=|(A\setminus B)\cap T|,\qquad
 v=|(B\setminus A)\cap S|,\qquad \ell=|S\cap T|.
\] The shared vertex count is \(t+u+v+\ell\), and the shared required edge count is exactly \[
                             e_\cap=t\ell+uv .                 \tag{1}
\] An edge common to both books either has the same anchor/leaf orientation (both its anchor and its leaf are shared in those roles) or the two roles reverse (its endpoints are anchors of opposite books and leaves of the other book). These cases are disjoint and exhaust all required-edge intersections. In particular, even with disjoint anchor pairs, reverse-role edges may be shared. No triangle-freeness restriction is needed for this upper count. Configurations impossible in a particular model simply have zero probability.

\hypertarget{sec13-2}{}\subsection{Distinct anchor pairs}

Fix \((A,S)\). When \(t=0\) or \(1\), the probability that a uniform second anchor pair has prescribed \(t,v\) is at most \(C n^{-t-v} k^v\): choose its \(t\) members of \(A\), \(v\) members of \(S\), and its other \(2-t-v\) members outside both sets. Given that anchor pair, an upper bound for the exact class \((u,\ell)\) is \[
 \binom{2-t}{u}\binom{k-v}{\ell}
             \frac{(k)_{u+\ell}}{(n-2)_{u+\ell}}
       \le C (Ck/n)^u(Ck^2/n)^\ell/\ell!.
\] For the first inequality require some specified \(u\) and \(\ell\) distinct labels in a uniform \(T\) and union over choices. Ignoring additional exclusions only enlarges the probability. Here \((a)_j\) denotes the falling factorial. Impossible classes may be set to zero.

Multiplying by \(p^{-e_\cap}\) from (1) bounds the contribution of that class relative to two independent book weights by \[
    C n^{-t} k^{u+v} n^{-u-v+uv/2}
             \frac{(C k^2 n^{-1+t/2})^\ell}{\ell!}.           \tag{2}
\] The constants are independent of \(k\). The fixed powers of \(p\) in reverse roles and the \(t\ell\) factors are included in \(C\) and the geometric base. For \(t=0\), any class with \(u+v>0\) pays at least \(1/n\) since \(u,v\in\{0,1,2\}\) and \(u+v-uv/2\ge1\). The remaining overlapping classes with \(t=u=v=0,\ \ell\ge1\) have total \(O(k^2/n)\). Thus all overlapping classes with \(t=0\) sum to \(O(k^4/n)\) in (2). For \(t=1\) we have \(u,v\le1\). The whole class sums to \(O(1/n)\) because the \(\ell\)-factor sums to \(1+O(k^2/\sqrt n)\) and the nonzero reverse-role terms are smaller. This handles both a shared anchor endpoint and overlapping common-neighbour sets without using any rare-event conditioning.

\hypertarget{sec13-3}{}\subsection{Identical anchor pairs}

Now \(t=2,\ u=v=0\), so \(e_\cap=2\ell\). The second anchor equals the first with probability \(1/\binom n2\). Write \(N=n-2\) and \(\lambda=Np^2\), bounded above and below by positive constants. Conditional on equal anchors, \(\ell\) is hypergeometric: \[
       {\mathbb P}(|S\cap T|=\ell)
          =\frac{\binom{k}{\ell}\binom{N-k}{k-\ell}}{\binom Nk}.
\] Uniformly for \(0\le\ell\le k\), this probability times \(p^{-2\ell}\) is at most \[
  (1+O(k^2/N))\binom{k}{\ell}(k)_\ell\,\lambda^{-\ell}.
\] Indeed compare \((N-k)_{k-\ell}\) and \((N)_k\) to their respective powers of \(N\), using \(k^2/N=o(1)\). Put \(\ell=k-j\). The last expression is the identical-book contribution \(k!\lambda^{-k}\) times \(\binom{k}{j}\lambda^j/j!\), up to that uniform relative factor. Therefore the total same-anchor weight divided by \(M^2p^{4k}\) in the second moment with overlap multiplier one is at most \[
  \frac{1+O(k^2/N)}{\binom n2}k!\lambda^{-k}
    \sum_{j=0}^k\binom{k}{j}\frac{\lambda^j}{j!}
  \le \frac{1+o(1)}{\mu}\exp(2\sqrt{\lambda k}).               \tag{3}
\] The summation bound follows from the diagonal terms of \((\sum_{j\ge0}(\sqrt{\lambda k})^j/j!)^2\). This is subpolynomial overhead even though a high-codegree pair can create many certificates. In particular no separate bound on the maximum number of books at a single anchor is needed. The case \(j=0\) includes the same exact book.

\hypertarget{sec13-4}{}\subsection{The second moment bound}

The completely vertex-disjoint contribution to \(\mathbb EX^2\) is at most \((1+o(1))\mu^2\) by assumption 2 and the trivial count \(M^2\). By (2)--(3), the other contributions divided by \(\mu^2\) are at most \[
           L_n\left[O(k^4/n)+
                     \mu^{-1}\exp(O(\sqrt k))\right]=o(1).
\] Thus Cauchy--Schwarz gives \(\Pr(X>0)\ge(\mathbb EX)^2/\mathbb EX^2\to1\). Presence of a book is exactly the desired lower threshold for the maximum codegree.

For the leave, \go{12}{K} (8) supplies assumption 1. Applying \go{14}{L} (2) to the union supplies assumptions 2 and 3 with \(L_n=1+o(1)\). Both estimates hold on the same event. This completes the lower half of Theorem~\ref{th:max}.
\section{Further comparisons}\label{more}
\lead{An equivalent way to read the four-cycle statistic.}
Let \(B=A-q(J-I)\), where \(J\) is the all-ones matrix, \(D=2M/n\), and \(V=n^{-1}\sum_x(d_x-D)^2\). Expanding the trace into length-four closed walks gives
\[
 \begin{split}
 \operatorname{tr} B^4
     ={}&8 T_q+2nD^2(1-q)^2+2n(1-2q)^2V\\
       &-n(n-1)\big[q(1-q)^4+(1-q)q^4\big].
 \end{split}
\]
Indeed, the two possible opposite-vertex identifications each contribute \(\sum_x(\sum_y B_{xy}^2)^2\). Their intersection contributes \(\sum_{x,y}B_{xy}^4\) and must be subtracted once. The row sum of squares is \(D(1-q)+(1-2q)(d_x-D)\). Thus if we also use \(V/D\probto2/3\), the additional degree estimate in the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/TERMINAL-BIPARTITE-WEDGE-OBSTRUCTION.md}{wedge calculation}, Theorem~\ref{th:cycle} gives
\[
                 \frac{\operatorname{tr} B^4-2nD^2}{nD}\probto-1 .
\]
The trace identity is deterministic. This last implication uses the stated variance asymptotic in addition to the four-cycle theorem.

\lead{Other observations of the leave.}
The following related calculations in the accompanying notes are outside the proofs of the main results here. We specify the settings to distinguish them from the scope of (B).
\begin{itemize}\setlength{\itemsep}{3pt}
\item For the full sample, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/TERMINAL-WEAK-SUPERCRITICAL-SPARSE-PROPOSAL-STITCH.md}{sparse proposals for surplus edges}, \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/TERMINAL-WEAK-SUPERCRITICAL-COMMON-HOLE-PROPOSALS.md}{coupling inside the unexposed set} and a \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/TERMINAL-WEAK-SUPERCRITICAL-NEIGHBORHOOD-UNION-DENSITY.md}{density bound for unions of neighbourhoods} address \(0\le rD/n-1\le r^{-1/5-\eta}\) for fixed \(\eta>0\).
\item For fixed \(rD/n\to\lambda>1\), the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/TERMINAL-SUPERCRITICAL-FULL-REMAINDER-TV.md}{remainder comparison} retains the actual giant component and compares the induced graph on the other positions. It uses \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/TERMINAL-SUPERCRITICAL-RANDOM-GIANT-HOLE-REGULARITY.md}{regularity after excluding the giant and its neighbours}.
\item For two disjoint classes of sizes \(a,b\) with bounded ratio in both directions, a \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/TERMINAL-UNBALANCED-BIPARTITE-CRITICAL-ADJACENCY.md}{two-type exploration} concerns only cross edges when \(|q\sqrt{ab}-1|=O((ab)^{-1/6})\). Here triangles cannot be fully visible. For equal sides of size \(\sim c\sqrt{2n}\), the \href{https://github.com/ChanTinPing/QRS/blob/9c3b4b25c7747c0ae102302ed40efbe4feb8f6d3/papers/triangle-removal/attachments/proofs/TERMINAL-BIPARTITE-QUENCHED-DENSE-CORE-OBSTRUCTION.md}{dense core test} studies separation above \(c_*\simeq3.588047\) given the host. This constant concerns the size of \emph{each} side.
\end{itemize}

\phantomsection
\end{document}